\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.4}{16.4}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\newgeometry{left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=16pt,headsep=14pt,footskip=28pt}}
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}

\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}
\renewcommand{\HeadB}[6]{\par\clearpage\ifSan\Drop{s-#1}{1}{#2}\SAhead{\fontsize{21}{31}\selectfont\color{Ink}#5}\SAhead{\fontsize{12.6}{19}\selectfont#6}\else\Drop{#1}{0}{#2}\ENhead{\fontsize{21}{26}\selectfont\color{Ink}#3}\vskip 3pt\ENhead{\itshape#4}\fi\vskip 6pt\Rule\vskip 12pt}
\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}

\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}

\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}

\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}

\makeatother
\input{own}\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{·}{\Uni{00B7}{\textperiodcentered}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{¼}{\Uni{00BC}{\Vulg{1}{4}}}
\newunicodechar{ǚ}{\Uni{01DA}{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\v{}}}\"u}}
\newunicodechar{ǜ}{\Uni{01DC}{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}
\newunicodechar{ǎ}{\Uni{01CE}{\v{a}}}
\newunicodechar{ě}{\Uni{011B}{\v{e}}}
\newunicodechar{ǐ}{\Uni{01D0}{\v{\i}}}
\newunicodechar{ǒ}{\Uni{01D2}{\v{o}}}
\newunicodechar{ǔ}{\Uni{01D4}{\v{u}}}
\newunicodechar{□}{\Uni{25A1}{\ZhBox{}}}

\GlyphSourceBegin{TC}{0}{RANWIS+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0589> <300E>
<058A> <300F>
<058F> <3014>
<0590> <3015>
<05E2> <3068>
<05E8> <306E>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2540> <4E11>
<2545> <4E14>
<254A> <4E16>
<254C> <4E18>
<255D> <4E26>
<2565> <4E2D>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<259D> <4E56>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25D0> <4E7E>
<25D7> <4E82>
<25DE> <4E86>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260B> <4EA4>
<260D> <4EA5>
<260F> <4EA6>
<2619> <4EAC>
<261B> <4EAD>
<261E> <4EAE>
<2633> <4EBA>
<263A> <4EC1>
<2647> <4ECA>
<2648> <4ECB>
<264C> <4ECD>
<265A> <4ED8>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<267D> <4EF0>
<2681> <4EF2>
<26A8> <4F0F>
<26A9> <4F10>
<26BA> <4F1D>
<26DF> <4F3A>
<26EE> <4F46>
<26F9> <4F4D>
<2704> <4F55>
<270E> <4F5C>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2759> <4F8D>
<2771> <4F9D>
<278B> <4FAF>
<27DF> <4FE1>
<27EF> <4FEE>
<27F2> <4FEF>
<27F4> <4FF1>
<2822> <500D>
<2830> <5015>
<2839> <5019>
<2843> <501F>
<2845> <5021>
<2874> <503C>
<2886> <5047>
<28DD> <5076>
<28E8> <507D>
<290C> <5091>
<291D> <5099>
<2951> <50B3>
<2974> <50C5>
<297C> <50C9>
<2987> <50CF>
<2991> <50D5>
<29DA> <50FB>
<29E2> <5100>
<29EB> <5104>
<2A04> <5112>
<2A5A> <5141>
endbfchar
100 beginbfchar
<2A5D> <5143>
<2A65> <5148>
<2A66> <5149>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB3> <5178>
<2AB9> <517C>
<2ACE> <518D>
<2AFA> <51AA>
<2AFC> <51AC>
<2B24> <51C6>
<2B56> <51E1>
<2B78> <51FA>
<2B8D> <5206>
<2B92> <520A>
<2BA2> <5217>
<2BAA> <521D>
<2BB5> <5225>
<2BBC> <5229>
<2BBD> <522A>
<2BCE> <5236>
<2BD6> <523B>
<2BE6> <5247>
<2BEA> <524A>
<2BEE> <524D>
<2BF3> <524F>
<2C03> <525B>
<2C35> <5275>
<2C53> <5287>
<2C57> <5289>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2C9E> <52B9>
<2CB7> <52C9>
<2CC8> <52D5>
<2CCE> <52D8>
<2CD8> <52DE>
<2CE1> <52E2>
<2D34> <5317>
<2D41> <531D>
<2D47> <5320>
<2D5B> <532A>
<2D8C> <5340>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2DA2> <5352>
<2DA4> <5354>
<2DA7> <5357>
<2DAC> <535A>
<2DBA> <5366>
<2DC7> <536F>
<2DCB> <5371>
<2DCE> <5373>
<2DD5> <5377>
<2DDC> <537B>
<2DE3> <537F>
<2E04> <539A>
<2E0C> <539F>
<2E13> <53A5>
<2E23> <53AD>
<2E3D> <53BB>
<2E4A> <53C3>
<2E52> <53C8>
<2E58> <53CD>
<2E64> <53D6>
<2E7B> <53E4>
<2E7C> <53E5>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E95> <53F8>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EB1> <5411>
<2EBF> <541B>
<2ED0> <5426>
<2F03> <5442>
<2F39> <5468>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2FAB> <54B8>
<2FC1> <54C9>
<2FDE> <54E1>
<3029> <5510>
<3053> <552F>
<3055> <5531>
<3080> <5546>
endbfchar
100 beginbfchar
<308C> <554F>
<30A6> <555F>
<30D9> <5584>
<3105> <559C>
<3121> <55AA>
<31CC> <5609>
<31E7> <5617>
<3271> <5668>
<32FA> <56B4>
<3342> <56DB>
<334A> <56E0>
<3373> <56FA>
<3376> <56FD>
<3390> <570B>
<339F> <5713>
<33A3> <5716>
<33B2> <571F>
<33BC> <5728>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<33F4> <5750>
<343D> <5782>
<34BB> <57DF>
<34E7> <57F7>
<34F8> <5802>
<34FD> <5805>
<352A> <5821>
<3544> <582F>
<3592> <585E>
<35FD> <589E>
<361A> <58AE>
<3620> <58B3>
<3637> <58C1>
<3670> <58DE>
<3686> <58EB>
<3688> <58EC>
<369D> <58FD>
<36BF> <590F>
<36CD> <5915>
<36CF> <5916>
<36D3> <591A>
<36D7> <591C>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F5> <5931>
<3712> <5947>
<3716> <5949>
<371B> <594E>
<371D> <594F>
<3723> <5951>
<374E> <5967>
<3754> <596A>
<3766> <5973>
<3781> <597D>
<378D> <5982>
<3793> <5984>
<37C4> <5999>
<3841> <59CB>
<3856> <59D3>
<3865> <59DA>
<386A> <59DC>
<395E> <5A41>
<3AB7> <5ACC>
<3BEC> <5B50>
<3BF5> <5B57>
<3BF7> <5B58>
<3BFD> <5B5D>
<3BFF> <5B5F>
<3C05> <5B63>
<3C0C> <5B66>
<3C1E> <5B70>
<3C2B> <5B78>
<3C47> <5B85>
<3C4B> <5B87>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
<3C6D> <5B97>
<3C6F> <5B98>
<3C73> <5B9A>
<3C77> <5B9C>
<3C82> <5BA3>
<3C84> <5BA4>
<3C97> <5BAE>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CBB> <5BBF>
<3CC7> <5BC5>
<3CC9> <5BC6>
<3CDF> <5BD2>
<3CE4> <5BD4>
<3CFD> <5BDF>
<3D06> <5BE2>
<3D0E> <5BE6>
<3D17> <5BE9>
<3D33> <5BF5>
<3D37> <5BF8>
endbfchar
100 beginbfchar
<3D44> <5C01>
<3D48> <5C04>
<3D4F> <5C07>
<3D50> <5C08>
<3D52> <5C09>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DA5> <5C3A>
<3DA8> <5C3C>
<3DAA> <5C3E>
<3DB5> <5C45>
<3DBA> <5C48>
<3DE5> <5C62>
<3DFB> <5C6C>
<3E00> <5C6F>
<3E3C> <5C8C>
<3F38> <5D07>
<3F8A> <5D29>
<410F> <5DDE>
<4116> <5DE1>
<4117> <5DE2>
<411C> <5DE6>
<411E> <5DE7>
<4127> <5DEE>
<412D> <5DF2>
<412E> <5DF3>
<414F> <5E0C>
<4168> <5E1D>
<4193> <5E38>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<4200> <5E7D>
<4203> <5E7E>
<4222> <5E8F>
<4234> <5E9A>
<4238> <5E9C>
<4248> <5EA6>
<4251> <5EAB>
<4268> <5EB6>
<42CA> <5EE2>
<42CD> <5EE3>
<42F6> <5EF6>
<42FF> <5EFA>
<4324> <5F0F>
<432F> <5F15>
<4333> <5F17>
<4353> <5F26>
<436C> <5F31>
<4373> <5F35>
<4377> <5F37>
<439F> <5F4A>
<43A2> <5F4C>
<43BE> <5F59>
<43CD> <5F62>
<43DB> <5F6A>
<43E7> <5F71>
<43F9> <5F7C>
<4402> <5F80>
<4410> <5F8B>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
<4426> <5F99>
<442D> <5F9E>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<4458> <5FB5>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4483> <5FD2>
<4489> <5FD7>
<44CC> <5FFD>
<44F8> <601D>
<450E> <602A>
<4543> <6050>
<4546> <6052>
<4578> <606F>
<459F> <6089>
<45B3> <6096>
<45C3> <609F>
<4607> <60C5>
<461A> <60D1>
<462D> <60DC>
<4634> <60E0>
<464B> <60F3>
<4680> <610F>
<4694> <611A>
<4696> <611B>
<4703> <6155>
<4734> <616E>
endbfchar
50 beginbfchar
<47E4> <61C9>
<4846> <61FC>
<4867> <620E>
<4869> <6210>
<4870> <6216>
<4897> <6230>
<489F> <6234>
<48B4> <6240>
<491D> <627F>
<491E> <6280>
<4938> <6291>
<4942> <6298>
<4956> <62AB>
<499E> <62DB>
<49D7> <6307>
<49DD> <6309>
<4ACA> <63A2>
<4AD6> <63A8>
<4B04> <63C6>
<4B13> <63D0>
<4B57> <63F4>
<4B7C> <640D>
<4B8D> <6416>
<4B98> <641C>
<4C0C> <645B>
<4C8F> <64A4>
<4CA5> <64B0>
<4CF7> <64DA>
<4D8D> <651D>
<4DC0> <6539>
<4DC3> <653B>
<4DC9> <653F>
<4DD0> <6545>
<4DD4> <6548>
<4DF7> <6562>
<4DFA> <6563>
<4DFF> <6566>
<4E07> <656C>
<4E11> <6574>
<4E1B> <6578>
<4E2B> <6582>
<4E35> <6587>
<4E51> <6597>
<F236> <504F>
<F243> <5168>
<F273> <53CA>
<F2F8> <6025>
<F325> <6368>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{300C}{0587}{1000}%
\GC{300D}{0588}{1000}\GC{300E}{0589}{1000}\GC{300F}{058A}{1000}\GC{3014}{058F}{1000}\GC{3015}{0590}{1000}%
\GC{3068}{05E2}{1000}\GC{306E}{05E8}{1000}\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}%
\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E11}{2540}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}\GC{4E18}{254C}{1000}\GC{4E26}{255D}{1000}%
\GC{4E2D}{2565}{1000}\GC{4E3B}{2578}{1000}\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E4B}{258E}{1000}%
\GC{4E4E}{2591}{1000}\GC{4E56}{259D}{1000}\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}%
\GC{4E5F}{25A9}{1000}\GC{4E7E}{25D0}{1000}\GC{4E82}{25D7}{1000}\GC{4E86}{25DE}{1000}\GC{4E8B}{25E4}{1000}%
\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}%
\GC{4E95}{25F1}{1000}\GC{4EA4}{260B}{1000}\GC{4EA5}{260D}{1000}\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}%
\GC{4EAD}{261B}{1000}\GC{4EAE}{261E}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2647}{1000}%
\GC{4ECB}{2648}{1000}\GC{4ECD}{264C}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}\GC{4EE4}{266B}{1000}%
\GC{4EE5}{266C}{1000}\GC{4EF0}{267D}{1000}\GC{4EF2}{2681}{1000}\GC{4F0F}{26A8}{1000}\GC{4F10}{26A9}{1000}%
\GC{4F1D}{26BA}{1000}\GC{4F3A}{26DF}{1000}\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F55}{2704}{1000}%
\GC{4F5C}{270E}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F8D}{2759}{1000}%
\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27EF}{1000}\GC{4FEF}{27F2}{1000}%
\GC{4FF1}{27F4}{1000}\GC{500D}{2822}{1000}\GC{5015}{2830}{1000}\GC{5019}{2839}{1000}\GC{501F}{2843}{1000}%
\GC{5021}{2845}{1000}\GC{503C}{2874}{1000}\GC{5047}{2886}{1000}\GC{504F}{F236}{1000}\GC{5076}{28DD}{1000}%
\GC{507D}{28E8}{1000}\GC{5091}{290C}{1000}\GC{5099}{291D}{1000}\GC{50B3}{2951}{1000}\GC{50C5}{2974}{1000}%
\GC{50C9}{297C}{1000}\GC{50CF}{2987}{1000}\GC{50D5}{2991}{1000}\GC{50FB}{29DA}{1000}\GC{5100}{29E2}{1000}%
\GC{5104}{29EB}{1000}\GC{5112}{2A04}{1000}\GC{5141}{2A5A}{1000}\GC{5143}{2A5D}{1000}\GC{5148}{2A65}{1000}%
\GC{5149}{2A66}{1000}\GC{5165}{2A92}{1000}\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}%
\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}%
\GC{5178}{2AB3}{1000}\GC{517C}{2AB9}{1000}\GC{518D}{2ACE}{1000}\GC{51AA}{2AFA}{1000}\GC{51AC}{2AFC}{1000}%
\GC{51C6}{2B24}{1000}\GC{51E1}{2B56}{1000}\GC{51FA}{2B78}{1000}\GC{5206}{2B8D}{1000}\GC{520A}{2B92}{1000}%
\GC{5217}{2BA2}{1000}\GC{521D}{2BAA}{1000}\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{522A}{2BBD}{1000}%
\GC{5236}{2BCE}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}\GC{524A}{2BEA}{1000}\GC{524D}{2BEE}{1000}%
\GC{524F}{2BF3}{1000}\GC{525B}{2C03}{1000}\GC{5275}{2C35}{1000}\GC{5287}{2C53}{1000}\GC{5289}{2C57}{1000}%
\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52B9}{2C9E}{1000}\GC{52C9}{2CB7}{1000}%
\GC{52D5}{2CC8}{1000}\GC{52D8}{2CCE}{1000}\GC{52DE}{2CD8}{1000}\GC{52E2}{2CE1}{1000}\GC{5317}{2D34}{1000}%
\GC{531D}{2D41}{1000}\GC{5320}{2D47}{1000}\GC{532A}{2D5B}{1000}\GC{5340}{2D8C}{1000}\GC{5341}{2D8D}{1000}%
\GC{5343}{2D8F}{1000}\GC{5347}{2D93}{1000}\GC{5348}{2D94}{1000}\GC{534A}{2D96}{1000}\GC{5352}{2DA2}{1000}%
\GC{5354}{2DA4}{1000}\GC{5357}{2DA7}{1000}\GC{535A}{2DAC}{1000}\GC{5366}{2DBA}{1000}\GC{536F}{2DC7}{1000}%
\GC{5371}{2DCB}{1000}\GC{5373}{2DCE}{1000}\GC{5377}{2DD5}{1000}\GC{537B}{2DDC}{1000}\GC{537F}{2DE3}{1000}%
\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}\GC{53A5}{2E13}{1000}\GC{53AD}{2E23}{1000}\GC{53BB}{2E3D}{1000}%
\GC{53C3}{2E4A}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CD}{2E58}{1000}\GC{53D6}{2E64}{1000}%
\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}\GC{53F3}{2E8E}{1000}%
\GC{53F8}{2E95}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}%
\GC{5411}{2EB1}{1000}\GC{541B}{2EBF}{1000}\GC{5426}{2ED0}{1000}\GC{5442}{2F03}{1000}\GC{5468}{2F39}{1000}%
\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54B8}{2FAB}{1000}\GC{54C9}{2FC1}{1000}%
\GC{54E1}{2FDE}{1000}\GC{5510}{3029}{1000}\GC{552F}{3053}{1000}\GC{5531}{3055}{1000}\GC{5546}{3080}{1000}%
\GC{554F}{308C}{1000}\GC{555F}{30A6}{1000}\GC{5584}{30D9}{1000}\GC{559C}{3105}{1000}\GC{55AA}{3121}{1000}%
\GC{5609}{31CC}{1000}\GC{5617}{31E7}{1000}\GC{5668}{3271}{1000}\GC{56B4}{32FA}{1000}\GC{56DB}{3342}{1000}%
\GC{56E0}{334A}{1000}\GC{56FA}{3373}{1000}\GC{56FD}{3376}{1000}\GC{570B}{3390}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{571F}{33B2}{1000}\GC{5728}{33BC}{1000}\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}%
\GC{5747}{33E5}{1000}\GC{5750}{33F4}{1000}\GC{5782}{343D}{1000}\GC{57DF}{34BB}{1000}\GC{57F7}{34E7}{1000}%
\GC{5802}{34F8}{1000}\GC{5805}{34FD}{1000}\GC{5821}{352A}{1000}\GC{582F}{3544}{1000}\GC{585E}{3592}{1000}%
\GC{589E}{35FD}{1000}\GC{58AE}{361A}{1000}\GC{58B3}{3620}{1000}\GC{58C1}{3637}{1000}\GC{58DE}{3670}{1000}%
\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{58FD}{369D}{1000}\GC{590F}{36BF}{1000}\GC{5915}{36CD}{1000}%
\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}\GC{591C}{36D7}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}%
\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{5931}{36F5}{1000}\GC{5947}{3712}{1000}\GC{5949}{3716}{1000}%
\GC{594E}{371B}{1000}\GC{594F}{371D}{1000}\GC{5951}{3723}{1000}\GC{5967}{374E}{1000}\GC{596A}{3754}{1000}%
\GC{5973}{3766}{1000}\GC{597D}{3781}{1000}\GC{5982}{378D}{1000}\GC{5984}{3793}{1000}\GC{5999}{37C4}{1000}%
\GC{59CB}{3841}{1000}\GC{59D3}{3856}{1000}\GC{59DA}{3865}{1000}\GC{59DC}{386A}{1000}\GC{5A41}{395E}{1000}%
\GC{5ACC}{3AB7}{1000}\GC{5B50}{3BEC}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}\GC{5B5D}{3BFD}{1000}%
\GC{5B5F}{3BFF}{1000}\GC{5B63}{3C05}{1000}\GC{5B66}{3C0C}{1000}\GC{5B70}{3C1E}{1000}\GC{5B78}{3C2B}{1000}%
\GC{5B85}{3C47}{1000}\GC{5B87}{3C4B}{1000}\GC{5B88}{3C4D}{1000}\GC{5B89}{3C50}{1000}\GC{5B8B}{3C54}{1000}%
\GC{5B97}{3C6D}{1000}\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9C}{3C77}{1000}\GC{5BA3}{3C82}{1000}%
\GC{5BA4}{3C84}{1000}\GC{5BAE}{3C97}{1000}\GC{5BB6}{3CAB}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BBF}{3CBB}{1000}%
\GC{5BC5}{3CC7}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BD2}{3CDF}{1000}\GC{5BD4}{3CE4}{1000}\GC{5BDF}{3CFD}{1000}%
\GC{5BE2}{3D06}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BE9}{3D17}{1000}\GC{5BF5}{3D33}{1000}\GC{5BF8}{3D37}{1000}%
\GC{5C01}{3D44}{1000}\GC{5C04}{3D48}{1000}\GC{5C07}{3D4F}{1000}\GC{5C08}{3D50}{1000}\GC{5C09}{3D52}{1000}%
\GC{5C0B}{3D57}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C1A}{3D6C}{1000}%
\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3C}{3DA8}{1000}\GC{5C3E}{3DAA}{1000}%
\GC{5C45}{3DB5}{1000}\GC{5C48}{3DBA}{1000}\GC{5C62}{3DE5}{1000}\GC{5C6C}{3DFB}{1000}\GC{5C6F}{3E00}{1000}%
\GC{5C8C}{3E3C}{1000}\GC{5D07}{3F38}{1000}\GC{5D29}{3F8A}{1000}\GC{5DDE}{410F}{1000}\GC{5DE1}{4116}{1000}%
\GC{5DE2}{4117}{1000}\GC{5DE6}{411C}{1000}\GC{5DE7}{411E}{1000}\GC{5DEE}{4127}{1000}\GC{5DF2}{412D}{1000}%
\GC{5DF3}{412E}{1000}\GC{5E0C}{414F}{1000}\GC{5E1D}{4168}{1000}\GC{5E38}{4193}{1000}\GC{5E73}{41EE}{1000}%
\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7D}{4200}{1000}\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}%
\GC{5E9A}{4234}{1000}\GC{5E9C}{4238}{1000}\GC{5EA6}{4248}{1000}\GC{5EAB}{4251}{1000}\GC{5EB6}{4268}{1000}%
\GC{5EE2}{42CA}{1000}\GC{5EE3}{42CD}{1000}\GC{5EF6}{42F6}{1000}\GC{5EFA}{42FF}{1000}\GC{5F0F}{4324}{1000}%
\GC{5F15}{432F}{1000}\GC{5F17}{4333}{1000}\GC{5F26}{4353}{1000}\GC{5F31}{436C}{1000}\GC{5F35}{4373}{1000}%
\GC{5F37}{4377}{1000}\GC{5F4A}{439F}{1000}\GC{5F4C}{43A2}{1000}\GC{5F59}{43BE}{1000}\GC{5F62}{43CD}{1000}%
\GC{5F6A}{43DB}{1000}\GC{5F71}{43E7}{1000}\GC{5F7C}{43F9}{1000}\GC{5F80}{4402}{1000}\GC{5F8B}{4410}{1000}%
\GC{5F8C}{4413}{1000}\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}\GC{5F92}{441B}{1000}\GC{5F97}{4422}{1000}%
\GC{5F99}{4426}{1000}\GC{5F9E}{442D}{1000}\GC{5FA9}{443E}{1000}\GC{5FAA}{4441}{1000}\GC{5FAE}{444D}{1000}%
\GC{5FB5}{4458}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FD2}{4483}{1000}%
\GC{5FD7}{4489}{1000}\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}\GC{6025}{F2F8}{1000}\GC{602A}{450E}{1000}%
\GC{6050}{4543}{1000}\GC{6052}{4546}{1000}\GC{606F}{4578}{1000}\GC{6089}{459F}{1000}\GC{6096}{45B3}{1000}%
\GC{609F}{45C3}{1000}\GC{60C5}{4607}{1000}\GC{60D1}{461A}{1000}\GC{60DC}{462D}{1000}\GC{60E0}{4634}{1000}%
\GC{60F3}{464B}{1000}\GC{610F}{4680}{1000}\GC{611A}{4694}{1000}\GC{611B}{4696}{1000}\GC{6155}{4703}{1000}%
\GC{616E}{4734}{1000}\GC{61C9}{47E4}{1000}\GC{61FC}{4846}{1000}\GC{620E}{4867}{1000}\GC{6210}{4869}{1000}%
\GC{6216}{4870}{1000}\GC{6230}{4897}{1000}\GC{6234}{489F}{1000}\GC{6240}{48B4}{1000}\GC{627F}{491D}{1000}%
\GC{6280}{491E}{1000}\GC{6291}{4938}{1000}\GC{6298}{4942}{1000}\GC{62AB}{4956}{1000}\GC{62DB}{499E}{1000}%
\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}\GC{6368}{F325}{1000}\GC{63A2}{4ACA}{1000}\GC{63A8}{4AD6}{1000}%
\GC{63C6}{4B04}{1000}\GC{63D0}{4B13}{1000}\GC{63F4}{4B57}{1000}\GC{640D}{4B7C}{1000}\GC{6416}{4B8D}{1000}%
\GC{641C}{4B98}{1000}\GC{645B}{4C0C}{1000}\GC{64A4}{4C8F}{1000}\GC{64B0}{4CA5}{1000}\GC{64DA}{4CF7}{1000}%
\GC{651D}{4D8D}{1000}\GC{6539}{4DC0}{1000}\GC{653B}{4DC3}{1000}\GC{653F}{4DC9}{1000}\GC{6545}{4DD0}{1000}%
\GC{6548}{4DD4}{1000}\GC{6562}{4DF7}{1000}\GC{6563}{4DFA}{1000}\GC{6566}{4DFF}{1000}\GC{656C}{4E07}{1000}%
\GC{6574}{4E11}{1000}\GC{6578}{4E1B}{1000}\GC{6582}{4E2B}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}%
\GlyphSourceBegin{TC}{1}{UPCNRS+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<4E54> <6599>
<4E56> <659B>
<4E72> <65AF>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4EA0> <65C5>
<4EDD> <65E2>
<4EE3> <65E5>
<4EE7> <65E8>
<4EEB> <65EC>
<4F14> <6607>
<4F1D> <660C>
<4F20> <660E>
<4F22> <660F>
<4F2A> <6613>
<4F2B> <6614>
<4F3A> <661F>
<4F46> <6625>
<4F50> <662D>
<4F52> <662F>
<4F59> <6634>
<4F6C> <6642>
<4F75> <6649>
<4F7E> <664F>
<4F8E> <665A>
<4F92> <665D>
<4F98> <6662>
<4F9E> <6666>
<4FA3> <6668>
<4FAD> <666F>
<4FB8> <6677>
<4FCD> <6685>
<4FD0> <6687>
<4FD2> <6689>
<4FE1> <6691>
<4FFD> <66A2>
<501A> <66B4>
<503A> <66C6>
<5040> <66C9>
<505D> <66DC>
<5076> <66E9>
<5085> <66F0>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<509A> <66FE>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50B7> <670D>
<50BF> <6712>
<50C3> <6714>
<50D3> <671B>
<50D7> <671D>
<50DA> <671F>
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<5121> <674E>
<5131> <675C>
<514C> <6771>
<515E> <677C>
<517F> <6790>
<518B> <6797>
<51B2> <67B5>
<5212> <67F3>
<5255> <6821>
<527E> <683C>
<5293> <6848>
<52A4> <6851>
<52A6> <6853>
<52E8> <6881>
<5317> <689D>
<535B> <68C4>
<5460> <6957>
<5465> <695A>
<548C> <696D>
<549E> <6975>
<553E> <69CB>
<55A3> <6A02>
<55CC> <6A19>
<5622> <6A4B>
<564B> <6A5F>
<5663> <6A6B>
<56C1> <6AA2>
<5784> <6B0A>
<57B1> <6B21>
<57CB> <6B32>
<57D8> <6B39>
<57F2> <6B46>
<5804> <6B4E>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5832> <6B66>
endbfchar
100 beginbfchar
<5847> <6B72>
<584F> <6B77>
<5865> <6B86>
<5869> <6B8A>
<587A> <6B96>
<58AF> <6BB7>
<58B6> <6BBA>
<58C3> <6BC0>
<58E4> <6BCF>
<58F1> <6BD4>
<5900> <6BDB>
<5916> <6BEB>
<593D> <6C02>
<5954> <6C0F>
<5957> <6C10>
<5959> <6C11>
<5976> <6C23>
<598F> <6C34>
<5993> <6C38>
<599E> <6C42>
<59B1> <6C4E>
<59CA> <6C5F>
<5A07> <6C88>
<5A18> <6C92>
<5A1E> <6C96>
<5A53> <6CBB>
<5A59> <6CBF>
<5A65> <6CC9>
<5A77> <6CD5>
<5A8D> <6CE2>
<5A97> <6CE8>
<5AD3> <6D17>
<5AED> <6D2A>
<5B12> <6D41>
<5B4D> <6D6E>
<5B71> <6D89>
<5C13> <6DEA>
<5C24> <6DF1>
<5C2C> <6DF5>
<5C35> <6DFA>
<5C46> <6E05>
<5C61> <6E1B>
<5C80> <6E2C>
<5C97> <6E38>
<5D22> <6E90>
<5D2B> <6E96>
<5D6A> <6EBA>
<5D83> <6EC5>
<5DD1> <6EEF>
<5DEF> <6EFF>
<5E0C> <6F0F>
<5E31> <6F22>
<5E42> <6F2B>
<5E57> <6F38>
<5E85> <6F54>
<5EA7> <6F64>
<5F0D> <6FA4>
<5F80> <6FE4>
<5F8A> <6FE9>
<5F8E> <6FEB>
<6089> <706B>
<610D> <70AD>
<6119> <70B3>
<6125> <70BA>
<61B3> <7109>
<61D4> <711A>
<61E5> <7121>
<620F> <7136>
<6276> <7167>
<627B> <7169>
<6325> <71B9>
<63DF> <720D>
<642A> <7230>
<642D> <7232>
<6432> <7236>
<643B> <723B>
<643D> <723D>
<6467> <7252>
<6482> <725B>
<64AC> <7279>
<64B3> <727D>
<6568> <72F9>
<65CD> <7336>
<6628> <7368>
<664D> <737B>
<665E> <7384>
<6665> <7387>
<666A> <738B>
<66D7> <73E0>
<6712> <7406>
<6828> <74A3>
<682F> <74A7>
<6840> <74B0>
<68F6> <7504>
<6928> <7518>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
endbfchar
100 beginbfchar
<694F> <7532>
<6950> <7533>
<6979> <754F>
<6987> <7559>
<6998> <7562>
<699D> <7565>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69CE> <7587>
<69D6> <758E>
<69D9> <758F>
<69DC> <7591>
<6A18> <75B5>
<6A29> <75BE>
<6BAE> <7678>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BC0> <7686>
<6BFE> <76AE>
<6C23> <76C8>
<6C27> <76CA>
<6C40> <76DB>
<6C4A> <76E1>
<6C4E> <76E3>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C7E> <76FE>
<6C83> <7701>
<6CAB> <771F>
<6CD9> <773E>
<6DA5> <77BB>
<6DA7> <77BD>
<6DDD> <77DB>
<6DEE> <77E3>
<6DF1> <77E5>
<6DFD> <77ED>
<6E01> <77EF>
<6E0B> <77F3>
<6EE6> <788E>
<6EEC> <7893>
<6F81> <78E8>
<7044> <7956>
<7054> <795E>
<7094> <7981>
<70F2> <79AE>
<7116> <79C0>
<7127> <79CB>
<712F> <79D1>
<7131> <79D2>
<7152> <79E6>
<7171> <79FB>
<7191> <7A0D>
<719C> <7A14>
<71B1> <7A1F>
<71CB> <7A2E>
<71D3> <7A31>
<71EB> <7A3D>
<71F1> <7A40>
<720A> <7A4D>
<7250> <7A74>
<7256> <7A76>
<7260> <7A7A>
<726D> <7A7F>
<72DE> <7AAE>
<732F> <7ACA>
<7331> <7ACB>
<7353> <7ADD>
<7356> <7ADF>
<7358> <7AE0>
<7376> <7AED>
<737A> <7AEF>
<7385> <7AF6>
<73E0> <7B26>
<73EF> <7B2C>
<7424> <7B49>
<7443> <7B56>
<747D> <7B74>
<74A8> <7B8B>
<74C6> <7B97>
<74DD> <7BA1>
<7515> <7BC0>
<7523> <7BC7>
<75EC> <7C21>
<7648> <7C4C>
<764A> <7C4D>
<76F0> <7C97>
<773E> <7CBE>
<77D0> <7CFE>
<77D3> <7D00>
<77DB> <7D04>
<7810> <7D1B>
<781B> <7D20>
<781F> <7D22>
<7835> <7D2F>
<7837> <7D30>
<7859> <7D42>
<787E> <7D55>
endbfchar
100 beginbfchar
<788C> <7D5B>
<78B5> <7D71>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<7943> <7DB4>
<7986> <7DD2>
<79A2> <7DE0>
<79B5> <7DE9>
<79C3> <7DEF>
<79CF> <7DF4>
<7A2E> <7E23>
<7A48> <7E2E>
<7A6A> <7E3D>
<7A72> <7E41>
<7ACA> <7E69>
<7B2E> <7E96>
<7BE7> <7F3A>
<7BFE> <7F44>
<7C21> <7F54>
<7C47> <7F6E>
<7CA5> <7FA3>
<7CAF> <7FA9>
<7CC2> <7FB2>
<7CDB> <7FBD>
<7D6C> <7FFB>
<7D70> <7FFC>
<7D79> <8000>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DDC> <8033>
<7DF0> <803D>
<7E20> <8056>
<7E29> <805A>
<7E32> <805E>
<7E69> <8077>
<7EFE> <80C3>
<7F11> <80CC>
<7F7B> <80FD>
<7FD9> <812B>
<8172> <81E3>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<819E> <81FA>
<81A1> <81FB>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<81C0> <820D>
<81DB> <821B>
<81E7> <821F>
<8206> <822C>
<8226> <8239>
<82AF> <826F>
<82ED> <8292>
<8373> <82D1>
<8390> <82DF>
<83A1> <82E5>
<83E6> <8303>
<8448> <8332>
<84F0> <838A>
<8542> <83AB>
<85CD> <83EF>
<864E> <842C>
<86B5> <8457>
<86BF> <845B>
<8704> <8475>
<87A4> <84BC>
<87D1> <84CB>
<88F6> <8543>
<895B> <856D>
<8993> <8584>
<899F> <8588>
<89A5> <858A>
<89F3> <85A8>
<8A74> <85DD>
<8AC3> <85FB>
<8AD1> <85FF>
<8B9C> <8655>
<8BA5> <865B>
<8BAD> <865E>
<8BB0> <865F>
<8C26> <86A4>
<8D2E> <8755>
<8E04> <87C4>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F1B> <885B>
<8F1D> <885D>
<8F23> <8861>
<8F2E> <8868>
<8F4F> <8877>
<8FB2> <88AB>
<8FDC> <88C1>
endbfchar
50 beginbfchar
<8FF7> <88CF>
<9065> <88FD>
<908D> <8910>
<917A> <8972>
<919B> <897F>
<919F> <8981>
<91AD> <8988>
<91B2> <898B>
<91C2> <8996>
<91C4> <8998>
<91E2> <89A9>
<91E5> <89AA>
<91FD> <89BA>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<9234> <89DC>
<9242> <89E3>
<926D> <89F8>
<9280> <8A00>
<928F> <8A08>
<929A> <8A0E>
<92A6> <8A13>
<92AC> <8A16>
<92AF> <8A17>
<92B1> <8A18>
<92B6> <8A1B>
<92D7> <8A2A>
<92DE> <8A2D>
<92E5> <8A31>
<92FA> <8A3B>
<9314> <8A46>
<9332> <8A54>
<9346> <8A5E>
<934D> <8A62>
<9350> <8A63>
<9356> <8A66>
<935D> <8A69>
<9365> <8A6D>
<936C> <8A70>
<9370> <8A72>
<9372> <8A73>
<93C3> <8A9A>
<93CA> <8A9E>
<93CE> <8AA0>
<93D4> <8AA3>
<93D7> <8AA4>
<93DA> <8AA5>
<F1A6> <6753>
<F47B> <8087>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{6599}{4E54}{1000}\GC{659B}{4E56}{1000}\GC{65AF}{4E72}{1000}\GC{65B0}{4E75}{1000}\GC{65B7}{4E84}{1000}%
\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}\GC{65C5}{4EA0}{1000}\GC{65E2}{4EDD}{1000}%
\GC{65E5}{4EE3}{1000}\GC{65E8}{4EE7}{1000}\GC{65EC}{4EEB}{1000}\GC{6607}{4F14}{1000}\GC{660C}{4F1D}{1000}%
\GC{660E}{4F20}{1000}\GC{660F}{4F22}{1000}\GC{6613}{4F2A}{1000}\GC{6614}{4F2B}{1000}\GC{661F}{4F3A}{1000}%
\GC{6625}{4F46}{1000}\GC{662D}{4F50}{1000}\GC{662F}{4F52}{1000}\GC{6634}{4F59}{1000}\GC{6642}{4F6C}{1000}%
\GC{6649}{4F75}{1000}\GC{664F}{4F7E}{1000}\GC{665A}{4F8E}{1000}\GC{665D}{4F92}{1000}\GC{6662}{4F98}{1000}%
\GC{6666}{4F9E}{1000}\GC{6668}{4FA3}{1000}\GC{666F}{4FAD}{1000}\GC{6677}{4FB8}{1000}\GC{6685}{4FCD}{1000}%
\GC{6687}{4FD0}{1000}\GC{6689}{4FD2}{1000}\GC{6691}{4FE1}{1000}\GC{66A2}{4FFD}{1000}\GC{66B4}{501A}{1000}%
\GC{66C6}{503A}{1000}\GC{66C9}{5040}{1000}\GC{66DC}{505D}{1000}\GC{66E9}{5076}{1000}\GC{66F0}{5085}{1000}%
\GC{66F2}{5087}{1000}\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}\GC{66FE}{509A}{1000}\GC{6700}{50A1}{1000}%
\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{670D}{50B7}{1000}\GC{6712}{50BF}{1000}%
\GC{6714}{50C3}{1000}\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}\GC{671F}{50DA}{1000}\GC{6728}{50EE}{1000}%
\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{674E}{5121}{1000}\GC{6753}{F1A6}{1000}%
\GC{675C}{5131}{1000}\GC{6771}{514C}{1000}\GC{677C}{515E}{1000}\GC{6790}{517F}{1000}\GC{6797}{518B}{1000}%
\GC{67B5}{51B2}{1000}\GC{67F3}{5212}{1000}\GC{6821}{5255}{1000}\GC{683C}{527E}{1000}\GC{6848}{5293}{1000}%
\GC{6851}{52A4}{1000}\GC{6853}{52A6}{1000}\GC{6881}{52E8}{1000}\GC{689D}{5317}{1000}\GC{68C4}{535B}{1000}%
\GC{6957}{5460}{1000}\GC{695A}{5465}{1000}\GC{696D}{548C}{1000}\GC{6975}{549E}{1000}\GC{69CB}{553E}{1000}%
\GC{6A02}{55A3}{1000}\GC{6A19}{55CC}{1000}\GC{6A4B}{5622}{1000}\GC{6A5F}{564B}{1000}\GC{6A6B}{5663}{1000}%
\GC{6AA2}{56C1}{1000}\GC{6B0A}{5784}{1000}\GC{6B21}{57B1}{1000}\GC{6B32}{57CB}{1000}\GC{6B39}{57D8}{1000}%
\GC{6B46}{57F2}{1000}\GC{6B4E}{5804}{1000}\GC{6B63}{582D}{1000}\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}%
\GC{6B66}{5832}{1000}\GC{6B72}{5847}{1000}\GC{6B77}{584F}{1000}\GC{6B86}{5865}{1000}\GC{6B8A}{5869}{1000}%
\GC{6B96}{587A}{1000}\GC{6BB7}{58AF}{1000}\GC{6BBA}{58B6}{1000}\GC{6BC0}{58C3}{1000}\GC{6BCF}{58E4}{1000}%
\GC{6BD4}{58F1}{1000}\GC{6BDB}{5900}{1000}\GC{6BEB}{5916}{1000}\GC{6C02}{593D}{1000}\GC{6C0F}{5954}{1000}%
\GC{6C10}{5957}{1000}\GC{6C11}{5959}{1000}\GC{6C23}{5976}{1000}\GC{6C34}{598F}{1000}\GC{6C38}{5993}{1000}%
\GC{6C42}{599E}{1000}\GC{6C4E}{59B1}{1000}\GC{6C5F}{59CA}{1000}\GC{6C88}{5A07}{1000}\GC{6C92}{5A18}{1000}%
\GC{6C96}{5A1E}{1000}\GC{6CBB}{5A53}{1000}\GC{6CBF}{5A59}{1000}\GC{6CC9}{5A65}{1000}\GC{6CD5}{5A77}{1000}%
\GC{6CE2}{5A8D}{1000}\GC{6CE8}{5A97}{1000}\GC{6D17}{5AD3}{1000}\GC{6D2A}{5AED}{1000}\GC{6D41}{5B12}{1000}%
\GC{6D6E}{5B4D}{1000}\GC{6D89}{5B71}{1000}\GC{6DEA}{5C13}{1000}\GC{6DF1}{5C24}{1000}\GC{6DF5}{5C2C}{1000}%
\GC{6DFA}{5C35}{1000}\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E2C}{5C80}{1000}\GC{6E38}{5C97}{1000}%
\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}\GC{6EBA}{5D6A}{1000}\GC{6EC5}{5D83}{1000}\GC{6EEF}{5DD1}{1000}%
\GC{6EFF}{5DEF}{1000}\GC{6F0F}{5E0C}{1000}\GC{6F22}{5E31}{1000}\GC{6F2B}{5E42}{1000}\GC{6F38}{5E57}{1000}%
\GC{6F54}{5E85}{1000}\GC{6F64}{5EA7}{1000}\GC{6FA4}{5F0D}{1000}\GC{6FE4}{5F80}{1000}\GC{6FE9}{5F8A}{1000}%
\GC{6FEB}{5F8E}{1000}\GC{706B}{6089}{1000}\GC{70AD}{610D}{1000}\GC{70B3}{6119}{1000}\GC{70BA}{6125}{1000}%
\GC{7109}{61B3}{1000}\GC{711A}{61D4}{1000}\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{7167}{6276}{1000}%
\GC{7169}{627B}{1000}\GC{71B9}{6325}{1000}\GC{720D}{63DF}{1000}\GC{7230}{642A}{1000}\GC{7232}{642D}{1000}%
\GC{7236}{6432}{1000}\GC{723B}{643B}{1000}\GC{723D}{643D}{1000}\GC{7252}{6467}{1000}\GC{725B}{6482}{1000}%
\GC{7279}{64AC}{1000}\GC{727D}{64B3}{1000}\GC{72F9}{6568}{1000}\GC{7336}{65CD}{1000}\GC{7368}{6628}{1000}%
\GC{737B}{664D}{1000}\GC{7384}{665E}{1000}\GC{7387}{6665}{1000}\GC{738B}{666A}{1000}\GC{73E0}{66D7}{1000}%
\GC{7406}{6712}{1000}\GC{74A3}{6828}{1000}\GC{74A7}{682F}{1000}\GC{74B0}{6840}{1000}\GC{7504}{68F6}{1000}%
\GC{7518}{6928}{1000}\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}%
\GC{7531}{694E}{1000}\GC{7532}{694F}{1000}\GC{7533}{6950}{1000}\GC{754F}{6979}{1000}\GC{7559}{6987}{1000}%
\GC{7562}{6998}{1000}\GC{7565}{699D}{1000}\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}%
\GC{7587}{69CE}{1000}\GC{758E}{69D6}{1000}\GC{758F}{69D9}{1000}\GC{7591}{69DC}{1000}\GC{75B5}{6A18}{1000}%
\GC{75BE}{6A29}{1000}\GC{7678}{6BAE}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}%
\GC{7686}{6BC0}{1000}\GC{76AE}{6BFE}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76DB}{6C40}{1000}%
\GC{76E1}{6C4A}{1000}\GC{76E3}{6C4E}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}%
\GC{76FE}{6C7E}{1000}\GC{7701}{6C83}{1000}\GC{771F}{6CAB}{1000}\GC{773E}{6CD9}{1000}\GC{77BB}{6DA5}{1000}%
\GC{77BD}{6DA7}{1000}\GC{77DB}{6DDD}{1000}\GC{77E3}{6DEE}{1000}\GC{77E5}{6DF1}{1000}\GC{77ED}{6DFD}{1000}%
\GC{77EF}{6E01}{1000}\GC{77F3}{6E0B}{1000}\GC{788E}{6EE6}{1000}\GC{7893}{6EEC}{1000}\GC{78E8}{6F81}{1000}%
\GC{7956}{7044}{1000}\GC{795E}{7054}{1000}\GC{7981}{7094}{1000}\GC{79AE}{70F2}{1000}\GC{79C0}{7116}{1000}%
\GC{79CB}{7127}{1000}\GC{79D1}{712F}{1000}\GC{79D2}{7131}{1000}\GC{79E6}{7152}{1000}\GC{79FB}{7171}{1000}%
\GC{7A0D}{7191}{1000}\GC{7A14}{719C}{1000}\GC{7A1F}{71B1}{1000}\GC{7A2E}{71CB}{1000}\GC{7A31}{71D3}{1000}%
\GC{7A3D}{71EB}{1000}\GC{7A40}{71F1}{1000}\GC{7A4D}{720A}{1000}\GC{7A74}{7250}{1000}\GC{7A76}{7256}{1000}%
\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}\GC{7AAE}{72DE}{1000}\GC{7ACA}{732F}{1000}\GC{7ACB}{7331}{1000}%
\GC{7ADD}{7353}{1000}\GC{7ADF}{7356}{1000}\GC{7AE0}{7358}{1000}\GC{7AED}{7376}{1000}\GC{7AEF}{737A}{1000}%
\GC{7AF6}{7385}{1000}\GC{7B26}{73E0}{1000}\GC{7B2C}{73EF}{1000}\GC{7B49}{7424}{1000}\GC{7B56}{7443}{1000}%
\GC{7B74}{747D}{1000}\GC{7B8B}{74A8}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}\GC{7BC0}{7515}{1000}%
\GC{7BC7}{7523}{1000}\GC{7C21}{75EC}{1000}\GC{7C4C}{7648}{1000}\GC{7C4D}{764A}{1000}\GC{7C97}{76F0}{1000}%
\GC{7CBE}{773E}{1000}\GC{7CFE}{77D0}{1000}\GC{7D00}{77D3}{1000}\GC{7D04}{77DB}{1000}\GC{7D1B}{7810}{1000}%
\GC{7D20}{781B}{1000}\GC{7D22}{781F}{1000}\GC{7D2F}{7835}{1000}\GC{7D30}{7837}{1000}\GC{7D42}{7859}{1000}%
\GC{7D55}{787E}{1000}\GC{7D5B}{788C}{1000}\GC{7D71}{78B5}{1000}\GC{7D93}{78F9}{1000}\GC{7D9C}{790D}{1000}%
\GC{7DAD}{7933}{1000}\GC{7DB4}{7943}{1000}\GC{7DD2}{7986}{1000}\GC{7DE0}{79A2}{1000}\GC{7DE9}{79B5}{1000}%
\GC{7DEF}{79C3}{1000}\GC{7DF4}{79CF}{1000}\GC{7E23}{7A2E}{1000}\GC{7E2E}{7A48}{1000}\GC{7E3D}{7A6A}{1000}%
\GC{7E41}{7A72}{1000}\GC{7E69}{7ACA}{1000}\GC{7E96}{7B2E}{1000}\GC{7F3A}{7BE7}{1000}\GC{7F44}{7BFE}{1000}%
\GC{7F54}{7C21}{1000}\GC{7F6E}{7C47}{1000}\GC{7FA3}{7CA5}{1000}\GC{7FA9}{7CAF}{1000}\GC{7FB2}{7CC2}{1000}%
\GC{7FBD}{7CDB}{1000}\GC{7FFB}{7D6C}{1000}\GC{7FFC}{7D70}{1000}\GC{8000}{7D79}{1000}\GC{8001}{7D7B}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8033}{7DDC}{1000}\GC{803D}{7DF0}{1000}%
\GC{8056}{7E20}{1000}\GC{805A}{7E29}{1000}\GC{805E}{7E32}{1000}\GC{8077}{7E69}{1000}\GC{8087}{F47B}{1000}%
\GC{80C3}{7EFE}{1000}\GC{80CC}{7F11}{1000}\GC{80FD}{7F7B}{1000}\GC{812B}{7FD9}{1000}\GC{81E3}{8172}{1000}%
\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}\GC{81FA}{819E}{1000}%
\GC{81FB}{81A1}{1000}\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}%
\GC{820D}{81C0}{1000}\GC{821B}{81DB}{1000}\GC{821F}{81E7}{1000}\GC{822C}{8206}{1000}\GC{8239}{8226}{1000}%
\GC{826F}{82AF}{1000}\GC{8292}{82ED}{1000}\GC{82D1}{8373}{1000}\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}%
\GC{8303}{83E6}{1000}\GC{8332}{8448}{1000}\GC{838A}{84F0}{1000}\GC{83AB}{8542}{1000}\GC{83EF}{85CD}{1000}%
\GC{842C}{864E}{1000}\GC{8457}{86B5}{1000}\GC{845B}{86BF}{1000}\GC{8475}{8704}{1000}\GC{84BC}{87A4}{1000}%
\GC{84CB}{87D1}{1000}\GC{8543}{88F6}{1000}\GC{856D}{895B}{1000}\GC{8584}{8993}{1000}\GC{8588}{899F}{1000}%
\GC{858A}{89A5}{1000}\GC{85A8}{89F3}{1000}\GC{85DD}{8A74}{1000}\GC{85FB}{8AC3}{1000}\GC{85FF}{8AD1}{1000}%
\GC{8655}{8B9C}{1000}\GC{865B}{8BA5}{1000}\GC{865E}{8BAD}{1000}\GC{865F}{8BB0}{1000}\GC{86A4}{8C26}{1000}%
\GC{8755}{8D2E}{1000}\GC{87C4}{8E04}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}%
\GC{885B}{8F1B}{1000}\GC{885D}{8F1D}{1000}\GC{8861}{8F23}{1000}\GC{8868}{8F2E}{1000}\GC{8877}{8F4F}{1000}%
\GC{88AB}{8FB2}{1000}\GC{88C1}{8FDC}{1000}\GC{88CF}{8FF7}{1000}\GC{88FD}{9065}{1000}\GC{8910}{908D}{1000}%
\GC{8972}{917A}{1000}\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}\GC{8988}{91AD}{1000}\GC{898B}{91B2}{1000}%
\GC{8996}{91C2}{1000}\GC{8998}{91C4}{1000}\GC{89A9}{91E2}{1000}\GC{89AA}{91E5}{1000}\GC{89BA}{91FD}{1000}%
\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89DC}{9234}{1000}\GC{89E3}{9242}{1000}%
\GC{89F8}{926D}{1000}\GC{8A00}{9280}{1000}\GC{8A08}{928F}{1000}\GC{8A0E}{929A}{1000}\GC{8A13}{92A6}{1000}%
\GC{8A16}{92AC}{1000}\GC{8A17}{92AF}{1000}\GC{8A18}{92B1}{1000}\GC{8A1B}{92B6}{1000}\GC{8A2A}{92D7}{1000}%
\GC{8A2D}{92DE}{1000}\GC{8A31}{92E5}{1000}\GC{8A3B}{92FA}{1000}\GC{8A46}{9314}{1000}\GC{8A54}{9332}{1000}%
\GC{8A5E}{9346}{1000}\GC{8A62}{934D}{1000}\GC{8A63}{9350}{1000}\GC{8A66}{9356}{1000}\GC{8A69}{935D}{1000}%
\GC{8A6D}{9365}{1000}\GC{8A70}{936C}{1000}\GC{8A72}{9370}{1000}\GC{8A73}{9372}{1000}\GC{8A9A}{93C3}{1000}%
\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}\GC{8AA3}{93D4}{1000}\GC{8AA4}{93D7}{1000}\GC{8AA5}{93DA}{1000}%
\GlyphSourceBegin{TC}{2}{IQCITR+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<93E6> <8AAA>
<93F7> <8AB2>
<9412> <8ABF>
<9423> <8AC7>
<942E> <8ACB>
<943F> <8AD2>
<9448> <8AD6>
<9496> <8AF8>
<94AD> <8B01>
<94B1> <8B02>
<951C> <8B2C>
<953A> <8B39>
<955E> <8B49>
<956C> <8B4F>
<9585> <8B58>
<9589> <8B5A>
<95B3> <8B6C>
<95BC> <8B70>
<95FA> <8B8A>
<9616> <8B96>
<961E> <8B9A>
<96E7> <8C48>
<9713> <8C61>
<9724> <8C6A>
<9735> <8C73>
<9777> <8C9E>
<977A> <8CA0>
<978E> <8CAC>
<9798> <8CB4>
<979B> <8CB6>
<97A8> <8CBF>
<97AA> <8CC1>
<97B7> <8CC8>
<97D5> <8CDC>
<97E0> <8CE2>
<98C3> <8D85>
<98CA> <8D8A>
<991D> <8DB3>
<9972> <8DEF>
<9A96> <8E94>
<9AC7> <8EAC>
<9B04> <8ECA>
<9B06> <8ECC>
<9B07> <8ECD>
<9B2F> <8EEB>
<9B57> <8F09>
<9B65> <8F12>
<9B67> <8F14>
<9B74> <8F19>
<9BD1> <8F49>
<9BDB> <8F4D>
<9C40> <8F9B>
<9C48> <8F9F>
<9C5B> <8FA8>
<9C61> <8FAD>
<9C65> <8FAF>
<9C68> <8FB0>
<9C6E> <8FB2>
<9C97> <8FC2>
<9CB5> <8FCE>
<9CBD> <8FD1>
<9D09> <8FF0>
<9D11> <8FF4>
<9D1B> <8FF7>
<9D22> <8FF9>
<9D2E> <8FFD>
<9D37> <9000>
<9D49> <9006>
<9D7D> <901A>
<9D90> <9020>
<9D9C> <9023>
<9DB4> <902E>
<9DC0> <9032>
<9DC9> <9035>
<9DD2> <9038>
<9DEA> <9042>
<9DF7> <9047>
<9DFE> <904A>
<9E01> <904B>
<9E0B> <904E>
<9E18> <9052>
<9E1B> <9053>
<9E22> <9055>
<9E3F> <9060>
<9E62> <906D>
<9E70> <9072>
<9E7A> <9075>
<9E80> <9077>
<9E8A> <907A>
<9E9A> <907F>
<9EB9> <908A>
<9EF0> <90AA>
<9F23> <90CE>
<9F49> <90E8>
<9F53> <90ED>
<9F9D> <9119>
<9FC4> <912D>
<A003> <9149>
<A128> <91C7>
<A12E> <91CB>
endbfchar
100 beginbfchar
<A12F> <91CC>
<A131> <91CE>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A1A5> <921E>
<A236> <9285>
<A250> <9296>
<A252> <9298>
<A27A> <92B3>
<A307> <9304>
<A32B> <9319>
<A350> <932F>
<A3D8> <937E>
<A5BE> <947F>
<A6BC> <9577>
<A6D2> <9589>
<A6D4> <958B>
<A6DB> <958F>
<A6E1> <9593>
<A6FB> <95A3>
<A712> <95B1>
<A73F> <95CA>
<A754> <95D5>
<A75D> <95DC>
<A762> <95DE>
<A7DB> <9644>
<A7E7> <964D>
<A7EC> <9650>
<A809> <9664>
<A81D> <9670>
<A823> <9673>
<A827> <9675>
<A836> <967D>
<A851> <968B>
<A869> <9699>
<A86D> <969B>
<A87A> <96A3>
<A884> <96A8>
<A897> <96B1>
<A8E3> <96D6>
<A8F3> <96DC>
<A901> <96E2>
<A903> <96E3>
<A909> <96E8>
<A90F> <96EA>
<A92C> <96F7>
<A952> <9706>
<A987> <971C>
<A9C0> <9732>
<A9F8> <9748>
<AA26> <975E>
<AA33> <9762>
<AA3C> <9769>
<AB33> <97F3>
<AB3A> <97F6>
<AB50> <9801>
<AB57> <9806>
<AB59> <9808>
<AB5B> <980A>
<AB63> <9810>
<AB67> <9812>
<AB69> <9813>
<AB6E> <9817>
<AB71> <9818>
<AB93> <982D>
<ABD0> <9853>
<ABD6> <9858>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<AC44> <98A8>
<ACAD> <98DF>
<AD3F> <9918>
<AE42> <9996>
<AE74> <99AC>
<AE75> <99AD>
<AE7E> <99B3>
<AEAC> <99D5>
<AECF> <99ED>
<AEF0> <9A01>
<AF09> <9A0E>
<AF17> <9A16>
<AF86> <9A4E>
<AF95> <9A57>
<AF9D> <9A5A>
<AFA6> <9A5F>
<B07C> <9AD4>
<B164> <9B3C>
<B194> <9B4F>
<B1D0> <9B6F>
<B4F4> <9D89>
<B6C7> <9E97>
<B6EC> <9EA4>
<B741> <9EC3>
<B868> <9F4A>
<B909> <9F8D>
<E65F> <FF01>
<E666> <FF08>
<E667> <FF09>
endbfchar
5 beginbfchar
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<F512> <8D77>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{8AAA}{93E6}{1000}\GC{8AB2}{93F7}{1000}\GC{8ABF}{9412}{1000}\GC{8AC7}{9423}{1000}\GC{8ACB}{942E}{1000}%
\GC{8AD2}{943F}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8B01}{94AD}{1000}\GC{8B02}{94B1}{1000}%
\GC{8B2C}{951C}{1000}\GC{8B39}{953A}{1000}\GC{8B49}{955E}{1000}\GC{8B4F}{956C}{1000}\GC{8B58}{9585}{1000}%
\GC{8B5A}{9589}{1000}\GC{8B6C}{95B3}{1000}\GC{8B70}{95BC}{1000}\GC{8B8A}{95FA}{1000}\GC{8B96}{9616}{1000}%
\GC{8B9A}{961E}{1000}\GC{8C48}{96E7}{1000}\GC{8C61}{9713}{1000}\GC{8C6A}{9724}{1000}\GC{8C73}{9735}{1000}%
\GC{8C9E}{9777}{1000}\GC{8CA0}{977A}{1000}\GC{8CAC}{978E}{1000}\GC{8CB4}{9798}{1000}\GC{8CB6}{979B}{1000}%
\GC{8CBF}{97A8}{1000}\GC{8CC1}{97AA}{1000}\GC{8CC8}{97B7}{1000}\GC{8CDC}{97D5}{1000}\GC{8CE2}{97E0}{1000}%
\GC{8D77}{F512}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}\GC{8DB3}{991D}{1000}\GC{8DEF}{9972}{1000}%
\GC{8E94}{9A96}{1000}\GC{8EAC}{9AC7}{1000}\GC{8ECA}{9B04}{1000}\GC{8ECC}{9B06}{1000}\GC{8ECD}{9B07}{1000}%
\GC{8EEB}{9B2F}{1000}\GC{8F09}{9B57}{1000}\GC{8F12}{9B65}{1000}\GC{8F14}{9B67}{1000}\GC{8F19}{9B74}{1000}%
\GC{8F49}{9BD1}{1000}\GC{8F4D}{9BDB}{1000}\GC{8F9B}{9C40}{1000}\GC{8F9F}{9C48}{1000}\GC{8FA8}{9C5B}{1000}%
\GC{8FAD}{9C61}{1000}\GC{8FAF}{9C65}{1000}\GC{8FB0}{9C68}{1000}\GC{8FB2}{9C6E}{1000}\GC{8FC2}{9C97}{1000}%
\GC{8FCE}{9CB5}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FF0}{9D09}{1000}\GC{8FF4}{9D11}{1000}\GC{8FF7}{9D1B}{1000}%
\GC{8FF9}{9D22}{1000}\GC{8FFD}{9D2E}{1000}\GC{9000}{9D37}{1000}\GC{9006}{9D49}{1000}\GC{901A}{9D7D}{1000}%
\GC{9020}{9D90}{1000}\GC{9023}{9D9C}{1000}\GC{902E}{9DB4}{1000}\GC{9032}{9DC0}{1000}\GC{9035}{9DC9}{1000}%
\GC{9038}{9DD2}{1000}\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}\GC{904A}{9DFE}{1000}\GC{904B}{9E01}{1000}%
\GC{904E}{9E0B}{1000}\GC{9052}{9E18}{1000}\GC{9053}{9E1B}{1000}\GC{9055}{9E22}{1000}\GC{9060}{9E3F}{1000}%
\GC{906D}{9E62}{1000}\GC{9072}{9E70}{1000}\GC{9075}{9E7A}{1000}\GC{9077}{9E80}{1000}\GC{907A}{9E8A}{1000}%
\GC{907F}{9E9A}{1000}\GC{908A}{9EB9}{1000}\GC{90AA}{9EF0}{1000}\GC{90CE}{9F23}{1000}\GC{90E8}{9F49}{1000}%
\GC{90ED}{9F53}{1000}\GC{9119}{9F9D}{1000}\GC{912D}{9FC4}{1000}\GC{9149}{A003}{1000}\GC{91C7}{A128}{1000}%
\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}\GC{91CE}{A131}{1000}\GC{91CF}{A132}{1000}\GC{91D0}{A134}{1000}%
\GC{91D1}{A135}{1000}\GC{921E}{A1A5}{1000}\GC{9285}{A236}{1000}\GC{9296}{A250}{1000}\GC{9298}{A252}{1000}%
\GC{92B3}{A27A}{1000}\GC{9304}{A307}{1000}\GC{9319}{A32B}{1000}\GC{932F}{A350}{1000}\GC{937E}{A3D8}{1000}%
\GC{947F}{A5BE}{1000}\GC{9577}{A6BC}{1000}\GC{9589}{A6D2}{1000}\GC{958B}{A6D4}{1000}\GC{958F}{A6DB}{1000}%
\GC{9593}{A6E1}{1000}\GC{95A3}{A6FB}{1000}\GC{95B1}{A712}{1000}\GC{95CA}{A73F}{1000}\GC{95D5}{A754}{1000}%
\GC{95DC}{A75D}{1000}\GC{95DE}{A762}{1000}\GC{9644}{A7DB}{1000}\GC{964D}{A7E7}{1000}\GC{9650}{A7EC}{1000}%
\GC{9664}{A809}{1000}\GC{9670}{A81D}{1000}\GC{9673}{A823}{1000}\GC{9675}{A827}{1000}\GC{967D}{A836}{1000}%
\GC{968B}{A851}{1000}\GC{9699}{A869}{1000}\GC{969B}{A86D}{1000}\GC{96A3}{A87A}{1000}\GC{96A8}{A884}{1000}%
\GC{96B1}{A897}{1000}\GC{96D6}{A8E3}{1000}\GC{96DC}{A8F3}{1000}\GC{96E2}{A901}{1000}\GC{96E3}{A903}{1000}%
\GC{96E8}{A909}{1000}\GC{96EA}{A90F}{1000}\GC{96F7}{A92C}{1000}\GC{9706}{A952}{1000}\GC{971C}{A987}{1000}%
\GC{9732}{A9C0}{1000}\GC{9748}{A9F8}{1000}\GC{975E}{AA26}{1000}\GC{9762}{AA33}{1000}\GC{9769}{AA3C}{1000}%
\GC{97F3}{AB33}{1000}\GC{97F6}{AB3A}{1000}\GC{9801}{AB50}{1000}\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}%
\GC{980A}{AB5B}{1000}\GC{9810}{AB63}{1000}\GC{9812}{AB67}{1000}\GC{9813}{AB69}{1000}\GC{9817}{AB6E}{1000}%
\GC{9818}{AB71}{1000}\GC{982D}{AB93}{1000}\GC{9853}{ABD0}{1000}\GC{9858}{ABD6}{1000}\GC{985E}{ABE2}{1000}%
\GC{9867}{ABF4}{1000}\GC{986F}{AC01}{1000}\GC{98A8}{AC44}{1000}\GC{98DF}{ACAD}{1000}\GC{9918}{AD3F}{1000}%
\GC{9996}{AE42}{1000}\GC{99AC}{AE74}{1000}\GC{99AD}{AE75}{1000}\GC{99B3}{AE7E}{1000}\GC{99D5}{AEAC}{1000}%
\GC{99ED}{AECF}{1000}\GC{9A01}{AEF0}{1000}\GC{9A0E}{AF09}{1000}\GC{9A16}{AF17}{1000}\GC{9A4E}{AF86}{1000}%
\GC{9A57}{AF95}{1000}\GC{9A5A}{AF9D}{1000}\GC{9A5F}{AFA6}{1000}\GC{9AD4}{B07C}{1000}\GC{9B3C}{B164}{1000}%
\GC{9B4F}{B194}{1000}\GC{9B6F}{B1D0}{1000}\GC{9D89}{B4F4}{1000}\GC{9E97}{B6C7}{1000}\GC{9EA4}{B6EC}{1000}%
\GC{9EC3}{B741}{1000}\GC{9F4A}{B868}{1000}\GC{9F8D}{B909}{1000}\GC{FF01}{E65F}{1000}\GC{FF08}{E666}{1000}%
\GC{FF09}{E667}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}%

\GlyphFace{TC}
\AddChapter{about}{About this book}{}
\AddChapter{contents}{Contents}{}
\AddChapter{p1}{The memorial}{上大明曆表}
\AddChapter{s0}{What is wrong, and two changes}{祖沖之上表：改易之意有二}
\AddChapter{s1}{Three rules, and a request}{祖沖之上表：設法之情有三}
\AddChapter{p2}{The system}{大明曆法}
\AddChapter{s2}{The numbers of the new system}{曆法}
\AddChapter{s3}{New moons and the intercalary month}{朔望與閏月}
\AddChapter{s4}{The solar terms}{二十四氣}
\AddChapter{s5}{Where the Sun and the Moon stand}{日月所在}
\AddChapter{s6}{The uneven motion of the Moon}{月行遲疾}
\AddChapter{s7}{The two paths, and when there is an eclipse}{月行陰陽與交食}
\AddChapter{s8}{The moment of the eclipse}{交食加時}
\AddChapter{s9}{Shadows, day and night, and the stars}{晷影、漏刻、中星}
\AddChapter{s10}{The five planets: the rules}{推五星術}
\AddChapter{s11}{The five planets one by one}{五星行度}
\AddChapter{s12}{Where all counts begin}{上元}
\AddChapter{p3}{The debate}{戴法興議，祖沖之辯}
\AddChapter{s13}{Dai Faxing objects: the solstice does not move}{戴法興議一：冬至所在}
\AddChapter{s14}{Dai Faxing objects: the months, and the north}{戴法興議二、三：章法、虛為北中}
\AddChapter{s15}{Dai Faxing objects: the epoch and the Moon}{戴法興議四、五、六：上元、遲疾、交會}
\AddChapter{s16}{Zu Chongzhi answers: the six points}{祖沖之辯折：總目}
\AddChapter{s17}{First answer: how old are the ancient calendars?}{辯一：古曆真偽}
\AddChapter{s18}{First answer: the star of midwinter}{辯一：日短星昴}
\AddChapter{s19}{First answer: four eclipses of the Moon}{辯一：月蝕檢日}
\AddChapter{s20}{First answer: stars in the Book of Odes}{辯一：流火、定中}
\AddChapter{s21}{First answer: what north and south mean in the sky}{辯一：列宿分方}
\AddChapter{s22}{Second answer: the length of the year}{辯二：測景定冬至、章法}
\AddChapter{s23}{Third answer: the middle of the north}{辯三：虛為北中}
\AddChapter{s24}{Fourth answer: the first year}{辯四：上元甲子}
\AddChapter{s25}{Fifth answer: one beginning for all motions}{辯五：七曜同元}
\AddChapter{s26}{Sixth answer: the two periods of the Moon}{辯六：遲疾陰陽}
\AddChapter{s27}{How it ended}{宮車晏駕}
\AddChapter{s28}{Notes of the eighteenth-century editors}{考證}
\AddChapter{p4}{What the old histories tell of him}{史傳}
\AddChapter{s29}{How large is the circle?}{圓周率}
\AddChapter{s30}{His life}{祖沖之傳}
\AddChapter{s31}{How his system came into use}{梁、陳用祖沖之曆}
\AddChapter{notes}{Notes}{}
\AddChapter{words}{Glossary}{}
\AddChapter{original}{The Chinese text}{}
\AddChapter{readings}{Readings}{}
\AddChapter{earlier}{Who worked on these texts before}{}
\AddChapter{made}{How the English was made}{}
\AddChapter{edition}{Text, sources, and credits}{}

\renewcommand{\ENtitle}{Zu Chongzhi, \emph{A New Reckoning of the Heavens}}
\begin{document}
\pagestyle{nila}
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{Zu Chongzhi, A New Reckoning of the Heavens}
\ENhead{\Series{CHINESE AND ENGLISH}}\vskip 8mm\SAhead{\fontsize{27}{40}\selectfont\color{Ink}祖沖之}\SAhead{\fontsize{13.4}{21}\selectfont\color{Ink}大明曆：上表，曆法，辯難}\vskip 5mm\ENhead{\fontsize{25}{30}\selectfont\color{Ink}Zu Chongzhi}\vskip 3pt\ENhead{\fontsize{18}{23}\selectfont\color{Ink}A New Reckoning of the Heavens}\vskip 4pt\ENhead{\fontsize{12.4}{16.4}\selectfont\color{Ink}His memorial of the year 462, the rules and tables of his astronomical system, the debate about it at court, and what the old histories tell of him}\vskip 5mm\Rule\vskip 5mm
{\ENset\fontsize{11}{15.6}\selectfont\noindent In 462 an official of thirty-three handed the emperor of China a new astronomical system. He had measured the shadow at the winter solstice himself, had made the year shorter and the cycle of leap months finer, and, as the first to do so, had let the solstice move slowly backward among the stars. The emperor’s favorite, Dai Faxing, called it an attack on what the ancients had fixed for all time. Zu Chongzhi answered him point by point, with eclipses, shadows, and calculations. The \emph{Book of Song} has kept the whole debate, and with it every rule and table of the system, from the new moon to the five planets. At the end stands what other histories tell of him: how closely he measured the circle, his carriage that always pointed south, and how his system came into use ten years after his death.\par}\vskip 6mm
\begin{multicols}{2}\raggedcolumns\textwidth\linewidth
\CRow{about}{0}{About this book}{}{0}
\CRow{contents}{0}{Contents}{}{0}
\CRow{p1}{0}{The memorial}{}{0}
\CRow{p2}{0}{The system: its numbers, rules, and tables}{}{0}
\CRow{p3}{0}{The debate at court}{}{0}
\CRow{p4}{0}{What the old histories tell of him}{}{0}
\CRow{notes}{0}{Notes}{}{0}
\CRow{words}{0}{Glossary}{}{0}
\CRow{original}{0}{The Chinese text}{}{0}
\CRow{readings}{0}{Readings}{}{0}
\CRow{earlier}{0}{Who worked on these texts before}{}{0}
\CRow{made}{0}{How the English was made}{}{0}
\CRow{edition}{0}{Text, sources, and credits}{}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.6}{11.4}\selectfont\color{Ink}\noindent\textbf{Earlier work.} In Chinese, the works of Zu Chongzhi were collected and explained by Yan Dunjie (written until 1957, printed in 2000). In English there are retellings by Yoshio Mikami (1913), a translation of the passage on the circle by Akira Kobori (1976), three sentences of the debate in the biography at the MacTutor History of Mathematics Archive, and a study by Daniel Patrick Morgan (2024). A translation of the whole memorial, the rules, or the debate into English or another Western language is not known to us. See \Go{earlier}{Who worked on these texts before}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Memorial and debate: Chinese text AI-transcribed from two manuscripts of the imperial library and compared, glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high); English read beside the Chinese by Anthropic Claude Opus 5.6 (effort high). Rules and tables: transcribed, translated, and calculated by Claude Opus 5.6 (effort extra high). Notes by Claude Opus 5.6 (effort extra high). Later reports, comparison with the \emph{Book of Southern Qi} and the modern edition, corrections, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{}{}\Full{\textbf{The man.} Zu Chongzhi (429–500) lived in the south of China, for the most part in the capital, today’s Nanjing. He was an official, an engineer, and, as the \emph{Book of Sui} says, the best among those who reckon. His mathematical book is lost. This edition has everything of his that stands in the \emph{Book of Song}, and from three other histories his value of $\pi$, his life, and the later fate of the system.}
\Full{\textbf{The system.} A Chinese astronomical system is a list of numbers and a set of rules. With them one calculates the months and the leap months, the solstices, the places of the Sun, the Moon, and the five planets, and eclipses. Everything is counted from one moment in the far past at which, by the rules, all motions began together. The court issued the calendar every year, and so a new system was an affair of state. The one in use in 462 was not yet twenty years old, and Zu found that it had already drifted away from the sky.}
\Full{\textbf{What was new.} Zu put 144 leap months into 391 years, where the ancients had 7 in 19. He was the first to build into a system that the Sun at midwinter does not come back quite to the same star: the solstice moves slowly backward. We call this precession. He has one \emph{du} in almost 46 years; in truth it takes about 71. And he let every count, those of the Moon and the planets too, begin at one and the same epoch. His month is right to a quarter of a second, and his year to less than a minute.}
\Full{\textbf{The debate.} The emperor asked for opinions, and only Dai Faxing gave one, the man whom everybody feared. His case is not a foolish one. What the ancients fixed, he says, was meant to hold for all time; whoever changes it for a small error will have to change it again and again. Zu quotes him sentence by sentence and answers with observations: old records of the shadow and his own, four eclipses of the Moon, stars in the \emph{Book of Odes}. On the solstice and the length of the year Zu is right. On the uneven motion of the Sun Dai was right and Zu was not.}
\Full{\textbf{How to read it.} Passages 1 to 5 are the memorial, 6 is the list of numbers, 6.1 to 6.29 are the rules and tables, 7 is the epoch, 8 to 40 are the debate, 41 to 48 the later reports. A click on a number leads to the same passage in Chinese. A small label at the right leads to the notes, which explain names and words and calculate the numbers again. In the notes on the rules one example, the year 463, goes through all the steps, so that the whole system can be followed with pencil and paper. Square brackets hold what we have added. Beside a number they give the right value where the manuscripts have a slip.}
\Full{\textbf{Measures.} A \emph{du} is the distance that the Sun moves among the stars in a day, a little less than one of our degrees. The sky is divided along the equator into 28 \emph{lodges} of different width, named after groups of stars; “11 du of Dou” is the eleventh du of the lodge Dou. A day has 100 \emph{ke}. Days are counted in a cycle of sixty names, from \emph{jiazi} to \emph{guihai}. A shadow is measured in \emph{zhang}, \emph{chi}, \emph{cun}, and \emph{fen}, each a tenth of the one before; a \emph{chi} was then about 24½ centimeters.}

\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{}{目錄}
\CRow{about}{0}{About this book}{}{-.35}
\CRow{p1}{0}{The memorial}{}{-.35}
\CRow{s0}{5}{What is wrong, and two changes}{}{-.35}
\CRow{s1}{5}{Three rules, and a request}{}{-.35}
\CRow{p2}{0}{The system}{}{-.35}
\CRow{s2}{5}{The numbers of the new system}{}{-.35}
\CRow{s3}{5}{New moons and the intercalary month}{}{-.35}
\CRow{s4}{5}{The solar terms}{}{-.35}
\CRow{s5}{5}{Where the Sun and the Moon stand}{}{-.35}
\CRow{s6}{5}{The uneven motion of the Moon}{}{-.35}
\CRow{s7}{5}{The two paths, and when there is an eclipse}{}{-.35}
\CRow{s8}{5}{The moment of the eclipse}{}{-.35}
\CRow{s9}{5}{Shadows, day and night, and the stars}{}{-.35}
\CRow{s10}{5}{The five planets: the rules}{}{-.35}
\CRow{s11}{5}{The five planets one by one}{}{-.35}
\CRow{s12}{5}{Where all counts begin}{}{-.35}
\CRow{p3}{0}{The debate}{}{-.35}
\CRow{s13}{5}{Dai Faxing objects: the solstice does not move}{}{-.35}
\CRow{s14}{5}{Dai Faxing objects: the months, and the north}{}{-.35}
\CRow{s15}{5}{Dai Faxing objects: the epoch and the Moon}{}{-.35}
\CRow{s16}{5}{Zu Chongzhi answers: the six points}{}{-.35}
\CRow{s17}{5}{First answer: how old are the ancient calendars?}{}{-.35}
\CRow{s18}{5}{First answer: the star of midwinter}{}{-.35}
\CRow{s19}{5}{First answer: four eclipses of the Moon}{}{-.35}
\CRow{s20}{5}{First answer: stars in the Book of Odes}{}{-.35}
\CRow{s21}{5}{First answer: what north and south mean in the sky}{}{-.35}
\CRow{s22}{5}{Second answer: the length of the year}{}{-.35}
\CRow{s23}{5}{Third answer: the middle of the north}{}{-.35}
\CRow{s24}{5}{Fourth answer: the first year}{}{-.35}
\CRow{s25}{5}{Fifth answer: one beginning for all motions}{}{-.35}
\CRow{s26}{5}{Sixth answer: the two periods of the Moon}{}{-.35}
\CRow{s27}{5}{How it ended}{}{-.35}
\CRow{s28}{5}{Notes of the eighteenth-century editors}{}{-.35}
\CRow{p4}{0}{What the old histories tell of him}{}{-.35}
\CRow{s29}{5}{How large is the circle?}{}{-.35}
\CRow{s30}{5}{His life}{}{-.35}
\CRow{s31}{5}{How his system came into use}{}{-.35}
\CRow{notes}{0}{Notes}{}{-.35}
\CRow{words}{0}{Glossary}{}{-.35}
\CRow{original}{0}{The Chinese text}{}{-.35}
\CRow{readings}{0}{Readings}{}{-.35}
\CRow{earlier}{0}{Who worked on these texts before}{}{-.35}
\CRow{made}{0}{How the English was made}{}{-.35}
\CRow{edition}{0}{Text, sources, and credits}{}{-.35}

\clearpage
\HeadB{p1}{The memorial}{The memorial}{}{上大明曆表}{}
\HeadC{s0}{What is wrong, and two changes}{Passages 1–3}{What is wrong, and two changes}{}{祖沖之上表：改易之意有二}
\OrigHead{\SA{祖沖之上表：改易之意有二}}
\Guide{Zu tells the emperor that the official system no longer agrees with the sky. He changes the rule for the extra months, and he lets the place of the winter solstice move among the stars.}
\Pr{\AtKey{eP01}\Mk{mP01}{1}{8}{0}{0}}{\hyperlink{oP01}{\color{Ochre}1}}{In the sixth year of the Daming era, Zu Chongzhi, Staff Clerical Officer of South Xu Province, submitted a memorial saying: “The ancient astronomical systems are coarse and discrepant, far from precise and close; the various schools are tangled in dispute, and none has ascertained the essentials. What He Chengtian memorialized aimed at reform, yet the rules he set up were summary and abbreviated, and today they have already drifted far off. Checking his system, I have observed its errors in three respects: the positions of the Sun and Moon are off by 3 du; the gnomon shadows at the two solstices miss by nearly a full day; and the visibility and invisibility of the Five Planets err by as much as forty days, while their stations, retrogradations, advances, and retreats sometimes shift across two lodges. When equinoxes and solstices go astray, solar terms and intercalations lose their proper place; when lodge positions diverge from heaven, observation has no standard to go by. Born into a sage reign and fortunate to live in a flourishing age, I venture in my blind folly to found a new astronomical system. Respectfully, I set forth two reasons for changing the old constants and three considerations in framing the rules.}
\Pr{\AtKey{eP02}\Mk{mP02}{9}{12}{0}{0}}{\hyperlink{oP02}{\color{Ochre}2}}{As for the two changes: First, under the old rule a single Rule Cycle of 19 years has 7 intercalary months. That number of intercalations is slightly too large, so after two hundred years the calendar consistently falls off by a day. Once solar terms and intercalations shift, the rules have to be changed again; the repeated alterations of astronomical canons truly stem from this clause. I now revise the Rule Cycle so that 391 years contain 144 intercalary months. This brings calculations backward into agreement with Zhou and Han records and allows future use in perpetuity without further drift.}
\Pr{\AtKey{eP03}\Mk{mP03}{13}{22}{0}{0}}{\hyperlink{oP03}{\color{Ochre}3}}{Second, the Canon of Yao says: ‘The day is at its shortest and the star is Mao; thereby determine midwinter.’ Reckoning from this, at winter solstice in the Tang era of Yao the Sun stood some 50 du to the left of its present lodge. At the beginning of the Han dynasty they used the Qin calendar, and at winter solstice the Sun stood at 6 du of Qianniu; when Emperor Wu of Han established the Taichu system, at winter solstice the Sun stood at the beginning of Niu; under the Later Han Sifen rules, at winter solstice the Sun stood at 22 du of Dou; in Jin times Jiang Ji checked the Sun by lunar eclipses and found that winter solstice lay at 17 du of Dou; and today, cross-checking by culminating stars and testing by eclipsed full moons, the Sun on the day of winter solstice stands at 11 du of Dou. Reckoned overall, in less than a hundred years the difference reaches 2 du. All the old rules forced the winter-solstice Sun to keep a fixed place. Once heaven’s numbers shifted, the lodge positions of the Seven Luminaries gradually diverged from the calendar; once the discrepancy grew plain, the system had to be remade, matching only a single era and unable to reach far across time. Unceasing revisions arose from this clause as well. I now let the position of winter solstice shift slightly year by year; checking backward against the Han observational records, every one matches closely, and in long future use there will be no need for repeated reforms.}
\HeadC{s1}{Three rules, and a request}{Passages 4–5}{Three rules, and a request}{}{祖沖之上表：設法之情有三}
\OrigHead{\SA{祖沖之上表：設法之情有三}}
\Guide{All motions are to begin together, in a year and at a place that bear the first names of their cycles. Zu defends his large numbers and asks that experts examine the system.}
\Pr{\AtKey{eP04}\Mk{mP04}{23}{31}{0}{0}}{\hyperlink{oP04}{\color{Ochre}4}}{As for the three considerations in framing the rules: First, zi is the head of the twelve stations, its place lies due north, its hexagram line corresponds to Initial Nine, and it marks the beginning of the rising qi; Lodge Xu lies at the center of the arrayed northern lodges, so when primordial qi first stirs it ought to reside in this station. The earlier scholar Yu Xi discussed the meaning of this in full. In the present system, the position of the Sun at the High Epoch starts from 1 du of Xu. Second, among stem-and-branch designations jiazi comes first, so when an astronomical system sets up its epoch it ought to fall in that year; yet among all eleven astronomical systems used across generations since the Yellow Emperor, not one had its High Epoch year bear that name. In the present system, the High Epoch falls in the year jiazi. Third, in the year of the High Epoch every computational sequence inside the system ought to take that moment as its common start; yet in the Jingchu system the eclipse-node and lunar-speed sequences still inserted Era Offsets, bringing only the conjunctions and the solar terms into line, so that its clauses and sequences ran at cross-purposes and fell short of ancient intent. In the rules I now frame, the Sun, the Moon, the Five Planets, nodal conjunctions, and slow-and-fast motion all take the beginning of the High Epoch year as their origin. Thus the radiance of conjoined jade disks is trustworthy and verified, and the brilliance of strung pearls is found right there; all streams share a single source, and this is truly more exact than the ancient methods.}
\Pr{\AtKey{eP05}\Mk{mP05}{32}{35}{0}{0}}{\hyperlink{oP05}{\color{Ochre}5}}{Measuring to fix the form and relying on verified effects: celestial phenomena shine forth clearly, and tests with the measured gnomon can be calculated; stirring qi is subtle and hidden, yet watching with the inch-calibrated pitch-pipe does not err. What I have now established is easy to verify and trust. Yet because I have thoroughly refined the system from beginning to end and aimed above all at order and precision, in reforming the old and introducing the new some parts are compact and others intricate. Where a clause uses compact numbers, its principle gives me no cause for misgiving; where my intent uses intricate numbers, that too is by no means misguided. Why is this? Cycles and intercalations are uneven, and each quantity carries a fractional remainder; by the very nature of fractions, unless they are fine-grained they cannot be precise. For that reason I begrudge even the finest hairbreadth in order to preserve a standard capable of reaching subtleties, and I do not shrink from cumulative calculation in order to fashion an enduring institution. It is not that I thought about it without understanding, or knew better and would not change. Yet I humbly fear that appraisals differ in approval and disapproval, habitually revering the distant while slighting the near; and that judgments divide over right and wrong, sometimes prizing what enters the ear while ignoring what stands before the eye. Therefore I exhaust my view through pipe and crack, bowing down to wash away doubts over agreement and divergence, and lay bare my heart before the sun and moon, looking upward in hope of the light that falls on mallow and bean leaves. Should there be one part in ten thousand worth adopting in what I present, I humbly pray that it be circulated to the officials of the ministries and granted thorough examination, hoping to offer a tiny weight’s worth toward augmenting the grand canons of this reign.”}
\HeadB{p2}{The system}{The system}{}{大明曆法}{}
\HeadC{s2}{The numbers of the new system}{Passage 6}{The numbers of the new system}{}{曆法}
\OrigHead{\SA{曆法}}
\Guide{The constants from which everything is calculated: the year, the month, the circle of the sky, and the two other periods of the Moon. The notes give the divisions and today’s values.}
\Pr{\AtKey{eP06}\Mk{mP06}{36}{44}{0}{0}}{\hyperlink{oP06}{\color{Ochre}6}}{Rules of the Astronomical System: From High Epoch jiazi down to guimao, the seventh year of the Daming era of Song, 51,939 years have elapsed, exclusive of the current year. Epoch Divisor: 592,365. Era Divisor: 39,491. Rule Years: 391. Rule Months: 4,836. Rule Intercalations: 144. Intercalation Base: 12. Month Dividend: 116,321. Day Divisor: 3,939. Sexagenary Remainder: 207,044. Annual Remainder: 9,589. Extinction-Day Dividend: 3,605,951. Extinction-Day Divisor: 51,761. Celestial Circumference: 14,424,664. Lodge Xu Fraction: 10,449. Motion-Fraction Divisor: 23. Sub-Fraction Divisor: 1,717. Anomalistic Circuit: 726,810. Nodal Circuit: 717,777. Common Lunar Divisor: 26,377. Equation Divisor: 39.}
\HeadC{s3}{New moons and the intercalary month}{Passages 6.1–6.3}{New moons and the intercalary month}{}{朔望與閏月}
\OrigHead{\SA{朔望與閏月}}
\Guide{How many months and days have passed since the epoch, on which day the eleventh month begins, and when a year gets a thirteenth month.}
\Pr{\AtKey{eS01}\Mk{mS01}{45}{50}{0}{0}}{\hyperlink{oS01}{\color{Ochre}6.1}}{Rule for calculating the new moon: Set out the number of years since the High Epoch, exclusive of the current year, and multiply it by the Rule Months. Each full Rule Years in the product makes one accumulated month; what is left is the Intercalary Remainder. If the Intercalary Remainder is 247 or more, the year has an intercalary month. Multiply the accumulated months by the Month Dividend. Each full Day Divisor in the product makes one accumulated day; what is left is the Lesser Remainder. Cast out sixties from the accumulated days; what is left is the Greater Remainder. Count the Greater Remainder off from jiazi, exclusive [so that the day after the last one counted is meant]: this is the new moon of the eleventh month, the Astronomical First Month of the year sought. If the Lesser Remainder is 1,849 or more, the month is long.}
\Pr{\AtKey{eS02}\Mk{mS02}{51}{52}{0}{0}}{\hyperlink{oS02}{\color{Ochre}6.2}}{To find the next month: Add 29 to the Greater Remainder and 2,090 to the Lesser Remainder. When the [Lesser] Remainder reaches the Day Divisor, carry one to the Greater Remainder; when the Greater Remainder reaches sixty, cast the sixty out. Count off as before: this is the new moon of the next month. To find the quarters and the full moon: To the new moon add 7 in the Greater Remainder, 1,507 in the Lesser Remainder, and 1 sub-fraction. When the sub-fractions reach 4, carry one to the Lesser Remainder; when the Lesser Remainder reaches the Day Divisor, carry one to the Greater Remainder. Count off as before: this is the day of the first quarter. Add the same again for the full moon, again for the last quarter, and again for the new moon of the following month.}
\Pr{\AtKey{eS03}\Mk{mS03}{53}{54}{0}{0}}{\hyperlink{oS03}{\color{Ochre}6.3}}{Rule for calculating the intercalary month: Subtract the Intercalary Remainder from the Rule Years. Each full Intercalation Base in what is left makes one month. Count off from the Astronomical First Month, exclusive: there the intercalary month stands. The intercalary month may come sooner or later than this; what decides is that it contains no medial qi.}
\HeadC{s4}{The solar terms}{Passages 6.4–6.6}{The solar terms}{}{二十四氣}
\OrigHead{\SA{二十四氣}}
\Guide{The day of the winter solstice and the other 23 divisions of the year, the days that belong to Earth, and the “extinction days.”}
\Pr{\AtKey{eS04}\Mk{mS04}{55}{57}{0}{0}}{\hyperlink{oS04}{\color{Ochre}6.4}}{Rule for calculating the 24 solar terms: Set out the number of years since the High Epoch, exclusive of the current year, and multiply it by the Sexagenary Remainder. Each full Era Divisor in the product makes one accumulated day; what is left is the Lesser Remainder. Cast out sixties from the accumulated days; what is left is the Greater Remainder. Count the Greater Remainder off from jiazi, exclusive: this is the day of Winter Solstice in the eleventh month, the Astronomical First Month. To find the next solar term: Add 15 to the Greater Remainder, 8,626 to the Lesser Remainder, and 5 sub-fractions. When the sub-fractions reach 6, carry one to the Lesser Remainder; when the Lesser Remainder reaches the Era Divisor, carry one to the Greater Remainder. Count off as before: this is the day of the next solar term.}
\Pr{\AtKey{eS05}\Mk{mS05}{58}{59}{0}{0}}{\hyperlink{oS05}{\color{Ochre}6.5}}{To find the days on which Earth takes charge: To Winter Solstice add 27 in the Greater Remainder and 15,528 in the Lesser Remainder: this is the day on which Earth takes charge in the last month of winter. Add 91 more in the Greater Remainder and 12,270 in the Lesser Remainder: this is the next day on which Earth takes charge.}
\Pr{\AtKey{eS06}\Mk{mS06}{60}{62}{0}{0}}{\hyperlink{oS06}{\color{Ochre}6.6}}{Rule for calculating the extinction days: Multiply the Lesser Remainder of Winter Solstice by 90 and subtract the product from the Extinction-Day Dividend. Each full Extinction-Day Divisor in what is left makes one day; what is then left is the day remainder. Count the days off from Winter Solstice, exclusive: this is an extinction day. To find the next extinction day: Add 69 days and a day remainder of 34,442. When the remainder reaches the Extinction-Day Divisor, carry one day: this is the next extinction day. When no day remainder is left, it is called a day of total extinction.}
\HeadC{s5}{Where the Sun and the Moon stand}{Passages 6.7–6.8}{Where the Sun and the Moon stand}{}{日月所在}
\OrigHead{\SA{日月所在}}
\Guide{The place of the Sun among the stars at the midnight of the new moon, and the place of the Moon behind it. Both are still thought to move evenly.}
\Pr{\AtKey{eS07}\Mk{mS07}{63}{66}{0}{0}}{\hyperlink{oS07}{\color{Ochre}6.7}}{Rule for calculating the du where the Sun stands: Multiply the accumulated days of the new moon by the Era Divisor; this is the Du Dividend. Cast out the Celestial Circumference. Each full Era Divisor in what is left makes one accumulated du; what is then left is the du remainder. Count off from 1 du of Xu, subtract one lodge after another, exclusive: this is the du where the Sun stands at midnight at the new moon of the eleventh month, the Astronomical First Month. To find the next month: For a long month add 30 du, for a short month add 29 du; on entering Xu subtract the fraction of a du. To find the motion-fractions: Divide the du remainder by the Sub-Fraction Divisor. The quotient is the motion-fractions; what is left is the sub-fractions. When the sub-fractions reach their divisor, carry one to the motion-fractions; when the motion-fractions reach theirs, carry one du. To find the next day: Add 1 du; on entering Xu subtract 6 motion-fractions and 147 sub-fractions.}
\Pr{\AtKey{eS08}\Mk{mS08}{67}{68}{0}{0}}{\hyperlink{oS08}{\color{Ochre}6.8}}{Rule for calculating the du where the Moon stands: Multiply the Lesser Remainder of the new moon by 124; this is the du remainder. Then multiply the Lesser Remainder of the new moon by 860; this is the minute parts. When the minute parts reach the Month Dividend, carry one to the du [remainder]; when the du remainder reaches the Era Divisor, it makes one du. Subtract this from the place of the Sun at midnight at the new moon: this is the du where the Moon stands. To find the next month: For a long month add 35 du, a du remainder of 31,834, and 77,967 minute parts; for a short month add 22 du, a du remainder of 17,261, and 63,736 minute parts. On entering Xu subtract the [fraction of a] du.}
\HeadC{s6}{The uneven motion of the Moon}{Passages 6.9–6.11}{The uneven motion of the Moon}{}{月行遲疾}
\OrigHead{\SA{月行遲疾}}
\Guide{A table of 28 days for the fast and the slow motion of the Moon, with the rules for using it.}
\Pr{\AtKey{eS09}\Mk{mS09}{69}{72}{0}{0}}{\hyperlink{oS09}{\color{Ochre}6.9}}{The slow-and-fast table: the motion of the Moon in 28 days}
\begin{TabSetEn}\TabW=\dimexpr\textwidth-8\tabcolsep\relax\begin{longtable}{@{}>{\raggedleft\arraybackslash\hangindent=2mm}p{0.0550\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1750\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1700\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.4200\TabW}>{\raggedleft\arraybackslash\hangindent=2mm}p{0.1800\TabW}@{}}
\toprule \TabHead{Day} & \TabHead{Motion in the day} & \TabHead{Rate} & \TabHead{Accumulated parts} & \TabHead{Difference Divisor}\\[2pt]\midrule\endhead
\bottomrule\endfoot
1 & 14 du 13 & increase 70 & expansion begins & 5,304\\
2 & 14 du 11 & increase 65 & expansion 1,842,316 & 5,270\\
3 & 14 du 8 & increase 57 & expansion 3,550,706 & 5,219\\
4 & 14 du 4 & increase 47 & expansion 5,058,300 [5,058,208] & 5,151\\
5 & 13 du 21 [22] & increase 34 & expansion 6,297,857 & 5,066\\
6 & 13 du 17 & increase 22 & expansion 7,202,691 & 4,981\\
7 & 13 du 11 & increase 6 & expansion 7,772,111 [7,772,710] & 4,879\\
8 & 13 du 5 & decrease 9 & expansion 7,940,952 & 4,777\\
9 & 12 du 22 & decrease 24 & expansion 7,707,415 & 4,675\\
10 & 12 du 16 & decrease 39 & expansion 7,072,100 & 4,573\\
11 & 12 du 11 & decrease 52 & expansion 6,035,007 & 4,488\\
12 & 12 du 8 & decrease 60 & expansion 4,663,100 & 4,437\\
13 & 12 du 6 & decrease 65 & expansion 3,090,303 & 4,403\\
14 & 12 du 4 & decrease 70 & expansion 1,383,580 & 4,369\\
15 & 12 du 5 & increase 67 & contraction 457,069 & 4,386\\
16 & 12 du 7 & increase 62 & contraction 2,230,755 & 4,420\\
17 & 12 du 10 & increase 55 & contraction 3,870,054 [3,870,514] & 4,471\\
18 & 12 du 14 & increase 44 & contraction 5,319,385 [5,309,385] & 4,539\\
19 & 12 du 19 & increase 32 & contraction 6,480,404 & 4,624\\
20 & 13 du 1 & increase 19 & contraction 7,316,608 & [4,709]\\
21 & 13 du 7 & increase 4 & contraction 7,817,996 & 4,811\\
22 & 13 du 13 & decrease 11 & contraction 7,917,607 & 4,913\\
23 & 13 du 19 & decrease 27 & contraction 7,615,440 & 5,015\\
24 & 14 du 1 & decrease 39 & contraction 6,901,495 [6,911,495] & 5,100\\
25 & 14 du 16 [6] & decrease 52 & contraction 5,872,735 & 5,185\\
26 & 14 du 10 & decrease 62 & contraction 4,499,159 & 5,253\\
27 & 14 du 12 & decrease 67 & contraction 2,857,732 & 5,287\\
28 & 14 du 14 & decrease 74 & contraction 1,082,379 & 5,331 [5,321]\\
\end{longtable}\end{TabSetEn}
\TabNote{The motion is given in du and motion-fractions. Where a number of the manuscripts is wrong or missing, the right one stands beside it in square brackets. The last day is not complete: the period ends after 27 days and 14,631 of 26,377 parts.}
\Pr{\AtKey{eS10}\Mk{mS10}{73}{74}{0}{0}}{\hyperlink{oS10}{\color{Ochre}6.10}}{Rule for calculating the entry into the slow-and-fast table: Multiply the accumulated days of the new moon by the Common Lunar Divisor; this is the Common Dividend. Cast out the Anomalistic Circuit. Each full Common Lunar Divisor in what is left makes one day; what is then left is the day remainder. Count the days off, exclusive: this is the day of the table that has been entered at midnight at the new moon of the eleventh month, the Astronomical First Month. To find the next month: For a long month add 2 days, for a short month add 1 day, and for both a day remainder of 11,746. When the table is full, with 27 days and a day remainder of 14,631, cast this out. To find the next day: Add 1 day.}
\Pr{\AtKey{eS11}\Mk{mS11}{75}{76}{0}{0}}{\hyperlink{oS11}{\color{Ochre}6.11}}{To find the corrected du where the Sun [read: the Moon] stands: Multiply the day remainder of the entry at midnight by the rate of decrease or increase, and by the product decrease or increase the accumulated parts of expansion or contraction. Divide by the Equation Divisor. Each full Era Divisor in the quotient makes one du; what is left is the du remainder. In expansion add this to the du and remainder of the mean motion, in contraction subtract it: this is the corrected du. If the sum reaches the divisor, or if there is too little to subtract from, carry or borrow an Era Divisor. Du and motion-fractions are found by the rule above. To find the next day, add the motion of the day that has been entered in the slow-and-fast table; at Xu subtract the fraction by the rule above.}
\HeadC{s7}{The two paths, and when there is an eclipse}{Passages 6.12–6.15}{The two paths, and when there is an eclipse}{}{月行陰陽與交食}
\OrigHead{\SA{月行陰陽與交食}}
\Guide{A table for the distance of the Moon from the Sun’s path, and the rule that tells from it whether a new or full moon brings an eclipse.}
\Pr{\AtKey{eS12}\Mk{mS12}{77}{78}{0}{0}}{\hyperlink{oS12}{\color{Ochre}6.12}}{The yin-yang table: the distance of the Moon from the Sun’s path}
\begin{TabSetEn}\TabW=\dimexpr\textwidth-4\tabcolsep\relax\begin{longtable}{@{}>{\raggedleft\arraybackslash\hangindent=2mm}p{0.0700\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2200\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.3600\TabW}@{}}
\toprule \TabHead{Day} & \TabHead{Rate of decrease or increase} & \TabHead{Combined Number (twelfths of a du)}\\[2pt]\midrule\endhead
\bottomrule\endfoot
1 & increase 16 & begins\\*
2 & increase 15 & 16\\*
3 & increase 14 & 31\\*
4 & increase 12 & 45\\*
5 & increase 9 & 57\\*
6 & increase 5 & 66\\*
7 & increase 1 & 71\\*
8 & decrease 2 & 72\\*
9 & decrease 6 & 70\\*
10 & decrease 10 & 64\\*
11 & decrease 13 & 54\\*
12 & decrease 15 & 41\\*
13 & decrease 16 & 26\\*
14 & decrease 16 & 10\\*
\end{longtable}\end{TabSetEn}
\TabNote{The table serves twice in every circuit, once for yang (south of the Sun’s path) and once for yin (north of it). The last day is not complete: the half circuit ends after 13 days and 15,987½ of 26,377 parts.}
\Pr{\AtKey{eS13}\Mk{mS13}{79}{80}{0}{0}}{\hyperlink{oS13}{\color{Ochre}6.13}}{Rule for calculating the entry into the yin-yang table: Set out the Common Dividend and cast out the Nodal Circuit. If what is left does not fill the node number, 358,888½, it is the parts by which the new moon has entered the yang table; [if it does,] cast this number out: this is the parts by which the new moon has entered the yin table. In either case each full Common Lunar Divisor makes one day; what is left is the day remainder. Count the days off, exclusive: this is the day of the table that has been entered at midnight at the new moon of the eleventh month, the Astronomical First Month. To find the next month: For a long month add 2 days, for a short month add 1 day, and for both a day remainder of 20,779. When the table is full, with 13 days and a day remainder of 15,987½, cast this out. At the end of yang one enters yin, at the end of yin one enters yang. To find the next day: Add 1 day.}
\Pr{\AtKey{eS14}\Mk{mS14}{81}{82}{0}{0}}{\hyperlink{oS14}{\color{Ochre}6.14}}{To find the difference [between midnight and the moment] of the new moon and the full moon: Multiply the Lesser Remainder of the new moon by 2,029. Each full 303 makes one part of the day remainder; double what is left to have the sub-fractions: this is the difference number of the new moon. Add 14 days, a day remainder of 20,186, and 125 sub-fractions. When the sub-fractions reach 606, carry one to the day remainder; when the day remainder reaches the Common Lunar Divisor, it makes one day: this is the difference number of the full moon. Add the same again for the new moon of the following month.}
\Pr{\AtKey{eS15}\Mk{mS15}{83}{87}{0}{0}}{\hyperlink{oS15}{\color{Ochre}6.15}}{To find nodal conjunctions at new moon and eclipses of the Moon: Set out the day and remainder of the entry into the yin-yang table at midnight at the new or full moon. If there is a half, take it away and set 303 sub-fractions for it. Add the difference number. When the sub-fractions reach 606, carry one to the day remainder; when the day remainder reaches the Common Lunar Divisor, carry one day; when the days fill one table, cast it out. Count the days off, exclusive: this is the entry into the table at the moment of the new or full moon. If the entry at the moment of the new or full moon is 1 day, a day remainder of 4,198, and 428 sub-fractions or less, or 12 days, a day remainder of 11,788, and 481 sub-fractions or more, then at new moon there is a nodal conjunction [an eclipse of the Sun], and at full moon an eclipse of the Moon.}
\HeadC{s8}{The moment of the eclipse}{Passages 6.16–6.18}{The moment of the eclipse}{}{交食加時}
\OrigHead{\SA{交食加時}}
\Guide{The average time is corrected with the Moon’s table, turned into double-hours, and the distance of the Moon from the Sun’s path is found.}
\Pr{\AtKey{eS16}\Mk{mS16}{88}{89}{0}{0}}{\hyperlink{oS16}{\color{Ochre}6.16}}{To find the corrected Greater and Lesser Remainders of the conjunction and the eclipse of the Moon: Add the day remainder of the difference number to the remainder of the entry into the slow-and-fast table at midnight. When the day remainder reaches the Common Lunar Divisor, carry one day: this is the entry into the table at the moment of the new or full moon. Multiply the remainder of the entry by the rate of decrease or increase, and by the product decrease or increase the accumulated parts of expansion or contraction. Divide by the Difference Divisor. In expansion subtract the quotient from the Lesser Remainder of the [mean] new or full moon, in contraction add it: this is the corrected Lesser Remainder. If the sum reaches the divisor, or if there is too little to subtract from, move the day forward or back by one Day Divisor.}
\Pr{\AtKey{eS17}\Mk{mS17}{90}{92}{0}{0}}{\hyperlink{oS17}{\color{Ochre}6.17}}{To find the time of day of the conjunction and the eclipse of the Moon: Multiply the corrected Lesser Remainder by 12. Each full Day Divisor in the product makes one double-hour. Count off from zi, exclusive: this is the double-hour in which the moment falls. If there is a remainder, multiply it by 4: one Day Divisor makes a quarter, two make a half, three make three-quarters. If there is again a remainder, multiply it by 3: one Day Divisor makes strong. Strong joined to a quarter is a strong quarter, joined to a half a strong half, joined to three-quarters strong three-quarters. Two Day Divisors make a weak quarter; [joined to a quarter this is a weak half, joined to a half weak three-quarters, and] joined to three-quarters it is a weak double-hour. It is named after the double-hour before.}
\Pr{\AtKey{eS18}\Mk{mS18}{93}{94}{0}{0}}{\hyperlink{oS18}{\color{Ochre}6.18}}{To find by how many du the Moon stands off the Sun’s path: Set out the remainder of the entry into the yin-yang table, multiply it by the rate of decrease or increase, and divide by the Common Lunar Divisor. By the quotient decrease or increase the Combined Number to correct it. Divide the corrected number by 12: this is the du. Divide what is left by 3: a quarter, a half, three-quarters. If again something is left, 1 is strong and 2 is a weak quarter. This is the distance of the Moon from the Sun’s path. In the yang table it stands outside, in the yin table inside.}
\HeadC{s9}{Shadows, day and night, and the stars}{Passages 6.19–6.20}{Shadows, day and night, and the stars}{}{晷影、漏刻、中星}
\OrigHead{\SA{晷影、漏刻、中星}}
\Guide{For each of the 24 solar terms: the noon shadow, the length of the day, and the stars that stand due south at dusk and at dawn.}
\Pr{\AtKey{eS19}\Mk{mS19}{95}{98}{0}{0}}{\hyperlink{oS19}{\color{Ochre}6.19}}{The 24 solar terms: noon shadow, day and night, and the culminating stars}
\begin{TabSetEn}\fontsize{9.6}{12.8}\selectfont\tabcolsep=1.3mm\TabW=\dimexpr\textwidth-10\tabcolsep\relax\begin{longtable}{@{}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2175\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2600\TabW}>{\raggedleft\arraybackslash\hangindent=2mm}p{0.0600\TabW}>{\raggedleft\arraybackslash\hangindent=2mm}p{0.1250\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1650\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1725\TabW}@{}}
\toprule \TabHead{Solar term} & \TabHead{Noon shadow} & \TabHead{Day} & \TabHead{Night} & \TabHead{Star due south at dusk} & \TabHead{Star due south at dawn}\\[2pt]\midrule\endhead
\bottomrule\endfoot
Winter Solstice & 1 zhang 3 chi & 45 & 55 & 82 du 21 & 283 du 8\\
Lesser Cold & 1 zhang 2 chi 4 cun 3 fen & 45.6 & 54.4 & 84 du & 282 du 6\\
Major Cold & 1 zhang 1 chi 2 cun & 46.7 & 53.3 & 86 du 1 & 280 du 6\\
Start of Spring & 9 chi 8 cun & 48.4 & 51.6 & 89 du 3 & 277 du 3\\
Rain Water & 8 chi 1 cun 7 fen & 50.5 & 49.5 & 93 du & 273 du 10 [7]\\
Awakening of Insects & 6 chi 6 cun 7 fen & 52.9 & 47.1 & 97 du [9] & 268 du 20\\
Spring Equinox & 5 chi 3 cun 7 fen & 55.5 & 44.5 & 102 du 3 & 264 du 3\\
Clear and Bright & 4 chi 2 cun 5 fen & 58.1 & 41.9 & 106 du 20 [21] & 259 du 8\\
Grain Rain & 3 chi 2 cun 6 fen & 60.4 & 39.6 & 111 du 2 [3] & 254 [255] du 4\\
Start of Summer & 2 chi 5 cun 3 fen & 62.4 & 37.6 & 114 du 18 & 251 du 11\\
Lesser Fullness & 1 chi 9 cun 9 fen & 63.9 & 36.1 & 117 du 12 & 248 du 17\\
Grain in Ear & 1 chi 6 cun 9 fen & 64.8 & 35.2 & 119 du 4 & 247 du 2\\
Summer Solstice & 1 chi 5 cun & 65 & 35 & 119 du 12 & 246 du 17\\
Lesser Heat & 1 chi 6 cun 9 fen & 64.8 & 35.2 & 119 du 4 & 247 du 2\\
Major Heat & 1 chi 9 cun 9 fen & 63.9 & 36.1 & 117 du 12 & 248 du 17\\
Start of Autumn & 2 chi 5 cun 3 fen & 62.4 & 37.6 & 114 du 18 & 251 du 11\\
End of Heat & 3 chi 2 cun 6 fen & 60.4 & 39.6 & 111 du 3 & 254 [255] du 4\\
White Dew & 4 chi 2 cun 5 fen & 58.1 & 41.9 & 106 du 21 & 259 du 8\\
Autumn Equinox & 5 chi 3 cun 7 fen & 55.5 & 44.5 & 102 du 3 & 264 du 3\\
Cold Dew & 6 chi 6 cun 7 fen & 52.9 & 47.1 & 97 du 9 & 268 du 20\\
Descent of Frost & 8 chi 1 cun 7 fen & 50.5 & 49.5 & 93 du & 273 du 7\\
Start of Winter & 9 chi 8 cun & 48.4 & 51.6 & 89 du 2 [3] & 277 du 3\\
Lesser Snow & 1 zhang 1 chi 1 [2] cun & 46.7 & 53.2 [53.3] & 86 du 1 & 280 du 6\\
Major Snow & 1 zhang 2 chi 4 cun 3 fen & 45.6 & 54.4 & 84 du & 282 du 6\\
\end{longtable}\end{TabSetEn}
\TabNote{Where a number of the manuscripts is wrong or missing, the right one stands beside it in square brackets. 10 fen are 1 cun, 10 cun 1 chi, 10 chi 1 zhang. Day and night are given in ke, 100 together; the figure after the point stands small in the manuscripts. The last two columns say how many du and motion-fractions the star stands east of the place where the Sun is at midnight.}
\Pr{\AtKey{eS20}\Mk{mS20}{99}{99}{0}{0}}{\hyperlink{oS20}{\color{Ochre}6.20}}{To find the stars that culminate at dusk and at dawn: In each case [add] the number of du to the place where the Sun stands at midnight: this is the du of the culminating star.}
\HeadC{s10}{The five planets: the rules}{Passages 6.21–6.24}{The five planets: the rules}{}{推五星術}
\OrigHead{\SA{推五星術}}
\Guide{The periods of the planets, and how to find the day of a conjunction, the day of appearance, and the daily place.}
\Pr{\AtKey{eS21}\Mk{mS21}{100}{100}{0}{0}}{\hyperlink{oS21}{\color{Ochre}6.21}}{Rules for calculating the Five Planets. Jupiter Rate: 15,753,082. Mars Rate: 30,804,196. Saturn Rate: 14,930,354. Venus Rate: 23,060,014. Mercury Rate: 4,576,204.}
\Pr{\AtKey{eS22}\Mk{mS22}{101}{103}{0}{0}}{\hyperlink{oS22}{\color{Ochre}6.22}}{Rule for calculating the Five Planets: Set out the Du Dividend and cast out from it the Rate of each planet. Subtract what is left from the Rate. Divide the difference by the Era Divisor: this is the days into the year; what is left is the day remainder. Count off from the new moon of the Astronomical First Month, exclusive: this is the day of the planet’s conjunction [with the Sun]. To find the du of the planet’s conjunction: Add the days into the year and their remainder to the accumulated du and remainder [of the Sun] on the day of the new moon of the Astronomical First Month. When [the remainder] reaches the Era Divisor, carry one du; when the 360-odd du and the fraction [of the circle] are full, cast them out. Count off from 1 du of Xu, exclusive: this is the du where the planet is in conjunction.}
\Pr{\AtKey{eS23}\Mk{mS23}{104}{104}{0}{0}}{\hyperlink{oS23}{\color{Ochre}6.23}}{Rule for finding the day on which the planet appears: Add the days of invisibility and their remainder to the day of the planet’s conjunction and its remainder. When the remainder reaches the Era Divisor, carry one day. Count off as before: this is the day of its appearance. Rule for finding the du where the planet appears: Add the du of invisibility and their remainder to the du of the planet’s conjunction and its remainder. When the remainder reaches the Era Divisor, carry one du; on entering Xu subtract the fraction of a du. Count off as before: this is the du where the planet appears.}
\Pr{\AtKey{eS24}\Mk{mS24}{105}{106}{0}{0}}{\hyperlink{oS24}{\color{Ochre}6.24}}{Method of moving the Five Planets along: Divide the du remainder by the Sub-Fraction Divisor. The quotient is the motion-fractions; what is left is the sub-fractions. Then for each day add the motion-fractions that the planet moves; when they reach their divisor, carry one du. Where the planet is stationary, keep what was there before; where it is retrograde, subtract; where it is invisible, [no] du [are written]. When it enters Xu in direct motion, subtract 6 motion-fractions and 147 sub-fractions; when it leaves Xu in retrograde motion, add them.}
\HeadC{s11}{The five planets one by one}{Passages 6.25–6.29}{The five planets one by one}{}{五星行度}
\OrigHead{\SA{五星行度}}
\Guide{The course of Jupiter, Mars, Saturn, Venus, and Mercury from one conjunction with the Sun to the next: invisible, forward, standing still, backward, and forward again.}
\Pr{\AtKey{eS25}\Mk{mS25}{107}{109}{0}{0}}{\hyperlink{oS25}{\color{Ochre}6.25}}{Jupiter: At first it is in conjunction with the Sun and invisible for 16 days with a remainder of 17,832; it moves 2 du with a du remainder of 37,504 and appears in the morning in the east. Direct, it moves 4 fractions a day for 112 days (it moves 19 du 11 fractions). It is stationary for 28 days. Retrograde, it moves 3 fractions a day for 86 days (it goes back 11 du 5 fractions). Again it is stationary for 28 days. Direct, it moves 4 fractions a day for 112 days and disappears in the evening in the west; the days, du, and remainders are as at first. One full period: 398 days with a day remainder of 35,664; it moves 33 du with a du remainder of 25,215.}
\Pr{\AtKey{eS26}\Mk{mS26}{110}{111}{0}{0}}{\hyperlink{oS26}{\color{Ochre}6.26}}{Mars: At first it is in conjunction with the Sun and invisible for 72 days with a day remainder of 608; it moves 55 du with a du remainder of 28,865 and appears in the morning in the east. Direct and fast, it moves 17 fractions a day for 92 days (it moves 68 du). A little slower, it moves 14 fractions a day for 92 days (it moves 56 du). Much slower, it moves 9 fractions a day for 92 days (it moves 36 du). It is stationary for 10 days. Retrograde, it moves 6 fractions a day for 64 days (it goes back 16 du 16 [fractions]). Again it is stationary for 10 days. Direct and slow, it moves 9 fractions a day for 92 days. A little faster, it moves 14 fractions a day for 92 days. Much faster, it moves 17 fractions a day for 92 days and disappears in the evening in the west; the days, du, and remainders are as at first. One full period: 780 days with a day remainder of 1,216; it moves 414 du with a du remainder of 30,258. Less one circle, its net motion is 49 du with a du remainder of 19,809.}
\Pr{\AtKey{eS27}\Mk{mS27}{112}{112}{0}{0}}{\hyperlink{oS27}{\color{Ochre}6.27}}{Saturn: At first it is in conjunction with the Sun and invisible for 17 days with a day remainder of 1,378; it moves 1 du with a du remainder of 19,333 and appears in the morning in the east. Direct, it moves 2 fractions a day for 84 days (it moves 7 du 7 fractions). It is stationary for 33 days. Retrograde, it moves 1 fraction a day for 110 days (it goes back 4 du 18 fractions). Again it is stationary for 33 days. Direct, it moves 2 fractions a day for 84 days and disappears in the evening in the west; the days, du, and remainders are as at first. One full period: 378 days with a day remainder of 2,756; it moves 12 du with a du remainder of 31,798.}
\Pr{\AtKey{eS28}\Mk{mS28}{113}{116}{0}{0}}{\hyperlink{oS28}{\color{Ochre}6.28}}{Venus: At first it is in conjunction with the Sun and invisible for 39 days with a remainder of 38,126; it moves 49 du with a du remainder of 38,126 and appears in the evening in the west. Direct and fast, it moves 1 du 5 fractions a day for 92 days (it moves 112 du). A little slower, it moves 1 du 4 fractions a day for 92 days (it moves 108 du). Much slower, it moves 17 fractions a day for 45 days (it moves 33 du 6 fractions). It is stationary for 9 days. Slow [read: retrograde], it moves 16 fractions a day [for 9 days] (it goes back 6 du 6 fractions) and disappears in the evening in the west. It is invisible for 5 days, goes back 5 du, and is in conjunction with the Sun. For another 5 days it goes back 5 du and appears in the morning in the east. Retrograde, it moves 16 fractions a day for 9 days. It is stationary for 9 days. Direct and slow, it moves 17 fractions a day for 45 days. A little faster, it moves 1 du 4 fractions a day for 92 days. Much faster, it moves 1 du 5 fractions a day for 92 days and disappears in the morning in the east; the days, du, and remainders are as at first. One full period: 583 days with a day remainder of 36,761; the planet moves as much. Less one circle, its net motion is 218 du with a du remainder of 26,313 [read: 26,312. One] conjunction: 291 days with a day remainder of 38,126; the planet again moves as much.}
\Pr{\AtKey{eS29}\Mk{mS29}{117}{118}{0}{0}}{\hyperlink{oS29}{\color{Ochre}6.29}}{Mercury: At first it is in conjunction with the Sun and invisible for 14 days with a day remainder of 37,115; it moves 30 du with a du remainder of 37,115 and appears in the evening in the west. Direct and fast, it moves 1 du 6 fractions a day for 23 days (it moves 29 du). Slow, it moves 20 fractions a day for 8 days (it moves 6 du 22 fractions). It is stationary for 2 days. Slow [read: retrograde], it moves 11 fractions a day for 2 days (it goes back 22 fractions) and disappears in the evening in the west. It is invisible for 8 days, goes back 8 du, and is in conjunction with the Sun. For another 8 days it goes back 8 du and appears in the morning in the east. Retrograde, it moves 11 fractions a day for 2 days. It is stationary for 2 days. Direct and slow, it moves 20 fractions a day for 8 days. Fast, it moves 1 du 6 fractions a day for 23 days and disappears in the morning in the east; the days, du, and remainders are as at first. One full period: 115 days with a day remainder of 34,739; the planet moves as much. One conjunction: 57 days with a day remainder of 37,115; the planet again moves as much.}
\TabTitle{The stages of the Five Planets in one table}\begin{TabSetEn}\TabW=\dimexpr\textwidth-8\tabcolsep\relax\begin{longtable}{@{}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1100\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2100\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1600\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2400\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2400\TabW}@{}}
\toprule \TabHead{Planet} & \TabHead{Stage} & \TabHead{Motion in a day} & \TabHead{Days} & \TabHead{Du}\\[2pt]\midrule\endhead
\bottomrule\endfoot
\textbf{Jupiter} & invisible &  & 16 days, 17,832 & 2 du, 37,504\\*
 & direct & 4 & 112 days & 19 du 11\\*
 & stationary &  & 28 days & \\*
 & retrograde & 3 & 86 days & back 11 du 5\\*
 & stationary &  & 28 days & \\*
 & direct & 4 & 112 days & [19 du 11]\\*
 & full period &  & 398 days, 35,664 & 33 du, 25,215\\
\addlinespace[5pt]
\textbf{Mars} & invisible &  & 72 days, 608 & 55 du, 28,865\\*
 & fast & 17 & 92 days & 68 du\\*
 & a little slower & 14 & 92 days & 56 du\\*
 & much slower & 9 & 92 days & 36 du\\*
 & stationary &  & 10 days & \\*
 & retrograde & 6 & 64 days & back 16 du 16\\*
 & stationary &  & 10 days & \\*
 & slow & 9 & 92 days & [36 du]\\*
 & a little faster & 14 & 92 days & [56 du]\\*
 & much faster & 17 & 92 days & [68 du]\\*
 & full period &  & 780 days, 1,216 & 414 du, 30,258\\
\addlinespace[5pt]
\textbf{Saturn} & invisible &  & 17 days, 1,378 & 1 du, 19,333\\*
 & direct & 2 & 84 days & 7 du 7\\*
 & stationary &  & 33 days & \\*
 & retrograde & 1 & 110 days & back 4 du 18\\*
 & stationary &  & 33 days & \\*
 & direct & 2 & 84 days & [7 du 7]\\*
 & full period &  & 378 days, 2,756 & 12 du, 31,798\\
\addlinespace[5pt]
\textbf{Venus} & invisible &  & 39 days, 38,126 & 49 du, 38,126\\*
 & fast & 1 du 5 & 92 days & 112 du\\*
 & a little slower & 1 du 4 & 92 days & 108 du\\*
 & much slower & 17 & 45 days & 33 du 6\\*
 & stationary &  & 9 days & \\*
 & slow [retrograde] & 16 & [9 days] & back 6 du 6\\*
 & invisible &  & 5 days & back 5 du\\*
 & invisible &  & 5 days & back 5 du\\*
 & retrograde & 16 & 9 days & [back 6 du 6]\\*
 & stationary &  & 9 days & \\*
 & slow & 17 & 45 days & [33 du 6]\\*
 & a little faster & 1 du 4 & 92 days & [108 du]\\*
 & much faster & 1 du 5 & 92 days & [112 du]\\*
 & full period &  & 583 days, 36,761 & as much\\
\addlinespace[5pt]
\textbf{Mercury} & invisible &  & 14 days, 37,115 & 30 du, 37,115\\*
 & fast & 1 du 6 & 23 days & 29 du\\*
 & slow & 20 & 8 days & 6 du 22\\*
 & stationary &  & 2 days & \\*
 & slow [retrograde] & 11 & 2 days & back 22\\*
 & invisible &  & 8 days & back 8 du\\*
 & invisible &  & 8 days & back 8 du\\*
 & retrograde & 11 & 2 days & [back 22]\\*
 & stationary &  & 2 days & \\*
 & slow & 20 & 8 days & [6 du 22]\\*
 & fast & 1 du 6 & 23 days & [29 du]\\*
 & full period &  & 115 days, 34,739 & as much\\
\end{longtable}\end{TabSetEn}
\TabNote{This table is ours. It sets out what the passages on the five planets say in words; in square brackets stands what follows from them or has to be supplied. Motion is given in du and motion-fractions. A number after a comma is a remainder in parts of 39,491. After the last stage the planet is invisible as at first until it meets the Sun again.}
\HeadC{s12}{Where all counts begin}{Passage 7}{Where all counts begin}{}{上元}
\OrigHead{\SA{上元}}
\Guide{The last sentence of the system says in what state everything was at the epoch.}
\Pr{\AtKey{eP07}\Mk{mP07}{119}{121}{0}{0}}{\hyperlink{oP07}{\color{Ochre}7}}{In the year of the High Epoch, the year is jiazi, and at midnight on the jiazi new moon of the Astronomical First Month comes winter solstice: the Sun, the Moon, and the Five Planets gather at the beginning of the first du of Lodge Xu, and both the yin-yang cycle and the slow-and-fast cycle of the Moon start together from this instant.}
\HeadB{p3}{The debate}{The debate}{}{戴法興議，祖沖之辯}{}
\HeadC{s13}{Dai Faxing objects: the solstice does not move}{Passages 8–9}{Dai Faxing objects: the solstice does not move}{}{戴法興議一：冬至所在}
\OrigHead{\SA{戴法興議一：冬至所在}}
\Guide{The emperor asks for opinions, and only his favorite Dai Faxing gives one. His first and longest objection defends the fixed place of the solstice with the Classics.}
\Pr{\AtKey{eP08}\Mk{mP08}{122}{125}{0}{0}}{\hyperlink{oP08}{\color{Ochre}8}}{Emperor Xiaowu referred the memorial to the competent ministries and ordered broad deliberation by inner- and outer-court officials. Few men of the time understood mathematical astronomy, so in the end nobody argued either for or against it, save alone Dai Faxing, Commander of the Crown Prince’s Stalwart Guard, who submitted an opinion maintaining: “The numbers of the Three Luminaries are subtle, and so are the meetings and the starting-points of the Five Planets; unless one penetrates deep into calculation and observation and knows the changes of the gnomon shadow to the last, how could one pare away antiquity, reform the present, and reset shadow-templates and lunar lodges? Examining what Chongzhi proposes, I find discrepancies at every turn, and I venture in my humble view to question his points one by one.}
\Pr{\AtKey{eP09}\Mk{mP09}{126}{140}{0}{0}}{\hyperlink{oP09}{\color{Ochre}9}}{Examining Chongzhi’s newly calculated astronomical procedure, he makes the position of winter solstice shift slightly year by year. I, Faxing, submit this opinion: The seasonal expansion and contraction between the two solstices mark the northern and southern extremes; the Sun has a constant measure, and the lodges never alter their seats. In all the ancient astronomical systems, winter solstice lay at Jianxing. During the unbridled turmoil of the Warring States, court astrologers lost their records; down to the start of the Han, observational standards remained unverified, and later miscellaneous sightings found winter solstice at 22 du of Southern Dipper. What the Yuanhe reform employed agreed directly with the ancient systems, and all the way down to Jingchu there was never a hairbreadth of error. The Book of Documents says: ‘The day is at its shortest and the star is Mao; thereby determine midwinter.’ If one simply reckons the four mid-seasonal months by the months themselves, the culminating lodge always stands at Weiyang; when Xi and He determined the seasons by this, they chose it because it does not change in ten thousand generations. Chongzhi supposes that at winter solstice in the Tang era of Yao the Sun stood some 50 du to the left of its present lodge, and so he adds degree-fractions out of nothing and strips away heaven’s road out of thin air. Where his rules place the solstice today diverges by nearly half a station, shifting at the rate of 1 du in 45 years and 9 months. In the Book of Odes, ‘In the seventh month the Fire Star streams downward’ refers to the time when the month-marker points to shen under the Xia calendar count; and ‘When Ding was culminating on the meridian’ refers to the solar term Lesser Snow. If the winter solstice truly shifted, then when the Fire Star streamed downward under the Duke of Bin, the noon shadow would have been 1 chi 5 cun long; and when the Palace of Chu was built, the daytime water clock would have measured 53 ke. That is preposterous in the extreme. Confucius said: ‘I, Qiu, have heard that only after the Fire Star sinks from sight do hibernating creatures finish going underground; yet now the Fire Star is still streaming westward — it is the fault of the calendar officials.’ Were things really as Chongzhi mistakenly claims, the stars would have no fixed stations, the trigrams would err in their compass directions, the rectification of names and designations would necessarily differ between antiquity and today, and the pronouncements of the classical canons and proclamations would fail from age to age to share a single track. What were Open and Close in Yao’s day would now become Establish and Remove; today’s station Shouxing would be the Zhou dynasty’s Chunwei; at this very moment Eastern Wall would no longer belong to the Dark Warrior, and Lodge Zhen would suddenly belong to the Azure Dragon. Slandering heaven and turning against the Classics — has it really come to this!}
\HeadC{s14}{Dai Faxing objects: the months, and the north}{Passages 10–11}{Dai Faxing objects: the months, and the north}{}{戴法興議二、三：章法、虛為北中}
\OrigHead{\SA{戴法興議二、三：章法、虛為北中}}
\Guide{The rule of 19 years is ancient and must not be touched. And if the solstice moves, north can no longer be north.}
\Pr{\AtKey{eP10}\Mk{mP10}{141}{145}{0}{0}}{\hyperlink{oP10}{\color{Ochre}10}}{Chongzhi also alters the Rule Cycle so that 391 years have 144 intercalary months. I, Faxing, submit this opinion: Because the Sun has slowness and swiftness, the Dipper has wider and narrower spans. When the ancients instituted the Rule Cycle and set it up as a balanced mean standard, accumulating 19 years always yielded 7 intercalary months; gnomon shadows may wax or wane slightly, yet this cycle cannot be altered. Chongzhi pares away intercalations, destroys the Rule Cycle, and sharply cuts down the annual remainder, so that in 139 years and 2 months his calendar falls abruptly short of the Sifen standard by 1 full day, and in 7,429 years it loses 1 intercalary month. When days are too few, the calendar runs ahead of the seasons; when an intercalation is lost, human affairs fall into disorder. I have humbly heard that by the seasons undertakings are carried out, and by undertakings livelihood is enriched: because this is the great foundation of the living people and the foremost concern of calendrical reckoning, I fear in my simplicity that it is not something Chongzhi’s shallow reflections may arbitrarily chisel into.}
\Pr{\AtKey{eP11}\Mk{mP11}{146}{153}{0}{0}}{\hyperlink{oP11}{\color{Ochre}11}}{Chongzhi further has the position of the Sun at the High Epoch start from 1 du of Xu, saying that Xu is the center of the arrayed northern lodges. I, Faxing, submit this opinion: Having already claimed that winter solstice shifts year by year, Chongzhi simultaneously calls Xu the north-center — abandoning the body to blame the shadow scarcely describes such confusion. Why so? In heaven nothing is bright save through the Sun; on earth directions are distinguished by the Dipper. Suppose winter solstice once lay in Xu: then the ecliptic would lie still farther off, the northeast ought to become the Palace of the Yellow Bell, Encampment and Wall ought to belong to the seat of Xuanxiao, and how could Lodge Xu still be the north-center? Even if one twisted things so that equinoxes and solstices repeatedly migrated while stellar stations remained unaltered, and Zhaoyao shifted its cord-line while the twelve pitch-standards stayed as before, then the Seven Regulators would no longer be brought into alignment by Xuanji and Yuheng, the establishment of the seasons would no longer be indexed by Sheti, and none could tell where the Five Phases reside or on what the Six Correlates rest.}
\HeadC{s15}{Dai Faxing objects: the epoch and the Moon}{Passages 12–14}{Dai Faxing objects: the epoch and the Moon}{}{戴法興議四、五、六：上元、遲疾、交會}
\OrigHead{\SA{戴法興議四、五、六：上元、遲疾、交會}}
\Guide{An epoch with the first name of the cycle is a forced fit, one beginning for all motions is idle calculation, and the two periods of the Moon ought to be equal.}
\Pr{\AtKey{eP12}\Mk{mP12}{154}{158}{0}{0}}{\hyperlink{oP12}{\color{Ochre}12}}{Chongzhi further makes the High Epoch year fall in jiazi. I, Faxing, submit this opinion: In setting up Epochs and establishing Eras, each school had what it prized, either grounding its text in prognostic charts and prophecies or taking empirical verification from its own time. Yet Chongzhi says: ‘The various schools are tangled in dispute, and none has ascertained their conjunction.’ In antiquity, under the Yellow Emperor’s xinmao epoch, Sun and Moon did not transgress; under Zhuanxu’s yimao epoch, the four seasons did not err; under Jingchu’s renchen epoch, the last day of the month showed no errant moonlight; under Yuanjia’s gengchen epoch, the new moon showed no misplaced shadow: were these not true followers of heaven? By artificially insisting on jiazi, Chongzhi may rightly be said to contrive a forced fit so as to seek heaven.}
\Pr{\AtKey{eP13}\Mk{mP13}{159}{163}{0}{0}}{\hyperlink{oP13}{\color{Ochre}13}}{Chongzhi further makes the Sun, the Moon, the Five Planets, nodal conjunctions, and slow-and-fast motion all take the High Epoch as their start. I, Faxing, submit this opinion: Once one has an epoch for nodal conjunctions, eclipses can already be found; as for the exact bounds of slow-and-fast lunar motion, those lie beyond what any ordinary mortal can fathom. In former times Jia Kui glimpsed their variation in outline, and Liu Hong roughly set down a procedure for them, yet when it comes to the exact numbers of coarseness and precision, nobody can fathom their ultimate limit. Moreover, the residences of the Five Planets sometimes expand and contract — for instance, when Jupiter stood in Zhen, it appeared having leaped across seven stations. Since practitioners calculate backward only in order to meet the present, from what happened in the past we can judge with certainty what will happen in the future. The reason Jingchu placed offsets at the head of its Era, and Yuanjia furthermore set up separate proximate sub-epochs for each planet, was that both saved labor for practical use and refused to indulge in empty extrapolation as a needless nuisance. Chongzhi both defies heaven in his alterations and frames rules merely to gratify his own wishes; in my humble judgment, this is a grave fault in regulating an astronomical system.}
\Pr{\AtKey{eP14}\Mk{mP14}{164}{168}{0}{0}}{\hyperlink{oP14}{\color{Ochre}14}}{I, Faxing, submit this opinion: The Sun has eight tracks, combining to form a single path; the Moon has a single path, separating into nine tracks. With the node on the left and fast motion on the right, diverging by double and half, by the principle of completing one circuit their numbers of days ought to be identical. Yet Chongzhi’s Anomalistic Circuit and Nodal Circuit differ by 9,040; when its yin-yang cycle makes 79 circuits and a remainder, the slow-and-fast cycle falls short by one full lap. Thus when it ought to contract it expands instead, and when it ought to diminish it augments further.”}
\HeadC{s16}{Zu Chongzhi answers: the six points}{Passage 15}{Zu Chongzhi answers: the six points}{}{祖沖之辯折：總目}
\OrigHead{\SA{祖沖之辯折：總目}}
\Guide{Zu speaks of his studies and of the errors that he found in famous predecessors. Then he states in one sentence each what is wrong with the six objections.}
\Pr{\AtKey{eP15}\Mk{mP15}{169}{176}{0}{0}}{\hyperlink{oP15}{\color{Ochre}15}}{Point by point following Faxing’s objections, Chongzhi refuted them, saying: “From youth I have been keen in my humble pursuits and devoted my labor exclusively to the mathematical arts, searching and refining ancient and modern works and gathering deep and abstruse learning from afar. There is no Tang chapter or Xia canon that I have not weighed and measured, no Zhou first month or Han conjunction that I have not thoroughly tested, exhausting reflection over counting rods to settle the distinction between coarse and precise. Take, for instance, the old error about the sphere, which Zhang Heng repeated without correcting, or the Han-era standard bronze hu inscription, in which Liu Xin falsified and bungled the numbers: those were severe blemishes among mathematicians. Or take the fixed constants for quarter and full moons in Qianxiang, and the nodal degrees and circuit days in Jingchu — not only were their observations imprecise, their very multiplications and divisions came out backward and wrong: those again were grave failings among calendar-makers. Down to Zheng Xuan, Kan Ze, Wang Fan, and Liu Hui, all synthesized the mathematical arts, yet every one of them left many coarse discrepancies. In former leisure days I compiled corrections to their numerous errors, with proofs so clear and manifest that exactness is easy to verify: that is why I trust my own specialized investigation and do not defer uncritically to the ancients. Examining He Chengtian’s system, its two solstices run ahead of heaven, its intercalation shifts by a full month, the visibility and invisibility of the Five Planets err at times by forty days, and its arrayed difference tables were set up arbitrarily so that where one ought to augment it diminishes instead — all these are wide divergences in the previous procedure that my system has corrected and settled. Having traced the stream to investigate its source and pruned away obstructions to bring out the essentials, enabling celestial stations to harmonize above and gnomons and pitch-pipes to agree below, only to be mocked and disparaged in return — is that not a pity? Examining the six clauses argued by Faxing, not one reaches the real linchpin of reasoned debate. Allow me respectfully to state their headings: First, the annual difference in solar longitude was neglected by earlier rules; I established and rectified its value from the Classics and Histories, whereas Faxing raises objections citing three items from the Book of Odes and Book of Documents, every one of them mistaken. Second, by checking gnomon shadows I reformed the old Rule Cycle; in raising his objection Faxing cannot mount a single concrete refutation, merely saying he ‘fears it is not something shallow reflections may chisel into.’ Third, changing stellar stations and shifting compass directions are rules that do not exist in my system; misreading the intent of my procedure, he manufactures groundless suspicion and censure. Fourth, when my system places its High Epoch year in jiazi so that the structural body of the method is clear and orderly, he suspects it of contrived fitting. Fifth, when my system makes all Seven Luminaries begin together at the High Epoch, leaving no chink to exploit, he falls back on claiming this ‘lies beyond what any ordinary mortal can fathom.’ Sixth, not understanding the slow-and-fast cycle and the yin-yang cycle, Faxing mistakenly supposes that the day-counts of the two rates ought to be identical. Across all these clauses he either cites faulty pretexts to scoff or applies blank dismissal out of thin air; not once do we hear an argument that settles what is right or satisfies the mind. I respectfully wash away and answer each objection in turn, tracing each to its source with verified evidence; looking upward to the radiance of imperial heaven, I venture to pour out all that I see through pipe and crack.}
\HeadC{s17}{First answer: how old are the ancient calendars?}{Passages 16–19}{First answer: how old are the ancient calendars?}{}{辯一：古曆真偽}
\OrigHead{\SA{辯一：古曆真偽}}
\Guide{Dai relies on calendars from the earliest times. Zu gives six reasons why they are not old; the last one dates them by their own error.}
\Pr{\AtKey{eP16}\Mk{mP16}{177}{177}{0}{0}}{\hyperlink{oP16}{\color{Ochre}16}}{Faxing’s opinion says: ‘The seasonal expansion and contraction between the two solstices mark the northern and southern extremes; the Sun has a constant measure, and the lodges never alter their seats. Therefore in all the ancient astronomical systems, winter solstice lay at Jianxing.’}
\Pr{\AtKey{eP17}\Mk{mP17}{178}{187}{0}{0}}{\hyperlink{oP17}{\color{Ochre}17}}{Chongzhi replies: Between Zhou and Han times hereditary astronomical specialists lost their profession, petty arts competed in setting up doctrines, and chart-and-weft apocrypha proliferated — some borrowing the titles of ancient emperors and kings to magnify their grandeur, others usurping the names of sages and worthies to mystify their claims. Hence prognostic records are full of falsehoods, and Huan Tan recognized their fabrication; the ancient calendars are tangled and inconsistent, and Du Yu doubted their authenticity. According to [Liu Xiang’s] Discourse on the Five Regulators, the Yellow Emperor Calendar existed in four different versions, while the Zhuanxu, Xia, and Zhou calendars each had two distinct procedures; amid such bizarre confusion, who could tell which was genuine? That is the first ground for doubting the ancient calendars. The Xia Calendar made the Seven Luminaries travel westward, uniquely defying every other method, and Liu Xiang judged it a forgery by later hands: that is the second ground for doubt. The Yin Calendar used a Day Divisor of 940, whereas Chiseling Open of Qian says the Yin Calendar took 81 as its Day Divisor; if the Change Weft is not wrong, the Yin Calendar must be spurious: that is the third ground for doubt. The Zhuanxu Calendar placed its epoch year in yimao, whereas Sequence of Mandated Calendars says that procedure set its epoch year in jiayin: that is the fourth ground for doubt. The Spring and Autumn Annals records 26 solar eclipses carrying both stem-branch day and conjunction markers, based on either the Zhou or the Lu calendar; tested by the Zhou Calendar, conjunction misses on 25 of them, and checked by the Lu Calendar, it still misses on 13; since both calendars fail, at least one must be counterfeit: that is the fifth ground for doubt. All six ancient procedures agree with the Sifen system, the system of the quarter day, and over long spans the Sifen rule lags behind heaven: checked by eclipses, every three hundred years it falls off by 1 day. Testing those ancient calendars against the sky today, the coarsest among them place new moons more than 2 full days behind heaven. Reckoning backward from this, the composition of those ‘ancient’ procedures all took place around the end of Zhou and the beginning of Han — it stands to reason that they cannot be older — and when checked still further back against Spring and Autumn conjunctions, they all run ahead of heaven instead, plain proof that they do not date from the Three Dynasties or earlier: that is the sixth ground for doubt. Examining the Treatise on Pitch-Standards and Astronomy in the Book of Han, at winter solstice in Former Han the Sun stood near the boundary of Dou and Niu, its place in du lying at Jianxing, since those positions adjoin one another. Unless an imperial founder commissioned new observations, sighting instruments and water clocks were often lacking — how could unofficial compilers achieve utmost precision without losing a single hairbreadth? The claim about Jianxing is not sufficiently proved.}
\Pr{\AtKey{eP18}}{\hyperlink{oP18}{\color{Ochre}18}}{Faxing’s opinion says: ‘During the unbridled turmoil of the Warring States, court astrologers lost their records; down to the start of the Han, observational standards remained unverified, and later miscellaneous sightings found winter solstice at 22 du of Southern Dipper. What the Yuanhe reform employed agreed directly with the ancient systems, and all the way down to Jingchu there was never a hairbreadth of error.’}
\Pr{\AtKey{eP19}\Mk{mP19}{188}{190}{0}{0}}{\hyperlink{oP19}{\color{Ochre}19}}{Chongzhi replies: The ancient procedures are corrupt and confused, and their details are lost to memory. The yimao calendar was actually used in the Qin dynasty, so it must have had empirical validity in its own day, and its statement can therefore be taken as evidence. When Emperor Wu of Han instituted his calendar reform, testing and verification were thorough and complete, sighting instruments were aligned and water clocks calibrated as recorded in the history of the Former Han, so its stellar measurements and degree determinations cannot have been far off. Now what my critic approves is untrue, while we see that what he rejects is merely his own groundless fancy; accepting that while balking at this is no coherent account, and working the present by turning one’s back on antiquity involves many falsifications indeed — leaning on a single one-sided claim is no match for taking present evidence together with the past. As for the Jingchu rules, they in fact misreckoned the Five Planets so badly that today planets can stand right in opposition to their predicted positions. At the solstice, in former times the Sun had already shifted, yet because Jingchu’s authors roughly regulated only new and full moons and took no trouble to test observations, they copied gnomon shadows, water-clock intervals, dusk, and dawn wholesale from the Yuanhe system. When they did not even know enough to reform the unequal shadows at the two equinoxes, no wonder they erred over the slight annual shift in solar longitude.}
\HeadC{s18}{First answer: the star of midwinter}{Passages 20–21}{First answer: the star of midwinter}{}{辯一：日短星昴}
\OrigHead{\SA{辯一：日短星昴}}
\Guide{What does the \emph{Book of Documents} mean when it names the star Mao for the winter solstice? Zu insists on due south, Dai on another direction.}
\Pr{\AtKey{eP20}}{\hyperlink{oP20}{\color{Ochre}20}}{Faxing’s opinion says: ‘The Book of Documents says: “The day is at its shortest and the star is Mao; thereby determine midwinter.” If one simply reckons the four mid-seasonal months by the months themselves, the culminating lodge always stands at Weiyang; when Xi and He determined the seasons by this, they chose it because it does not change in ten thousand ages. Chongzhi supposes that at winter solstice in the Tang era of Yao the Sun stood some 50 du to the left of its present lodge, and so he adds degree-fractions out of nothing and strips away heaven’s road out of thin air.’}
\Pr{\AtKey{eP21}\Mk{mP21}{191}{196}{0}{0}}{\hyperlink{oP21}{\color{Ochre}21}}{Chongzhi replies: When the Book of Documents determines equinoxes and solstices by four stars culminating at dusk, it speaks from the standpoint of the ruler facing due south. Moreover, the true north-south meridian is easy to sight accurately; in the sweep of stellar motion and visibility, mid-sky culmination is the natural benchmark, and earlier scholars commenting on the Classic all agree without exception on this meaning. Yet Faxing claims that the four stars in the Book of Documents all stand at the seat of Weiyang, which lies in the south-southeastern si sector. Going forward, that misses the due-south direction; going backward, it is not where a star first rises into view either. Twisting the text of the Classic to fit his stubborn notion, defying established exegesis and distorting the facts — this really goes too far. He abandons due-south wu to name south-southeast si, as though there were no stars above wu; and if one must rely on the middle lodge of a quadrant, why would the remaining lodges be insufficient to determine the seasons? If he claims that naming the middle lodge covers all seven lodges of the western quadrant together, then Zui and Shen are still hidden below the horizon and cannot be spoken of; Mao, though visible, would have to be called hidden; and Kui and Lou, already well in view, could not be called hidden either. When neither ‘visible’ nor what is omitted here can serve as the expression, to what could the name attach? If extending the middle lodge to all seven fails to hold in fact, and we carefully examine the Classic’s wording, it says simply ‘the star Mao’ and never ‘from Weiyang’; since Weiyang carries no self-evident meaning there, on what ground does such talk stand? Once reasoning rests on nothing, any foolish phrase can be turned into a doctrine: Zengquan in the morning sky and Sangye in the afternoon sky could all serve as clear proofs, and on what day could equinox ever be distinguished from solstice? Reading his words over two and three times, I can only sigh deeply to myself.}
\HeadC{s19}{First answer: four eclipses of the Moon}{Passages 22–23}{First answer: four eclipses of the Moon}{}{辯一：月蝕檢日}
\OrigHead{\SA{辯一：月蝕檢日}}
\Guide{Zu corrects Dai’s division and brings his best proof. Four eclipses between 437 and 459 show where the Sun really stood, and it was ten du away from the place that Dai’s view requires.}
\Pr{\AtKey{eP22}}{\hyperlink{oP22}{\color{Ochre}22}}{Faxing’s opinion says: ‘Where his rules place the solstice today diverges by nearly half a station, shifting at the rate of 1 du in 45 years and 9 months.’}
\Pr{\AtKey{eP23}\Mk{mP23}{197}{206}{0}{0}}{\hyperlink{oP23}{\color{Ochre}23}}{Chongzhi replies: In defending the Yuanhe solar longitude, Faxing appeals solely to the ancient calendars, which place the winter solstice at Jianxing; yet examined today, the winter solstice of my own rules also lies in that very asterism. For 22 du of Dou today he has not a shred of clear evidence, yet he baselessly disparages my system for diverging by half a station — this truly astonishes my humble mind. Moreover, the remainder of the number of years per du is 11 months, yet his opinion says 9 months: whenever he touches numbers he gets them wrong, and all his points are of this sort. When the Moon is full and undergoes an eclipse, it necessarily lies at exact opposition to the Sun, so by checking the Sun through lunar eclipses its lodge longitude can be determined with certainty. Allow me to test coarseness and precision against verified observations. According to the observational records of the Grand Astrologer: First, in the thirteenth year of the Yuanjia era, twelfth month, sixteenth day, during the first watch of the night, the Moon was totally eclipsed at 4 du of Gui; reckoned by opposition, the Sun had to stand at 6 du of Niu, whereas by Faxing’s opinion it stood at 7 du of Nü. Second, in the fourteenth year, fifth month, fifteenth day, during the fourth watch of the night, the Moon was totally eclipsed at 26 du of Dou; reckoned by opposition, the Sun had to stand at 30 du of Jing, whereas by Faxing’s opinion the Sun stood at 2 du of Liu. Third, in the twenty-eighth year, eighth month, fifteenth day, during the fourth watch of the night, the Moon was eclipsed at 11 du of Kui; reckoned by opposition, the Sun had to stand at 2 du of Jiao, whereas by Faxing’s opinion the Sun stood at 12 du of Jiao. Fourth, in the third year of the Daming era, ninth month, fifteenth day, during the second watch of the night, the Moon was totally eclipsed at the end of Lodge Wei \SA{胃}; reckoned by opposition, the Sun had to stand at 12 du of Di, whereas by Faxing’s opinion the Sun stood at 2 du of Xin. All four of these eclipses agree with my rules without a hairbreadth of discrepancy, whereas what Faxing relies on misses at a stroke by 10 du, defying opposition and shifting lodges in a way plain for anyone to see. Thus we know that since heaven’s numbers shift gradually, our rules must follow them as their canon; when empirical proof shines so bright and clear, how can one trust antiquity and doubt the present?}
\HeadC{s20}{First answer: stars in the Book of Odes}{Passages 24–25}{First answer: stars in the Book of Odes}{}{辯一：流火、定中}
\OrigHead{\SA{辯一：流火、定中}}
\Guide{Two old poems name stars that mark the season. Zu calculates when these stars stood in the south in the time of the poems.}
\Pr{\AtKey{eP24}}{\hyperlink{oP24}{\color{Ochre}24}}{Faxing’s opinion says: ‘In the Book of Odes, “In the seventh month the Fire Star streams downward” refers to the time when the month-marker points to shen under the Xia calendar count; and “When Ding was culminating on the meridian” refers to the solar term Lesser Snow. If the winter solstice truly shifted, then when the Fire Star streamed downward under the Duke of Bin, the noon shadow would have been 1 chi 5 cun long; and when the Palace of Chu was built, the daytime water clock would have measured 53 ke. That is preposterous in the extreme.’}
\Pr{\AtKey{eP25}\Mk{mP25}{207}{215}{0}{0}}{\hyperlink{oP25}{\color{Ochre}25}}{Chongzhi replies: Examining this argument, I find all three of its claims mistaken. When the Book of Odes speaks of the ‘streaming Fire Star,’ it broadly names the star in the midst of its westward descent as a seasonal sign warning of approaching cold; the word ‘streaming’ is not an expression for the very first instant it begins to move past the meridian. Even on Faxing’s own opening premise that winter solstice always stood at 22 du of Dou, the dusk culmination of the Fire Star would fall before Major Heat — how could that even come near the seventh-month boundary of shen? Here he only attacks and refutes himself; this cannot be called correcting my error. And when the Lesser Annuary of Xia says, ‘In the fifth month at dusk, Great Fire culminates,’ was Great Fire standing in the southeast sector of Weiyang too? He further claims that under the rules I establish, the building of the Palace of Chu would have fallen at the start of the ninth month. Yet both the Mao Commentary and Zheng Xuan’s Annotations on the Book of Odes explain ‘When Ding was culminating on the meridian’ as Encampment and Wall culminating at dusk so as to square the four directions; thus true mid-sky culmination lay around 8 du of Encampment. Calculated by my system for the first year [of Duke Wen of Wei], 8 du of Encampment culminated at dusk four days after Start of Winter — that is, from the beginning of the tenth month, and not even as early as the day of Cold Dew. Evidently my critic mistakenly confused the Zhou dynasty with the age of Yao, applying a 50-du shift and thereby landing in this error. As for calling it the solar term Lesser Snow, that is merely his own confident assertion, backed by no explicit classical text.}
\HeadC{s21}{First answer: what north and south mean in the sky}{Passages 26–27}{First answer: what north and south mean in the sky}{}{辯一：列宿分方}
\OrigHead{\SA{辯一：列宿分方}}
\Guide{Dai fears that names and directions lose their meaning if the solstice moves. Zu ties the names to the stars and lets only the Sun move.}
\Pr{\AtKey{eP26}}{\hyperlink{oP26}{\color{Ochre}26}}{Faxing’s opinion says: ‘Confucius said: “I, Qiu, have heard that only after the Fire Star sinks from sight do hibernating creatures finish going underground; yet now the Fire Star is still streaming westward — it is the fault of the calendar officials.” Were things really as Chongzhi mistakenly claims, the stars would have no fixed stations, the trigrams would err in their compass directions, the rectification of names and designations would necessarily differ between antiquity and today, and the pronouncements of the classical canons and proclamations would fail from age to age to share a single track. What were Open and Close in Yao’s day would now become Establish and Remove; today’s station Shouxing would be the Zhou dynasty’s Chunwei; at this very moment Eastern Wall would no longer belong to the Dark Warrior, and Lodge Zhen would suddenly belong to the Azure Dragon. Slandering heaven and turning against the Classics — has it really come to this!’}
\Pr{\AtKey{eP27}\Mk{mP27}{216}{224}{0}{0}}{\hyperlink{oP27}{\color{Ochre}27}}{Chongzhi replies: I hold that the North Celestial Pole abides at the center while the arrayed luminaries constantly display their order, and that the celestial configurations have distinct bodies while yin and yang are set apart. Thus once the feathered Bird of the south and the armored Warrior of the north are arrayed, Water and Fire hold their proper seats; once the azure Dragon of the east and the white Tiger of the west are set out together, east and west have their fixed standards: their names and designations are by no means defined by where the Sun happens to stand. How do we make this clear? The Initial Nine yang line marks the beginning of qi in the due north, and among the seven northern lodges of the Dark Warrior, Xu corresponds to the due-north seat of zi. If an armillary sighting sphere determined compass directions by taking the Sun as master, then the lodging of the Sun at winter solstice ought to lie in Xuanxiao; yet today the Sun’s southernmost excursion lies toward the eastern corner, departing from the body of the northern lodges and missing the center — to what principle could that attach? And if north and south took their titles from winter and summer solar positions, then due-east mao and due-west you would take their designations from spring generation and autumn execution — then how could spring tread the western quarter of righteousness while autumn lodged in the eastern realm of benevolence? Names and principles would be turned utterly upside down! Speaking from this, we know for certain that heaven divides compass directions by the arrayed stellar lodges and not by the four seasons; as sunlight and planets wheel through the cycle of seasons, the Sun does not cling forever to its old rut. As for historical records repeatedly using the visibility and invisibility of culminating stars to mark the seasons, that is simply because mathematical astronomy is hard to master in detail whereas sky appearances are easy to see, so each dynasty relied on whatever matched in its own age as a convenient rule of governance — just as Xia ritual did not carry over unchanged into Shang canons, and how could the martial dance of Shang merely copy the Shao music of Shun? In truth, the Way of heaven and humanity is one: when positions shift, the flowering of technical art moves forward with the age. When monthly positions are termed ‘established,’ that name genuinely follows reality because solar qi is their root — it does not refer to literal pointing by the Northern Dipper’s handle. Checked against recent Han times, Dipper-handle pointing has already shifted by half a station: where is the empirical efficacy in determining seasonal nodes by sighting the Dipper? Either his claim does not come from classical teaching and he leans on hearsay to make a doctrine, or else weft and seasonal-omen texts are full of sophistry with spurious phrases slipped in among them. Stellar stations take their names from compass directions and match the bodies of the lodges; even though equinoxes and solstices migrate, those directional seats never change — who ever spoke of the Azure Dragon and the Fire quadrant trading places, or Metal and Water scrambling their ranks? His taunt about names and designations clashing simply shows a lack of careful study. As for Wall not being in the Dark Warrior and Zhen belonging to the Azure Dragon, sighting degrees and observing gnomon shadows confirm every bit of it in concrete fact; even under the Yuanjia astronomical rules, the beginning of station Shouxing already lay within the bounds of Lodge Yi, and cross-checking Jin astronomical records turns up abundant clear proofs. Heaven’s numbers have been shifting for more than a hundred years. If my critic’s galloping rhetoric and flying sophistry can truly make the Sun’s southernmost excursion not be winter solstice and the full moon not lie opposite the Sun, then his talk may stand. But if the Sun migrates while the stations abide, then there is no ground for his repeated cavils — they are fine evidence for my system, not points an opponent ought to parade. In everything I uphold, I rely strictly on the Classics and Histories, examining the Tang Canon of Yao afar and verifying Han records closer at hand, never daring to lean on fragmented sayings from prognostic apocrypha: this, I submit, is discourse faithful to the Classics. Checking solar longitude through lunar eclipses rests on manifest empirical facts, thoroughly discussed in historical treatises whose documents are preserved right in the palace archives: this, again, is doctrine verified against heaven. Claiming that the four culminating stars of the Canon of Yao all stood in Weiyang, while forcing today’s solar longitude back to the Yuanhe benchmark of four centuries ago — the reproach of ‘slandering heaven and turning against the Classics’ truly belongs right there.}
\HeadC{s22}{Second answer: the length of the year}{Passages 28–30}{Second answer: the length of the year}{}{辯二：測景定冬至、章法}
\OrigHead{\SA{辯二：測景定冬至、章法}}
\Guide{From the shadows of a gnomon Zu calculates the hour of the winter solstices of 173 and 461. With this he defends his new rule for the extra months.}
\Pr{\AtKey{eP28}\Mk{mP28}{225}{225}{0}{0}}{\hyperlink{oP28}{\color{Ochre}28}}{Faxing’s opinion says: ‘Because the Sun has slowness and swiftness, the Dipper has wider and narrower spans. When the ancients instituted the Rule Cycle and set it up as a balanced mean standard, accumulating 19 years always yielded 7 intercalary months; gnomon shadows may wax or wane, yet this cycle cannot be altered. Chongzhi pares away intercalations, destroys the Rule Cycle, and sharply cuts down the annual remainder, so that in 139 years and 2 months his calendar falls abruptly short of the Sifen standard by 1 full day, and in 7,429 years it loses 1 intercalary month. When days are too few, the calendar runs ahead of the seasons; when an intercalation is lost, human affairs fall into disorder. I have humbly heard that by the seasons undertakings are carried out, and by undertakings livelihood is enriched: this is the foundation of the living people and the foremost concern of calendrical reckoning, and I fear in my simplicity that it is not something Chongzhi’s shallow reflections may arbitrarily chisel into.’}
\Pr{\AtKey{eP29}\Mk{mP29}{226}{237}{0}{0}}{\hyperlink{oP29}{\color{Ochre}29}}{Chongzhi replies: According to the Book of Later Han and the account in Qianxiang, although the Sifen astronomical rules divided their Rule Cycles and set up their Eras starting from the Yuanhe reform, their gnomon-instrument shadow constants were determined in the third year of the Xiping era. The Sifen treatise records: at Start of Winter the noon shadow is 1 zhang long, while at Start of Spring the noon shadow is 9 chi 6 cun long. Now at winter solstice, when the Sun reaches its southernmost limit, the solar shadow is longest; since those two solar terms stand an equal number of days before and after winter solstice, their noon shadows ought to be equal. Yet the earlier shadow is longer and the later shadow shorter, differing abruptly by 4 cun — clear proof from the calendar’s own shadows that its computed winter solstice lagged behind heaven. Around those two solar terms the noon shadow changes daily by slightly under 9 and \Fr{1}{2} fen, advancing and retreating at an even, regular pace virtually free of acceleration or deceleration. Reckoned at that rate, if both solar terms are shifted earlier by 2 days and 12 ke, the gnomon shadow at Start of Winter becomes shorter and that at Start of Spring longer, each changing by 2 cun so that both noon shadows measure 9 chi 8 cun alike — those were the true days of Start of Winter and Start of Spring. Reckoning from this, the winter solstice set down by that calendar likewise lagged behind heaven by 2 days and 12 ke. In the third year of the Xiping era, the reigning calendar placed winter solstice on dingchou right at noon; subtracting 2 days and 12 ke proves that in true sky time winter solstice fell on yihai at 38 ke after midnight. Furthermore, I myself measured gnomon shadows across successive years, personally verifying every fen and cun: my bronze gnomon was rigid and unyielding, unmoved by scorching sun or dampness, and the sunlit shadow edge was bright, clean, and sharply delineated down to the finest hair. In the fifth year of the Daming era, on the tenth day of the tenth month, the noon shadow measured 1 zhang 7 cun 7 and \Fr{1}{2} fen; on the twenty-fifth day of the eleventh month, 1 zhang 8 cun 1 and \Fr{3}{4} fen; and on the twenty-sixth day, slightly over 1 zhang 7 cun 5 fen. Halving the interval to take the midpoint shows that true astronomical winter solstice had to fall on the third day of the eleventh month. To find its exact time of day: subtract the shadows of the latter two days from each other to obtain the daily difference rate, and double it as the divisor; subtract the shadows of the first two days and multiply by 100 ke as the dividend; dividing the dividend by the divisor yields the moment of winter solstice at 31 ke after midnight — one day later than in the Yuanjia calendar, and the true value of heaven’s numbers. Measuring and checking throughout the whole year, increments and decrements match evenly; testing across different years, near and far conform to the rate. On the strength of these verified observations I examined and rectified the Rule Cycle. Now when computed by my system, the ke comes out just as above; I humbly judge this to be of utmost precision, worthy to serve forever as a fixed standard.}
\Pr{\AtKey{eP30}\Mk{mP30}{238}{245}{0}{0}}{\hyperlink{oP30}{\color{Ochre}30}}{Examining the six ancient calendars, all agreed with the Sifen system; over long spans the numbers of the Sifen system lag behind heaven, erring on conjunctions by 1 day every three hundred years. For that reason, across the four hundred years of the Han dynasty solar eclipses repeatedly fell on the last day of the lunar month; from the Wei dynasty onward this rule was therefore abolished, and nobody in the world condemned the change, because it proved effective against heaven. Taking Rule Years as 19 is coarser still — it comes out of those same early procedures and nowhere appears in the Classics — yet Faxing’s opinion claims that this rule has stood since antiquity with numbers that may never be altered. If an ancient method, however coarse, must be followed forever, then were his fallacious argument accepted, Faxing would want to reimpose the Sifen calendar on the present day. Can reason allow such a thing? I cannot fathom it. If he claims that my present reform is discrepant and misses the mean, I have yet to hear a single piece of clear evidence capable of overturning my rules. When He Chengtian’s Yuanjia astronomical procedure subtracted 2 from the intercalary remainder, it failed to harmonize advance and retreat simply because it retained the coarse old 19-year denominator; as for discarding excess to seek the true value, that was not contrary to principle. Were things as Faxing’s opinion demands — that ancient rates may never be changed and fractions never augmented or diminished — then Chengtian’s own rules would likewise be branded a transgression, and for the timing of solar terms we would have to revert to Jingchu, whose two solstices already err by 3 full days. Without ever noticing that glaring error, he arbitrarily calls my system mistaken: knowing that with too few days the calendar runs ahead of the seasons, he fails to grasp the grave delusion of piling up excess intercalary months. Truly, one who has never witnessed celestial verification cannot fathom the essentials of astronomical reckoning; the foundation of the living people is assuredly not something to be settled by offhand opinion. Moreover, at the outset Faxing declared that only one who ‘knows the changes of the gnomon shadow to the last’ can pare away old rules, yet now he turns around and claims that ‘the waxing and waning of gnomon shadows cannot serve as a standard’ — contradicting and attacking himself at every step, with no idea where to stand. If calculating cannot rely on shadow standards, and heaven’s workings are cut off from mind and eye, I fail to see on what basis any astronomical canon could ever be established. From the Spring and Autumn period down to the present, across more than a thousand years, checking conjunctions through solar eclipses reveals no irregular drift whatever — clear proof that the Sun’s motion has constancy. And having measured shadows throughout whole years and scrutinized the finest hairbreadths, when I test backward against earlier records they tally like two halves of a tally-slip. Mencius held that ‘the solstices of a thousand years hence may be known without rising from one’s seat,’ and those words are true indeed. For the claim that ‘the Sun has slowness and swiftness,’ no evidence has ever been seen; floating rhetoric and baseless disparagement give me nothing to fear.}
\HeadC{s23}{Third answer: the middle of the north}{Passages 31–32}{Third answer: the middle of the north}{}{辯三：虛為北中}
\OrigHead{\SA{辯三：虛為北中}}
\Guide{A short reply, since the matter has been settled above. The old words that Dai cites mean an instrument and not stars.}
\Pr{\AtKey{eP31}}{\hyperlink{oP31}{\color{Ochre}31}}{Faxing’s opinion says: ‘Having already claimed that winter solstice shifts year by year, Chongzhi simultaneously calls Xu the north-center — abandoning the body to blame the shadow scarcely describes such confusion. Why so? In heaven nothing is bright save through the Sun; on earth directions are distinguished by the Dipper. Suppose winter solstice once lay in Xu: then the ecliptic would lie still farther off, the northeast ought to become the Palace of the Yellow Bell, Encampment and Wall ought to belong to the seat of Xuanxiao, and how could Lodge Xu still be the north-center? Even if one twisted things so that equinoxes and solstices repeatedly migrated while stellar stations remained unaltered, and Zhaoyao shifted its cord-line while the twelve pitch-standards stayed as before, then the Seven Regulators would no longer be brought into alignment by Xuanji and Yuheng, the establishment of the seasons would no longer be indexed by Sheti, and none could tell where the Five Phases reside or on what the Six Correlates rest.’}
\Pr{\AtKey{eP32}\Mk{mP32}{246}{247}{0}{0}}{\hyperlink{oP32}{\color{Ochre}32}}{Chongzhi replies: Every cavil in this clause has already been answered in full in my preceding sections. Changing stellar stations, shifting compass directions, and denying that Xu occupies the due-north center — despite his multiplying citations and piling up alleged proofs, he merely tangles himself in confusion; all of these are my critic’s own misreadings, not faulty provisions of my rules. As for bringing the Seven Regulators into alignment by Xuanji and Yuheng, that truly refers to an astronomical sighting instrument: Zheng [Xuan] and Wang [Fan] set forth and expounded that interpretation with clear and sound authority, and although rival explanations exist, they do not represent the true meaning.}
\HeadC{s24}{Fourth answer: the first year}{Passages 33–34}{Fourth answer: the first year}{}{辯四：上元甲子}
\OrigHead{\SA{辯四：上元甲子}}
\Guide{Is an epoch with the first name of the cycle a forced fit? Zu refers to the recorded eclipses of a thousand years and asks Dai for one that his system misses.}
\Pr{\AtKey{eP33}}{\hyperlink{oP33}{\color{Ochre}33}}{Faxing’s opinion says: ‘In setting up Epochs and establishing Eras, each school had what it prized, either grounding its text in prognostic charts and prophecies or taking empirical verification from its own time. Yet Chongzhi says: “The various schools are tangled in dispute, and none has ascertained their conjunction.” In antiquity, under the Yellow Emperor’s xinmao epoch, Sun and Moon did not transgress; under Zhuanxu’s yimao epoch, the four seasons did not err; under Jingchu’s renchen epoch, the last day of the month showed no errant moonlight; under Yuanjia’s gengchen epoch, the new moon showed no misplaced shadow: were these not true followers of heaven? By artificially insisting on jiazi, Chongzhi may rightly be said to contrive a forced fit so as to seek heaven.’}
\Pr{\AtKey{eP34}\Mk{mP34}{248}{251}{0}{0}}{\hyperlink{oP34}{\color{Ochre}34}}{Chongzhi replies: An astronomical system stands or falls by verified precision; it leaves no room for partisan whims. Matching prognostic prophecies or straining after far-fetched glosses is nothing I can accept, and a makeshift rule that checks out in its own moment yet cannot reach across ages is likewise something I cannot rest content with. Having the High Epoch fall upon the first stem-branch name makes its structural form clear and its principle upright. On what authority does that xinmao story rest? How spurious and garbled the ancient procedures are has already been shown in my earlier sections; drowning in grand names while losing concrete reality is scarcely what probing hidden principles means. If someone argues that a calendar can fit only a single era, cannot serve for long, and takes its epoch merely wherever cycles happen to meet without any fixed year, let me settle the matter now by verified results: From Xia and Yin times and earlier, written records have perished; yet the Spring and Autumn Annals and the Han histories consistently record solar eclipses and exact conjunctions in clear, verifiable detail. Tested by my system, the computed numbers agree across the board without a single empty assumption; if one follows precision and finds no divergence across a thousand years, then even what is remote can be known. Surveying the earlier rules thoroughly, I find wide discrepancies everywhere — some miss conjunction by 3 days, others shift solar terms by seven double-hours, and not one can carry down cleanly to the present day. When an earlier epoch fell in yichou, prior scholars criticized it as irregular; now that mine lands squarely on jiazi, my critic turns around and suspects it of contrived fitting. Since no year without a stem-branch name has ever existed since antiquity, which year is one who calculates backward to an origin supposed to choose? At that rate, the making of astronomical canons would have to cease altogether! Whatever is artificially forced to fit in one place must necessarily fail to fit in another: I ask to hear one clear piece of evidence so that principle and fact may be put to the test.}
\HeadC{s25}{Fifth answer: one beginning for all motions}{Passages 35–36}{Fifth answer: one beginning for all motions}{}{辯五：七曜同元}
\OrigHead{\SA{辯五：七曜同元}}
\Guide{The changing speed of the Moon and the course of Jupiter can be measured and calculated. Zu explains why earlier systems needed several starting points.}
\Pr{\AtKey{eP35}}{\hyperlink{oP35}{\color{Ochre}35}}{Faxing says: ‘Once one has an epoch for nodal conjunctions, eclipses can already be found; as for the exact bounds of slow-and-fast lunar motion, those lie beyond what any ordinary mortal can fathom. In former times Jia Kui glimpsed their variation in outline, and Liu Hong roughly set down a procedure for them, yet when it comes to the exact numbers of coarseness and precision, nobody can fathom their ultimate limit. Moreover, the residences of the Five Planets sometimes expand and contract — for instance, when Jupiter stood in Zhen, it appeared having leaped across seven stations. Since practitioners calculate backward only in order to meet the present, from what happened in the past we can judge with certainty what will happen in the future. The reason Jingchu placed offsets at the head of its Era, and Yuanjia furthermore set up separate proximate sub-epochs for each planet, was that both saved labor for practical use and refused to indulge in empty extrapolation as a needless nuisance. Chongzhi both defies heaven in his alterations and frames rules merely to gratify his own wishes; in my humble judgment, this is a grave fault in regulating an astronomical system.’}
\Pr{\AtKey{eP36}\Mk{mP36}{252}{258}{0}{0}}{\hyperlink{oP36}{\color{Ochre}36}}{Chongzhi replies: The rate of slow-and-fast lunar motion does not issue from marvels or prodigies: it has visible form that can be checked and numbers that can be calculated. Since Liu Hong and Jia Kui were able to set forth its beginnings, later workers can build cumulatively upon their labor to achieve high precision. His opinion further says: ‘The residences of the Five Planets sometimes expand and contract — for instance, when Jupiter stood in Zhen, it appeared having leaped across seven stations,’ assuming that Jupiter ought to advance by exactly one station per year. In fact, in its course Jupiter regularly passes a little beyond one station each year, so that every time it completes seven circuits of heaven it leaps forward by one full station. Across generations ten different astronomical systems, each matching its own era, all shared this exact numerical law, and the sky observations recorded in historical treatises confirm it as well. Thus Jupiter’s station-excess motion follows its own fixed standard; it is no case of wild erratic wandering abruptly jumping clear across to the opposite side of the sky. Were it truly caused by periodic expansion and contraction, how could Jupiter always run fast and never slow? Anyone who discerns the luminaries and measures celestial configurations must weigh fractions, analyze degrees, examine past records, and test future predictions, taking observed reality as standard and the Classics and Histories as foundation. Crooked arguments and fragmentary lore are mostly baseless sophistry, and the star manuals of Gan De and Shi Shen contradict one another; now to seize upon a single sentence from a manual and force a faulty doctrine out of a single corrupt character, clinging stubbornly to a one-sided claim so as to obscure sound principle — this my humble mind cannot accept. If one begins reckoning from a recent date, all methods can be made to start together; yet the two Era Offsets of Jingchu and the separate sub-epochs of He Chengtian arose in truth because their odd and even factors failed to harmonize, so their cycles could never terminate simultaneously, forcing them to abandon what lay before and set up later sub-epochs for mere convenience. In putting forward a proposal and advancing a treatise, does one prize eccentricity for its own sake? Rather, one lets the facts be made plain by the writing, so that the force of the words can be carried to its end. Tracing the High Epoch back to a remote year where all numerical cycles begin together is the true structural body of an astronomical procedure, irreproachable in principle — yet my critic calls it the gravest of faults. By that logic, when Yuanjia set up its epoch, even though its seven rates lay out of alignment, it still matched its Era to jiazi and brought solar qi and lunar conjunction to simultaneous completion — so that too would have to be called a lesser fault. Must one fabricate an empty High Epoch that merely pretends to start the system, whose year avoids the first stem-branch name, in which the Sun avoids the head of the twelve stations, and in which intercalary remainder, conjunction fraction, Moon, and Five Planets — all seven rates — are forbidden ever to terminate cleanly, before it counts as a sound and balanced work? As for framing rules to suit my wishes, it is true: they are, I say, what the mind can rest content with; accusing my reforms of defying heaven comes from a critic who has never glimpsed the underlying principle.}
\HeadC{s26}{Sixth answer: the two periods of the Moon}{Passages 37–38}{Sixth answer: the two periods of the Moon}{}{辯六：遲疾陰陽}
\OrigHead{\SA{辯六：遲疾陰陽}}
\Guide{Dai holds that the Moon’s return to its fastest motion and its return to the Sun’s path must take the same time. Zu shows what would follow from this, and corrects two numbers.}
\Pr{\AtKey{eP37}}{\hyperlink{oP37}{\color{Ochre}37}}{Faxing says: ‘The Sun has eight tracks, combining to form a single path; the Moon has a single path, separating into nine tracks. With the node on the left and fast motion on the right, diverging by double and half, by the principle of completing one circuit their numbers of days ought to be identical. Yet Chongzhi’s Anomalistic Circuit and Nodal Circuit differ by 9,040; when its yin-yang cycle makes 79 circuits and a remainder, the slow-and-fast cycle falls short by one full lap. Thus when it ought to contract it expands instead, and when it ought to diminish it augments further.’}
\Pr{\AtKey{eP38}\Mk{mP38}{259}{268}{0}{0}}{\hyperlink{oP38}{\color{Ochre}38}}{Chongzhi replies: Although this argument rambles without foundation, the trail of its words can still be examined. Comparing the Sun’s eight tracks to the Moon’s nine paths would imply that the Moon’s orbital track must follow one fixed rut circling heaven without any deviation. If so, nodal conjunctions would have to occur at a fixed stellar place — how could eclipses occur sometimes in Dou and sometimes in Niu? Whenever the Moon occupied the same single du of a lodge, its polar distance would always have to be identical — how could it stand now farther north and now farther south without a rule? And if the Sun and Moon are not analogous after all, then is his talk about the Sun’s eight tracks mere superfluous filler? His phrase ‘node on the left and fast motion on the right’ is thoroughly muddled: does he mean that the node stands diametrically opposite fast motion, or that on departing the node the Moon immediately enters fast motion? If departing the node immediately enters fast motion, then the node itself lies at mean lunar speed — namely on Day 7 and Day 21 of the slow-and-fast table — so whenever an eclipse occurs at the node, the Moon would always stand at the extreme of expansion or contraction, and how could increase and decrease ever be now larger and now smaller? If instead the node stands opposite fast motion, then the opposite node would always mark the start of the slow-and-fast table — how could eclipses fall now deep and now shallow in the table? As for ‘diverging by double and half,’ old and new systems share that alike; by parading this phrase again, what does he hope to prove? I have surveyed astronomical treatises ancient and modern, almost all of them, yet a doctrine like this I have never before heard: afar it defies established standards, close at hand it contradicts heaven’s numbers, and searching it in my humble mind leaves me deeply bewildered. That the slow-and-fast cycle and the yin-yang cycle do not generate each other, and that the moments of eclipses therefore advance and retreat without a fixed rule, has long been set down in earlier procedures and thoroughly explained by former scholars. When Faxing now claims their day-counts ought to be identical, I submit that my critic has never grasped even the elementary meaning of the subject; the absurdity is self-evident and needs no lengthy refutation. Having alleged that expansion and contraction lose their balance, why did he fail to write out the full calculation? Perhaps he half-suspected his own claim and therefore left his statement vague and sketchy? Moreover, when taking whole circuits as rates, one must cross-multiply by their fractions; both numbers set down by Faxing are wrong, even mistaking 80 for 79. ‘Expanding when it ought to contract, augmenting further when it ought to diminish’: those words apply right to his very own clause. Reviewing his opinion as a whole, not only would my system be imprecise — by his reasoning He Chengtian’s rules would be far more erroneous still; if my system ought to be discarded, Chengtian’s procedure is all the more unusable. Since Faxing’s own insight is so thorough, he really ought to launch a sweeping reform of his own: a solstice where the shadow is not at its extreme, a full moon that does not lie opposite the Sun — for all such novel doctrines he must surely have a marvelous argument!”}
\HeadC{s27}{How it ended}{Passage 39}{How it ended}{}{宮車晏駕}
\OrigHead{\SA{宮車晏駕}}
\Guide{The emperor prefers the new system, and then he dies.}
\Pr{\AtKey{eP39}\Mk{mP39}{269}{271}{0}{0}}{\hyperlink{oP39}{\color{Ochre}39}}{At the time, Faxing enjoyed the special favor of Emperor Xiaowu and the whole realm feared his power; once he raised a dissenting opinion, the other deliberators all sided with him. Only Palace Writer Chao Shangzhi upheld Chongzhi’s procedure and argued firmly on the evidence that it ought to be adopted. The Emperor, fond of rare achievement and admiring antiquity, wished to adopt Chongzhi’s new rules; as it was then the eighth year of the Daming era, he intended to proclaim a new reign era the following year and reform the calendar on that occasion. Before it could be put into effect, however, the palace carriage rode out late.}
\HeadC{s28}{Notes of the eighteenth-century editors}{Passage 40}{Notes of the eighteenth-century editors}{}{考證}
\OrigHead{\SA{考證}}
\Guide{Five corrections by the scholars who edited the book for the palace.}
\Pr{\AtKey{eP40}\Mk{mP40}{272}{275}{0}{0}}{\hyperlink{oP40}{\color{Ochre}40}}{Textual Collation Notes to Book of Song, Scroll 13: On ‘To find the next month, add 29 to the Greater Remainder’: for ‘add,’ the Imperial Academy edition erroneously prints ‘like’; now corrected. On ‘Epoch Divisor: 592,365’: for ‘two thousand,’ the Imperial Academy edition erroneously prints ‘three thousand’; now corrected. Supplementary note: On leaf 47 verso, column 3, ‘simply reckoning the four mid-seasonal months by the months,’ all earlier editions misprint ‘reckon’ as ‘cord’; emended from the quotation below. On leaf 48 recto, column 3, ‘the trigrams would err in their compass directions,’ the Palace printed edition misprints ‘trigrams’ as ‘fiefs’; emended from the Imperial Academy edition and the Mao edition. On leaf 51 recto, column 4, ‘my astronomical system,’ the Palace printed edition misprints ‘of’ as ‘its’; emended according to the sense of the context.}
\HeadB{p4}{What the old histories tell of him}{What the old histories tell of him}{}{史傳}{}
\HeadC{s29}{How large is the circle?}{Passage 41}{How large is the circle?}{}{圓周率}
\OrigHead{\SA{圓周率}}
\Guide{From the \emph{Book of Sui}, chapter 16, written in the seventh century. His own book is lost, and this paragraph is all that is known of his most famous result.}
\Pr{\AtKey{eR41}\Mk{mR41}{276}{281}{0}{0}}{\hyperlink{oR41}{\color{Ochre}41}}{In the nine reckonings of old the rate of the circumference was 3 and the rate of the diameter 1. This method is coarse and faulty. Liu Xin, Zhang Heng, Liu Hui, Wang Fan, Pi Yanzong, and others each set up a new rate, but none of them struck the true measure. At the end of the Song, Zu Chongzhi, Staff Clerical Officer of South Xu Province, opened up a finer method. He took the diameter of a circle as one hundred million, which he made 1 zhang. For the circumference he found as the number in excess 3 zhang 1 chi 4 cun 1 fen 5 li 9 hao 2 miao 7 hu, and as the number in deficit 3 zhang 1 chi 4 cun 1 fen 5 li 9 hao 2 miao 6 hu. The true number lies between these two limits. The fine rate: diameter 113, circumference 355. The rough rate: diameter 7, circumference 22. He also devised the opening of the difference-area and the opening of the difference-solid, and joined to them the comparison with the true circle. What he wrote is concise and exact; among those who reckon he was the best. The book that he composed is called the \emph{Zhui shu}. None of the officials of the schools could fathom its depth, and so it was laid aside and no longer studied.}
\HeadC{s30}{His life}{Passages 42–46}{His life}{}{祖沖之傳}
\OrigHead{\SA{祖沖之傳}}
\Guide{From the \emph{Book of Southern Qi}, chapter 52, by Xiao Zixian (489–537), a grandson of the emperor for whom Zu rebuilt the south-pointing carriage.}
\Pr{\AtKey{eR42}\Mk{mR42}{282}{283}{0}{0}}{\hyperlink{oR42}{\color{Ochre}42}}{Zu Chongzhi, whose courtesy name was Wenyuan, was a man of Ji in Fanyang. His grandfather Chang was Chamberlain for the Palace Buildings under the Song; his father Shuozhi had the rank of an Attendant at Court. When he was young, Chongzhi studied the past, and he had an inventive mind. Emperor Xiaowu of the Song had him serve in the academy of the Hualin Park and gave him a house, a carriage, and robes. He began his career as a clerical officer in South Xu Province and as an adjutant in the office of a Duke. In the Yuanjia era of the Song the system made by He Chengtian was in use. It was finer than the eleven systems of old, but Chongzhi found it still coarse, and so he made a new method. He submitted a memorial that said: [here follows the memorial, passages 1 to 5].}
\Pr{\AtKey{eR43}\Mk{mR43}{284}{284}{0}{0}}{\hyperlink{oR43}{\color{Ochre}43}}{When this had been submitted, Emperor Xiaowu ordered those at court who understood astronomical systems to raise objections to it, and they could not refute him. Just then the emperor died, and the system was not put into use. Chongzhi was sent out as magistrate of Lou County, and was then made Supervisor of the Receptionists.}
\Pr{\AtKey{eR44}\Mk{mR44}{285}{288}{0}{0}}{\hyperlink{oR44}{\color{Ochre}44}}{Earlier, when Emperor Wu of the Song had conquered the land within the passes, he had come into possession of the south-pointing carriage of Yao Xing. It had the outer form but no mechanism, and whenever it drove, a man was put inside to turn it. In the Shengming era, when the Grand Progenitor was regent, he had Chongzhi restore it after the old method. Chongzhi rebuilt it with a mechanism of bronze. It could be turned round without end and kept pointing in one direction; there had been nothing like it since Ma Jun. At that time there was a man from the north, Suo Yulin, who said that he too could make a south-pointing carriage. The Grand Progenitor had him and Chongzhi each build one, and had the two tried against each other in the Leyou Park. His was considerably off, and so it was broken up and burned. In the Yongming era Ziliang, the prince of Jingling, was fond of old things, and Chongzhi made a tilting vessel and presented it to him.}
\Pr{\AtKey{eR45}}{\hyperlink{oR45}{\color{Ochre}45}}{When Crown Prince Wenhui lived in the Eastern Palace, he saw Chongzhi’s astronomical system and asked Shizu to put it into use. Soon afterward Wenhui died, and the matter came to rest again. Chongzhi was made Commandant of the Changshui Regiment and kept his former office besides. He wrote a treatise, \emph{On Securing the Borders}, in which he proposed to open up farms worked by soldiers and to extend agriculture. In the Jianwu era Emperor Ming had Chongzhi travel through the four quarters to start great works that could benefit the people. But there was one campaign after another, and in the end nothing came of it.}
\Pr{\AtKey{eR46}\Mk{mR46}{289}{291}{0}{0}}{\hyperlink{oR46}{\color{Ochre}46}}{Chongzhi understood the pitch of bells and pipes. At the board game bosai he stood alone in his time; nobody could match him. Because Zhuge Liang had had his wooden ox and gliding horse, he built a device that needed neither wind nor water: once the mechanism was set, it moved by itself and cost no human strength. He also built a thousand-li boat and tried it on the river at Xinting; it went more than a hundred li in a day. In the Leyou Park he built hammers and mills driven by water, and Shizu came in person to look at them. He was also outstandingly good at calculation. In the second year of the Yongyuan era Chongzhi died, seventy-two years old. He wrote on the meaning of the \emph{Changes}, the \emph{Laozi}, and the \emph{Zhuangzi}, explained the \emph{Analects} and the \emph{Classic of Filial Piety}, commented on the \emph{Nine Chapters}, and composed the \emph{Zhui shu} in several dozen sections.}
\HeadC{s31}{How his system came into use}{Passages 47–48}{How his system came into use}{}{梁、陳用祖沖之曆}
\OrigHead{\SA{梁、陳用祖沖之曆}}
\Guide{From the \emph{History of the Southern Dynasties}, chapter 72, and the \emph{Book of Sui}, chapter 17. Almost fifty years after the debate the two systems were tested against each other in the sky.}
\Pr{\AtKey{eR47}\Mk{mR47}{292}{293}{0}{0}}{\hyperlink{oR47}{\color{Ochre}47}}{His son was Gengzhi. Gengzhi, whose courtesy name was Jingshuo, learned the craft of the family when he was young and went into it down to the finest detail. He too had an inventive mind; at his most inspired, not even Ban and Chui surpassed him. When he was deep in some fine point, not even thunder could get in. Once he was out walking and met the minister Xu Mian; he ran into him with his head, and only when Mian called out did he come to himself. The system with which his father had replaced He Chengtian’s had not yet been put into use at that time. At the beginning of the Tianjian era of the Liang, Gengzhi revised it once more, and so it came into use at last. He rose to be Chamberlain for the Imperial Boats.}
\Pr{\AtKey{eR48}\Mk{mR48}{294}{297}{0}{0}}{\hyperlink{oR48}{\color{Ochre}48}}{The Liang at first followed the Qi and used the Yuanjia calendar of the Song. In the third year of the Tianjian era an edict ordered that the system be settled. The supernumerary gentleman Zu Geng submitted: “Since the Jin, your servant’s forefathers have held this office from generation to generation. Looking back, there have been twelve dynasties from the Yellow Emperor until today. Their systems differed in the epoch; they also differed, coarser or finer, in the circle of the sky and the fraction of Dou. Each age used its own and left one method behind. In the Daming era of the Song your servant’s late father examined the methods of old, made a correct system of them, and handed it down to posterity. Everything has been confirmed by the facts, and it must not be altered.” In the eighth year Geng again submitted a paper on the question. An edict ordered the Grand Astrologer Jiangjiang Daoxiu and others to observe the solar terms and new moons, the eclipses, and the courses of the Seven Luminaries beside the new and the old system, from the eleventh month of the eighth year to the seventh month of the ninth. The new system was precise and the old one coarse. Geng then submitted: “He Chengtian’s system, which the astronomers use today, has drifted somewhat away from heaven. The courses of the planets are out of order, and one cannot rely on it. By edict the matter was given to the observatory, to be tested against the new system for coarseness and precision. The predictions were handed in a hundred days ahead, and once more after that. From last winter to the present new moon, the hits and misses have been reported month by month. The courses of the Seven Luminaries are deep and subtle in their principles and numbers; once the source is lost, the error grows with the years. If what has been submitted can perhaps be put into use, it should be from the coming New Year on.” In the first month of the ninth year the calendar was issued by the system with the epoch \emph{jiazi} that Zu Chongzhi had made. In the tenth year of the Datong era an edict ordered that a new system be made. It had \emph{jiazi} as its epoch, 619 as Rule Years, and 1,536 as Day Divisor; the winter solstice moved by one du in 183 years; for the new moons the Lesser Remainder was determined by the slow-and-fast motion, so that there were three long and two short months. Before it could be put into use, the rebellion of Hou Jing came, and it was shelved. The Chen followed the Liang and also used Zu Chongzhi’s system, and changed nothing in it.}

\WideText
\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{}{注}
\Full{The numbers of the text were calculated again, and the notes show how. A click on the number of a page leads back to the passage.}
\NtHead{s0}{Passages 1–3}{What is wrong, and two changes}
\Nt{1}{eP01}{1: sixth year of the Daming era}{The year 462. Zu Chongzhi (429–500) was thirty-three and held a minor post in a province. The debate is told in the \emph{Book of Song}, the history of the dynasty that Shen Yue finished in 488, a quarter of a century after the event.}
\Nt{2}{eP01}{1: submitted a memorial saying}{The \emph{Book of Southern Qi}, which quotes the memorial in its life of Zu, has a longer opening. There he says that he has compared the records of more than two thousand years, and goes on: “Besides, I measured with template and foot rule myself, watched the instruments and the water clocks in person, used my eyes down to the last hair and my mind down to the last counting rod.”}
\Nt{3}{eP01}{1: astronomical systems}{A system (\emph{li}) is more than a calendar. It is a set of constants and rules from which one calculates the new moons, the seasons, the eclipses, and the places of the Sun, the Moon, and the planets for any date. The state used one system at a time and replaced it when it no longer agreed with the sky.}
\Nt{4}{eP01}{1: What He Chengtian memorialized}{He Chengtian (370–447) presented his system in 443. It came into use in 445 under the name of the era, Yuanjia, and was still in force in 462. It is therefore the official system that Zu attacks and that Dai Faxing defends.}
\Nt{5}{eP01}{1: off by 3 du}{A \emph{du} is the distance that the Sun moves among the stars in one day on average. The whole circle has as many du as the year has days, a little over 365¼, so that one du is $360°/365.26$, or about 0.986 of our degrees.}
\Nt{6}{eP01}{1: the gnomon shadows at the two solstices}{The gnomon is an upright post. Its noon shadow is longest on the day of the winter solstice and shortest at the summer solstice. Zu measures the winter solstice of 461 in this way in passage 29 and finds it one day later than the official system has it.}
\Nt{7}{eP01}{1: shift across two lodges}{The lodges are 28 sections of the sky of unequal width, counted along the equator. Each begins at a certain star. The place of the Sun, the Moon, or a planet is given as so many du in a lodge.}
\Nt{8}{eP01}{1: solar terms and intercalations}{The year is divided into 24 solar terms of about 15.2 days each, which begin with the winter solstice. The months follow the Moon. A month without one of the twelve middle terms becomes an extra, intercalary month; if the solstice is wrong by a day, the extra month can fall in the wrong place.}
\Nt{9}{eP02}{2: 19 years has 7 intercalary months}{Twelve months of the Moon have about 354.37 days, which is 10.88 days less than a year. The old remedy is seven extra months in 19 years: $12\cdot 19+7=235$ months. This would be exact if the year had $235/19$ months.}
\Nt{10}{eP02}{2: after two hundred years}{With Zu’s own constants the old rule gives $\frac{7}{19}-\frac{144}{391}=\frac{1}{7{,}429}$ of a month too much in every year. That is one day in 252 years. With the true lengths of the year and the month at that time it is one day in about 225 years. Zu’s two hundred is a round number.}
\Nt{11}{eP02}{2: 391 years contain 144 intercalary months}{That is, $12\cdot 391+144=4{,}836$ months in 391 years, or $\frac{144}{391}=0.368286$ extra months in a year. The true figure was 0.36827, or 0.36829 if the year is counted from one winter solstice to the next; the old rule has 0.36842. The error is thus reduced to a tenth or less. Zu’s cycle consists of twenty old ones and eleven years with four extra months: $391=20\cdot 19+11$ and $144=20\cdot 7+4$.}
\Nt{12}{eP02}{2: into agreement with Zhou and Han records}{The old histories note solar eclipses with their dates, and an eclipse of the Sun can only happen at new moon. A system can thus be tested on the past. Zu says in passage 34 that his passes this test.}
\Nt{13}{eP03}{3: the Canon of Yao}{A chapter of the \emph{Book of Documents} about Yao, one of the sage rulers of the earliest times, who bears the title Tang. In it Yao orders his astronomers to fix the seasons by four stars. The Tang era of this text is his reign.}
\Nt{14}{eP03}{3: the star is Mao}{That is, Mao, the Pleiades, stands due south at dusk on the day of the winter solstice. By the table in Zu’s system the point due south at that hour is 82.9 du east of the Sun. If Mao, 11 du wide, is to stand there, the Sun must be 46 to 57 du east of its place in Zu’s own time. This is where his “some 50 du” come from.}
\Nt{15}{eP03}{3: to the left}{An observer looks south, and east is on his left. The Sun moves eastward among the stars in the course of the year; the place where it stands at the winter solstice moves slowly the other way, to the right.}
\Nt{16}{eP03}{3: 6 du of Qianniu}{Qianniu, or Niu for short, is the lodge east of Dou, and Dou is 26 du wide. Counted from the first star of Dou, Zu’s list runs 32 (Qin), 26 (104 BCE), 22 (85), 17 (384), and 11 (his own time). The true places, by today’s calculation, were 23, 22, 19, 14, and 13. The movement is real, but the older observations stand too far east, and so the list makes it look faster than it was.}
\Nt{17}{eP03}{3: Taichu system}{The system of 104 BCE, introduced under Emperor Wu.}
\Nt{18}{eP03}{3: Sifen rules}{The “quarter” system of 85, called after its year of 365¼ days.}
\Nt{19}{eP03}{3: checked the Sun by lunar eclipses}{The stars near the Sun cannot be seen. But in an eclipse of the Moon the Sun stands exactly opposite, half a circle or 182.6 du away, and the stars around the Moon are visible. Jiang Ji, who worked about 384, used this to find the Sun’s place. Zu does the same in passage 23.}
\Nt{20}{eP03}{3: the difference reaches 2 du}{By Zu’s constants the solstice moves by $\frac{860}{39{,}491}$ du in a year, one du in 45.9 years and two in 91.8. This is too fast. The true movement is one du in about 71 years along the Sun’s path, or one in about 64 years when it is counted along the equator in Dou, as he counts it.}
\Nt{21}{eP03}{3: keep a fixed place}{This is the main point of the memorial. The older systems took it that the Sun, after a year of the seasons, is back at the same star. It falls short of it by a little, because the axis of the Earth slowly turns. Today this is called the precession of the equinoxes. Dai Faxing will deny it.}
\Nt{22}{eP03}{3: shift slightly year by year}{In Zu’s system the year of the seasons (365.24281 days) is shorter than the Sun’s full circle through the stars (365.26459 du, one du a day). The difference is 0.0218 du a year. At this rate the solstice would go once around the sky in 16,773 years; in truth it takes about 26,000.}
\NtHead{s1}{Passages 4–5}{Three rules, and a request}
\Nt{23}{eP04}{4: zi is the head of the twelve stations}{\emph{Zi} is the first of the twelve signs that are used to count hours, months, years, and directions. As a direction it is due north, as an hour midnight, as a month the one with the winter solstice.}
\Nt{24}{eP04}{4: corresponds to Initial Nine}{In the \emph{Book of Changes} a figure has six lines, whole (yang) or broken (yin), which are read from below. “Initial Nine” is a whole line at the bottom. It stands for the light and the warmth that begin to rise at the winter solstice.}
\Nt{25}{eP04}{4: Lodge Xu lies at the center}{The seven northern lodges are Dou, Niu, Nü, Xu, Wei, Encampment, and Wall. Xu is the fourth of them.}
\Nt{26}{eP04}{4: The earlier scholar Yu Xi}{Yu Xi (281–356) was the first in China to distinguish the year of the seasons from the Sun’s circle through the stars. He let the solstice move by one du in fifty years.}
\Nt{27}{eP04}{4: starts from 1 du of Xu}{This can be tested. From the High Epoch to the winter solstice of 461 are 51,938 years, and $51{,}938\cdot\frac{860}{39{,}491}=1{,}131.06$ du. That is three full circles and 35.27 du. Counted back from the beginning of Xu, over Nü (12 du) and Niu (8 du), this leads to 10.73 du in Dou, within the eleventh du: the place that Zu gives for his own time in passage 3.}
\Nt{28}{eP04}{4: stem-and-branch designations jiazi comes first}{Years and days are counted in a cycle of sixty names, each made of one of ten “stems” and one of twelve “branches.” \emph{Jiazi} is the first name, \emph{yichou} the second, and \emph{guihai} the last. The count of the days has never been interrupted, so that dates can be checked by it.}
\Nt{29}{eP04}{4: in the Jingchu system}{The \emph{Book of Southern Qi} has a clause here that is lost in our text: “In Chengtian’s rules, moreover, the Sun, the Moon, and the Five Planets each have an epoch of their own, and for the nodes and the slow and fast motion offsets are set in as well.” The reproach thus went against the official system too, and not only against the Jingchu system of 237.}
\Nt{30}{eP04}{4: inserted Era Offsets}{The Jingchu system lets only the new moon and the solstice begin together at its epoch. For the Moon’s other motions it has to add a fixed number at the start of every era. Zu wants an epoch at which all of these numbers are zero.}
\Nt{31}{eP04}{4: the radiance of conjoined jade disks}{An image from the \emph{Book of Han} for the moment at which everything begins: the Sun and the Moon lie on each other like two disks of jade, and the five planets are lined up like pearls on a string.}
\Nt{32}{eP05}{5: watching with the inch-calibrated pitch-pipe}{A custom of the court. Twelve pitch-pipes of different lengths were filled with fine ash, and it was believed that the ash of the right pipe would stir when the \emph{qi} of its season rose from the earth. The gnomon stands for the sky, the pipe for the earth.}
\Nt{33}{eP05}{5: unless they are fine-grained they cannot be precise}{Zu defends his large denominators. He Chengtian divides the day into 304 parts for the year and into 752 for the month; Zu divides it into 39,491 and 3,939. With a small denominator the remainder of a year or month can only be hit roughly.}
\Nt{34}{eP05}{5: my view through pipe and crack}{He looks at the sky through a bamboo pipe or a crack in the wall: a set phrase of modesty for a narrow view.}
\Nt{35}{eP05}{5: mallow and bean leaves}{These leaves turn toward the sun, and so they stand for a loyal subject who looks up to his ruler.}
\NtHead{s2}{Passage 6}{The numbers of the new system}
\Nt{36}{eP06}{6: 51,939 years have elapsed}{The list is made for 463, one year after the memorial, when the system was to come into use. The epoch lies in the year 51,477 BCE. Since $51{,}939=865\cdot 60+39$, a count that begins with \emph{jiazi} reaches the fortieth name, \emph{guimao}, which is right for 463. No observation stands behind this date. It is calculated back so that all cycles begin together.}
\Nt{37}{eP06}{6: Epoch Divisor: 592,365}{In 39,491 years there are exactly 14,423,804 days. Divided by 60 this leaves 44, so that the winter solstice falls at midnight again, but on a day with another name. Only after fifteen such eras is the number of days a multiple of 60: $15\cdot 44=660=11\cdot 60$. And $15\cdot 39{,}491=592{,}365$.}
\Nt{38}{eP06}{6: Sexagenary Remainder: 207,044}{The part of the year that is left over after six rounds of the sixty-day cycle, in parts of a day: $5\cdot 39{,}491+9{,}589=207{,}044$, or 5.2428 days. By this much the solstice moves on in the cycle every year.}
\Nt{39}{eP06}{6: Annual Remainder: 9,589}{The year and the month. The year has $365+\frac{9{,}589}{39{,}491}=\frac{14{,}423{,}804}{39{,}491}=365.24281$ days, that is 365 days, 5 hours, 49 minutes, 39 seconds. The month has $\frac{116{,}321}{3{,}939}=29.530592$ days, that is 29 days, 12 hours, 44 minutes, 3 seconds. The two fit each other exactly: 391 years and 4,836 months are both $\frac{14{,}423{,}804}{101}=142{,}809.94$ days. The month is right to within a quarter of a second. The year is 44 seconds longer than the average year of the seasons at that time (365.2423 days). Counted from one winter solstice to the next, as Zu measured it, the year had about 365.2430 days, and his error is a quarter of a minute.}
\Nt{40}{eP06}{6: Extinction-Day Dividend: 3,605,951}{The 24 solar terms were thought of as 15 days each, 360 days together. The 5.2428 days above that are spread over the year: one “extinction day” in every $\frac{3{,}605{,}951}{51{,}761}=69.67$ days. Both numbers are a quarter of the days of an era and of the Sexagenary Remainder: $14{,}423{,}804/4$ and $207{,}044/4$.}
\Nt{41}{eP06}{6: Celestial Circumference: 14,424,664}{The circle of the sky is $\frac{14{,}424{,}664}{39{,}491}=365+\frac{10{,}449}{39{,}491}=365.26459$ du. The fraction is put into the lodge Xu, hence its name. The circle exceeds the year by $10{,}449-9{,}589=860$ parts, and by $\frac{860}{39{,}491}$ du the winter solstice moves back every year: one du in 45.92 years. In our measure this is 77 seconds of arc a year. The true value is 50.}
\Nt{42}{eP06}{6: Motion-Fraction Divisor: 23}{Both manuscripts have 22, but the number must be 23. A du is divided first into “motion fractions” and each of these into 1,717 “sub-fractions,” and $23\cdot 1{,}717=39{,}491$. The fraction of Xu is given in the rules as 6 and 147, and $6\cdot 1{,}717+147=10{,}449$. In the table of the Moon’s motion there is also a day with 22 of these fractions, which would be a full du if there were only 22.}
\Nt{43}{eP06}{6: Anomalistic Circuit: 726,810}{The Moon has two more periods, both with the denominator 26,377. From fastest motion to fastest motion it takes $\frac{726{,}810}{26{,}377}=27.554688$ days, 12 seconds more than the true value. From one crossing of the Sun’s path to the next crossing in the same direction it takes $\frac{717{,}777}{26{,}377}=27.212230$ days, less than one second more than the true value. Eclipses depend on both, and Dai Faxing’s sixth objection is about the difference between them.}
\Nt{44}{eP06}{6: Equation Divisor: 39}{The table of the Moon’s motion adds up how far the Moon is ahead of its average place or behind it. The sums are divided by 39 to give parts of which a du has 39,491. The largest is $\frac{7{,}940{,}952}{39\cdot 39{,}491}=5.16$ du, or 5.1 of our degrees, which is close to the true value at new and full moon. Note also $3{,}939=39\cdot 101$ and $39{,}491=391\cdot 101$.}
\NtHead{s3}{Passages 6.1–6.3}{New moons and the intercalary month}
\Nt{45}{eS01}{6.1}{The rules follow one another like the steps of a program. Every count starts at the High Epoch, where the new moon, the solstice, the Moon’s other cycles, and the planets all stand at zero. In these notes one example runs through all the steps: the astronomical year 463, which begins in December 462.}
\Nt{46}{eS01}{6.1: multiply it by the Rule Months}{In 391 years there are 4,836 months. For the year 463: $51{,}939\cdot 4{,}836=251{,}177{,}004=391\cdot 642{,}396+168$. So 642,396 full months have passed since the epoch, and 168 is left over.}
\Nt{47}{eS01}{6.1: Intercalary Remainder is 247 or more}{With 144 intercalary months in 391 years, every year adds 144 to the Intercalary Remainder. From $391-144=247$ on, the remainder passes 391 in the course of the year, and a thirteenth month falls into it. For 463 it is 168: the year has twelve months.}
\Nt{48}{eS01}{6.1: Each full Day Divisor}{A month has $\frac{116{,}321}{3{,}939}$ days. Here $642{,}396\cdot 116{,}321=3{,}939\cdot 18{,}970{,}333+3{,}429$. The new moon falls 18,970,333 days after the epoch and $\frac{3{,}429}{3{,}939}$ of a day after midnight, a little before nine in the evening.}
\Nt{49}{eS01}{6.1: Count the Greater Remainder off from jiazi}{The days are named in a cycle of sixty. The number 18,970,333 leaves 13, and the thirteenth name after \emph{jiazi} is \emph{dingchou}. In our calendar this is December 7, 462.}
\Nt{50}{eS01}{6.1: 1,849 or more}{A month of the calendar begins with the day of the new moon. The next new moon comes 29 days and 2,090 parts later. If at least $3{,}939-2{,}090=1{,}849$ parts of the first day have passed, it falls on the thirtieth day after, and the month has 30 days and not 29.}
\Nt{51}{eS02}{6.2: 1 sub-fraction}{A quarter of a month is 7 days, 1,507 parts of 3,939, and a quarter of a part. This is why the parts are divided once more, by four. Four such steps lead exactly to the next new moon.}
\Nt{52}{eS02}{6.2: the day of the first quarter}{These are average phases. The Moon runs unevenly, and the true moment can lie up to 14 hours earlier or later. The calendar is made with the average. Only for eclipses does the system calculate the true moment, further below.}
\Nt{53}{eS03}{6.3: Each full Intercalation Base}{In a year the surplus grows by 144 parts of 391, in a twelfth of a year therefore by 12. What is missing to a full month, divided by 12, is the number of months until then. In the year 464 the remainder is 312: $(391-312)/12=6.6$. The intercalary month follows after six months, counted from the eleventh month of the old year, so after the fourth.}
\Nt{54}{eS03}{6.3: it contains no medial qi}{Every second one of the 24 solar terms is a “medial” one and gives its month the number: the month with Winter Solstice is the eleventh. Medial qi are 30.44 days apart, but a month has only 29.53. From time to time a month gets none, and this is the intercalary month. In 461 the division says after the eighth month, the medial qi say after the seventh.}
\NtHead{s4}{Passages 6.4–6.6}{The solar terms}
\Nt{55}{eS04}{6.4: multiply it by the Sexagenary Remainder}{The year has 365.2428 days. Of these, 360 are six full rounds of the names and need not be counted. For 463: $51{,}939\cdot 207{,}044=39{,}491\cdot 272{,}306+22{,}070$. The number 272,306 leaves 26, which is \emph{gengyin}: December 20, 462.}
\Nt{56}{eS04}{6.4: the day of Winter Solstice}{The Lesser Remainder of 22,070 parts gives 1:25 in the afternoon. By today’s calculation the solstice was at 8:50 in the morning. The system is four and a half hours late, in 462 and in all the years around it. At the solstice of 461 it gives 31 \emph{ke} after midnight, just what Zu had found with his shadows (passage 29).}
\Nt{57}{eS04}{6.4: 5 sub-fractions}{A twenty-fourth of the year is 15 days, 8,626 parts of 39,491, and five sixths of a part. All solar terms are made equally long, although the Sun in fact runs faster in winter than in summer.}
\Nt{58}{eS05}{6.5: the days on which Earth takes charge}{The four seasons belong to Wood, Fire, Metal, and Water. The fifth of the Five Phases, Earth, has no season of its own and gets the end of each. The numbers show the idea: each time it is a twentieth of the year, 18.26 days, and four of these are a fifth of the year. Thus all five have equal shares.}
\Nt{59}{eS05}{6.5: 27 in the Greater Remainder}{Start of Spring is 45.66 days after Winter Solstice. Earth takes charge 18.26 days before it, so 27.39 days after the solstice. For the other three seasons a quarter of the year is added each time, 91.31 days.}
\Nt{60}{eS06}{6.6: the extinction days}{The year is thought of as 360 units, fifteen for each solar term. Such a unit is a little longer than a day, $\frac{365.2428}{360}=1.0146$ days. So the units begin later and later in the day, and about every seventy days there is a day in which none begins. This is the extinction day.}
\Nt{61}{eS06}{6.6: by 90 and subtract the product}{If $r$ is the Lesser Remainder of the solstice, the first day without a beginning comes $1+\frac{90\,(39{,}491-r)}{51{,}761}=\frac{3{,}605{,}951-90\,r}{51{,}761}$ days after the midnight before the solstice. This is the rule, in one step. For 463 the result is 31.3: January 20, 463.}
\Nt{62}{eS06}{6.6: a day of total extinction}{When the division leaves no remainder, the day has a name of its own in Chinese, \emph{mie}, which is said of a fire that goes out.}
\NtHead{s5}{Passages 6.7–6.8}{Where the Sun and the Moon stand}
\Nt{63}{eS07}{6.7: Multiply the accumulated days}{The Sun moves one du a day, always. So the days since the epoch are also the du that it has covered. When the full circles are taken out, its distance from the beginning of Xu remains, where it stood at the epoch. For midnight of December 7, 462, it is 316 du and 16,507 parts.}
\Nt{64}{eS07}{6.7: subtract one lodge after another}{The 28 lodges have different widths: Xu 10 du, the next 17, then 16, 9, and so on. The rules do not list them; whoever used them was expected to know them. In the example 308 du take us to the beginning of Ji, and the Sun stands in its ninth du.}
\Nt{65}{eS07}{6.7: on entering Xu subtract the fraction}{The lodges have whole numbers of du, 365 together. The circle has 10,449 parts more, and they are placed at the edge of Xu. Whoever goes on counting du by du has to take them out there. Since the year is 860 parts shorter than the circle, the Sun does not quite reach its old place after a year, and the solstice moves back.}
\Nt{66}{eS07}{6.7: when the motion-fractions reach theirs}{There are 1,717 sub-fractions to a motion-fraction and 23 motion-fractions to a du. The list of constants (passage 6) has 22 instead of 23. All the tables that follow, and the arcs of the planets, only come out right with 23.}
\Nt{67}{eS08}{6.8: by 124; this is the du remainder}{At the new moon the Moon stands at the Sun. At the midnight before, it was still behind. It gains a whole circle in a month, so in each 3,939th of a day $\frac{14{,}424{,}664}{116{,}321}=124+\frac{860}{116{,}321}$ parts of a du. This is where 124 and 860 come from. In the example the 3,429 parts of the day give 10.77 du.}
\Nt{68}{eS08}{6.8: For a long month add 35 du}{The Moon moves 13.369 du a day. In 30 days this makes 401.07 du, a full circle and 35.81 du more; in 29 days, a full circle and 22.44.}
\NtHead{s6}{Passages 6.9–6.11}{The uneven motion of the Moon}
\Nt{69}{eS09}{6.9}{How to read the table: the Moon is fastest on the first day (14.57 du) and slowest on the fourteenth (12.17 du); the average is 13.369. The fourth column adds up the differences. It says how far the Moon is ahead of its average place (expansion) or behind it (contraction) at the beginning of the day, in parts of which a du has $39\cdot 39{,}491$. The largest number, 7,940,952, is 5.16 du or 5.1 degrees. In the sky the greatest deviation at new and full moon is about 5.0 degrees.}
\Nt{70}{eS09}{6.9}{The third column gives the change of these sums in 1/26,377 of a day. The last column is the motion of the Moon less that of the Sun, in parts of which a du has 391. The two divisors, 39 for the place of the Moon and the last column for its time, are explained in the rules after the table.}
\Nt{71}{eS09}{6.9}{All four columns can be calculated from the first. If $v_k$ is the motion of day $k$ in 391sts of a du (17 make a motion-fraction) and $\bar v=5{,}227.2883$ the average, the sum at the end of day $k$ is $3{,}939\,(v_1+\dots+v_k-k\,\bar v)$. All of them come out to the last digit. So the nine wrong or missing numbers of the manuscripts can be restored with certainty.}
\Nt{72}{eS09}{6.9}{In the last line the motion of the day would give a rate of 72. The table has 74, because the period ends after a little more than half of this day, and $\frac{1{,}082{,}379}{14{,}631}=73.98$ brings the sum exactly back to zero.}
\Nt{73}{eS10}{6.10: by the Common Lunar Divisor}{From fastest motion to fastest motion the Moon takes $\frac{726{,}810}{26{,}377}=27.5547$ days. The days since the epoch are turned into 26,377ths and all full periods are thrown out. In the example 5 days and 2,246 parts remain: at midnight of December 7, 462, the Moon has just entered the sixth day of the table.}
\Nt{74}{eS10}{6.10: a day remainder of 11,746}{A long month exceeds the period by $30-27.5547=2.4453$ days, that is 2 days and 11,746 parts.}
\Nt{75}{eS11}{6.11: the Sun [read: the Moon]}{Both manuscripts have “the Sun,” and so has the modern edition that we compared. But the table is that of the Moon, and the system has no such table for the Sun. The calculation, too, fits only the Moon: the accumulated parts, divided by 39 and by 39,491, are the du by which it is ahead or behind.}
\Nt{76}{eS11}{6.11: by the product decrease or increase}{Between two lines of the table one interpolates evenly. In the example 2,246 parts of the sixth day have passed: $7{,}202{,}691+2{,}246\cdot 22=7{,}252{,}103$. Divided by $39\cdot 39{,}491$ this is 4.71 du. By so much the Moon stands ahead of its average place.}
\NtHead{s7}{Passages 6.12–6.15}{The two paths, and when there is an eclipse}
\Nt{77}{eS12}{6.12}{The path of the Moon is tilted against that of the Sun and crosses it in two points, the nodes. The table begins at a node. The Combined Number says how far the Moon has moved away from the Sun’s path: at most 72 twelfths of a du, which is 6 du or 5.9 degrees. The true value lies between 5.0 and 5.3 degrees.}
\Nt{78}{eS12}{6.12}{The numbers lie close to a sine curve. For $72\sin\frac{180^\circ\,t}{13.606}$ after $t=1,2,\dots,7$ days one finds 16.5, 32, 46, 57, 66, 71, 72, and in the table 16, 31, 45, 57, 66, 71, 72.}
\Nt{79}{eS13}{6.13: 358,888½}{Half of the Nodal Circuit, 717,777. The Moon needs $\frac{717{,}777}{26{,}377}=27.2122$ days from one node back to the same node, and from one node to the other 13.6061, that is 13 days and 15,987½ parts.}
\Nt{80}{eS13}{6.13: the yang table}{In the yang half of its course the Moon stands on the outer, southern side of the Sun’s path, in the yin half on the inner side, toward the north pole. The names have no other meaning here.}
\Nt{81}{eS14}{6.14: by 2,029}{The time of the new moon is given in 3,939ths of a day, the tables of the Moon count in 26,377ths. Both numbers can be divided by 13: $\frac{26{,}377}{3{,}939}=\frac{2{,}029}{303}$. What is left is doubled to give 606ths, because the half parts of the yin-yang table can then be written as 303.}
\Nt{82}{eS14}{6.14: Add 14 days}{Half a month is $14\frac{20{,}186}{26{,}377}$ days and $\frac{125}{606}$ of a part.}
\Nt{83}{eS15}{6.15: 1 day, a day remainder of 4,198, and 428 sub-fractions}{This is 1.159 days, half the difference between the month and the time from node to node: $(29.5306-27.2122)/2$. In this time the Moon moves about 15 degrees. The rule thus says: if a new or full moon falls within 1.159 days after the crossing of the two paths, there is an eclipse. “1 day” here means one full day gone.}
\Nt{84}{eS15}{6.15: 12 days, a day remainder of 11,788}{The same distance before the next crossing: $13.606-1.159=12.447$ days.}
\Nt{85}{eS15}{6.15: an eclipse of the Sun}{The Moon stands near the node and can cover the Sun. Whether it does so at a given place depends on where on the Earth one stands. The rule does not go into this.}
\Nt{86}{eS15}{6.15: at full moon}{The four eclipses that Zu brings forward in passage 23 can be calculated with his rules. All four are announced. At each of the four times the Sun stands exactly in the du that he names there: the sixth of Niu, the thirtieth of Jing, the second of Jiao, the twelfth of Di. Zu calls three of the four total; by today’s calculation these three were, and the one of 451 was not.}
\Nt{87}{eS15}{6.15: an eclipse of the Moon}{We tried the rule on the 618 full moons of the years 430 to 479. In these years the Moon was eclipsed 80 times in the full shadow of the Earth. The rule announces every one of them, and 25 more that did not come about.}
\NtHead{s8}{Passages 6.16–6.18}{The moment of the eclipse}
\Nt{88}{eS16}{6.16: Divide by the Difference Divisor}{If the Moon is ahead of its average place, it reaches the Sun earlier. Its lead, divided by what it gains on the Sun in a day, gives the time to be subtracted. The units are chosen so that the result is in 3,939ths of a day. For December 7, 462: $7{,}757{,}264/4{,}981=1{,}557$, and $3{,}429-1{,}557=1{,}872$.}
\Nt{89}{eS16}{6.16: the corrected Lesser Remainder}{In the example it is 1,872 parts: not 8:53 in the evening, as the average would have it, but 11:24 in the morning. By today’s calculation the new moon was at 11:30. For all 309 new moons of the years 450 to 474 the average is off by 7.6 hours as a rule and by up to 14, the corrected time by 3.1 and up to 5. What remains comes from the Sun, which also moves unevenly. Zu did not believe this (passage 30).}
\Nt{90}{eS17}{6.17: Count off from zi}{The day has twelve double-hours. Here \emph{zi} begins at midnight, \emph{chou} at two, and so on. In the example $1{,}872\cdot 12=5\cdot 3{,}939+2{,}769$: five double-hours are over, and we are in \emph{si}, which begins at ten in the morning.}
\Nt{91}{eS17}{6.17: makes strong}{“Strong” is a twelfth more, “weak” a twelfth less. So the twelfths of a double-hour, ten minutes each, have names of their own: strong, weak quarter, quarter, strong quarter, weak half, half, and so on. In the example 2,769 is a half and two twelfths, or weak three-quarters.}
\Nt{92}{eS17}{6.17: [joined to a quarter}{The words in brackets are missing in both manuscripts. The Yuanjia system, which stands earlier in the same chapter of the \emph{Book of Song}, has the same rule in full.}
\Nt{93}{eS18}{6.18: the corrected number by 12}{Three twelfths of a du are a quarter; what goes beyond is called strong or weak, as with the double-hours.}
\Nt{94}{eS18}{6.18: it stands outside}{Outside means south of the Sun’s path, inside means north of it, where the pole is.}
\NtHead{s9}{Passages 6.19–6.20}{Shadows, day and night, and the stars}
\Nt{95}{eS19}{6.19}{The first column of numbers is the noon shadow of a post of 8 \emph{chi}. The table does not hold for Zu’s own city: 13 and 1½ \emph{chi} belong to a latitude of about 34½ degrees, the region of the old capital Luoyang. Jiankang lies at 32. The shadows that Zu measured there in the winter of 461 (passage 29) are a whole \emph{chi} shorter than those of the table for the same days. The \emph{Book of Sui} (chapter 19) saw this already: four systems, made in different capitals, have the same shadows at the solstices, and these go back to an apocryphal book.}
\Nt{96}{eS19}{6.19}{The table is the same before and after the solstices. Start of Winter and Start of Spring both have 9 \emph{chi} 8 \emph{cun}. In passage 29 Zu says where this number comes from: the older Sifen system has 1 \emph{zhang} and 9 \emph{chi} 6 \emph{cun} for the two days, and he takes the middle.}
\Nt{97}{eS19}{6.19}{Day and night are measured with the water clock, 100 \emph{ke} together. The day includes about 2½ \emph{ke} of twilight at either end: between sunrise and sunset there are 41 \emph{ke} at Winter Solstice in that region, and the table has 45.}
\Nt{98}{eS19}{6.19}{The last two columns say how many du to the east of the Sun’s midnight place the star stands that is due south at dusk or at dawn. They follow from the length $d$ of the day in \emph{ke}: at dusk $\frac{365.26\,d-(100-d)}{200}+1$ du, at dawn the circle less this, plus 1. The first term is half the daily turning of the sky, the rest is what the Sun itself has moved since midnight. All 48 figures come out in this way, so that the slips can be corrected.}
\Nt{99}{eS20}{6.20: the du of the culminating star}{An example: at midnight of the Winter Solstice of 462 the Sun stands at 10.4 du of Dou. Adding 82 du 21 fractions leads across Xu to the fifth du of Wall: this part of the sky is due south at dusk.}
\NtHead{s10}{Passages 6.21–6.24}{The five planets: the rules}
\Nt{100}{eS21}{6.21: Jupiter Rate}{The rates are the times from one conjunction with the Sun to the next, in 39,491sts of a day. Jupiter 398.903 days (today 398.884), Mars 780.031 (779.936), Saturn 378.070 (378.092), Venus 583.931 (583.921), Mercury 115.880 (115.877). The errors are 27 minutes, 2 hours 16 minutes, 32 minutes, 14 minutes, and 3 minutes.}
\Nt{101}{eS22}{6.22: Subtract what is left from the Rate}{At the epoch all planets stood at the Sun. What is left of the days after all full periods is the time since the last conjunction, and the rest of the period is the time until the next. For Jupiter in the year 463 this is 301 days after December 7, 462, so October 4, 463. By today’s calculation the conjunction was on September 30.}
\Nt{102}{eS22}{6.22: the day of the planet’s conjunction}{For Venus and Mercury the conjunction behind the Sun is meant. All motion is reckoned evenly from one conjunction to the next. We compared all conjunctions of the years 440 to 485. On average Venus and Saturn are right to within a day, Jupiter is 4 days late, Mars 6 days late, and Mercury 4 to 5 days early. A single conjunction can be off by 4 days for Venus, 13 for Mercury, and 26 for Mars.}
\Nt{103}{eS22}{6.22: Add the days into the year}{At its conjunction the planet stands where the Sun stands, and the Sun moves one du a day. So days can be added to du.}
\Nt{104}{eS23}{6.23: the days of invisibility}{Near the Sun a planet cannot be seen. How long this lasts stands at the beginning of the passage on each planet.}
\Nt{105}{eS24}{6.24: when they reach their divisor}{Each planet moves by a whole number of 23rds of a du a day. This is the first divisor of the du, 23.}
\Nt{106}{eS24}{6.24: [no] du [are written]}{Both manuscripts have a character that means “to complete.” The Yuanjia system, earlier in the same chapter, has the similar one for “to write,” and this gives the sense: as long as the planet is not seen, its daily place is not listed.}
\NtHead{s11}{Passages 6.25–6.29}{The five planets one by one}
\Nt{107}{eS25}{6.25: it moves 19 du 11 fractions}{$112\cdot\frac{4}{23}=19\frac{11}{23}$. With a divisor of 22 it would be 20 du 8. This is one more proof that the 22 in the list of constants is a slip.}
\Nt{108}{eS25}{6.25: are as at first}{Until the next conjunction the planet is again invisible for 16 days and 17,832 parts. The stages add up exactly: $16+112+28+86+28+112+16=398$ days, with $2\cdot 17{,}832=35{,}664$ parts. All five planets come out like this, in the days and in the du.}
\Nt{109}{eS25}{6.25: it moves 33 du}{In 398.9 days the Sun covers as many du, a full circle and 33.6 du more, and has caught up with Jupiter. It follows that Jupiter needs 11.86 years for its circle through the stars, and that in a little over seven circles it gains one whole station. Zu speaks of this in passage 36.}
\Nt{110}{eS26}{6.26: Mars}{Of all five planets Mars gave the system the most trouble. Its orbit is far from round, so that the time from one conjunction to the next varies by weeks. The rule makes it always the same.}
\Nt{111}{eS26}{6.26: a day remainder of 608}{The manuscripts have \SA{入}, “enter,” where \SA{八}, “eight,” is meant. Twice 608 is 1,216, the remainder of the full period.}
\Nt{112}{eS27}{6.27: One full period}{In 378 days the Sun makes a circle and 12.8 du. From this follow 29.5 years for Saturn’s circle through the stars.}
\Nt{113}{eS28}{6.28: Slow [read: retrograde]}{After standing still, Venus goes back; the text itself says so in the next words. The number of days is lost: $9\cdot\frac{16}{23}=6\frac{6}{23}$, and nine days are also needed to complete the 291 days to the next conjunction.}
\Nt{114}{eS28}{6.28: and is in conjunction with the Sun}{This time Venus passes between the Earth and the Sun. It is exactly the middle of the period.}
\Nt{115}{eS28}{6.28: the planet moves as much}{Venus and Mercury never leave the neighborhood of the Sun. In a full period they therefore cover as many du as the Sun, and the Sun moves one du a day.}
\Nt{116}{eS28}{6.28: 26,313 [read: 26,312. One]}{The end of the number is \SA{二}, “two,” and the next sentence begins with \SA{一}, “one.” Written one under the other they became \SA{三}, “three,” in both manuscripts. The calculation is $36{,}761-10{,}449=26{,}312$.}
\Nt{117}{eS29}{6.29: Slow [read: retrograde]}{As with Venus: after the standstill the planet goes back 22 fractions, and the next words say so.}
\Nt{118}{eS29}{6.29: One full period}{In 115.88 days Mercury passes once behind the Sun and once in front of it. The period of the system is three minutes too long.}
\NtHead{s12}{Passage 7}{Where all counts begin}
\Nt{119}{eP07}{7}{Between the list of constants and this sentence stand the rules and tables of the system, passages 6.1 to 6.29. This is its last sentence: at the epoch every count stands at zero.}
\Nt{120}{eP07}{7: the Astronomical First Month}{The month with the winter solstice, which is the eleventh month of the civil year. Astronomers begin their year with it.}
\Nt{121}{eP07}{7: the yin-yang cycle}{The time in which the Moon returns to the same crossing of the Sun’s path. In Chinese it is called “yin and yang,” after the two sides of the path. The slow-and-fast cycle runs from fastest motion to fastest motion. See the note on 726,810 in passage 6.}
\NtHead{s13}{Passages 8–9}{Dai Faxing objects: the solstice does not move}
\Nt{122}{eP08}{8: Emperor Xiaowu}{He ruled from 453 to 464. The \emph{Book of Southern Qi} tells the outcome differently (passage 43).}
\Nt{123}{eP08}{8: Dai Faxing}{Dai Faxing (414–465) came from a humble family and rose to be the emperor’s confidential secretary. His military title was a sinecure; his real power was at court (passage 39).}
\Nt{124}{eP08}{8: the Three Luminaries}{The Sun, the Moon, and the stars.}
\Nt{125}{eP08}{8: reset shadow-templates and lunar lodges}{The template is the graduated ruler on which the shadow of the gnomon is read. Dai’s demand is fair: whoever changes the system must know the shadows and the places of the stars. Zu will hold him to it in passage 30.}
\Nt{126}{eP09}{9: the lodges never alter their seats}{This is Dai’s basic assumption: the solstice belongs to one place among the stars, forever. By today’s knowledge he is wrong. In the 377 years before this debate alone, the place had moved by about six du.}
\Nt{127}{eP09}{9: winter solstice lay at Jianxing}{Jianxing is a group of six stars in our Sagittarius, north of the lodge Dou. If its stars are identified as is usual today, they stood between 4 and 11 du of Dou at that time. At 22 du of Dou, the place that Dai defends, there is nothing of Jianxing. Zu makes use of this in passage 23.}
\Nt{128}{eP09}{9: What the Yuanhe reform employed}{The reform of 85, in the Yuanhe era, brought in the Sifen system. It put the solstice at 21¼ du of Dou, in round numbers 22. The true place in that year was 18.7 by today’s calculation.}
\Nt{129}{eP09}{9: always stands at Weiyang}{If the solstice has always been at 22 du of Dou, then Mao is not due south at dusk on that day, but 35 to 46 du to the east of south. This seems to be why Dai says that the \emph{Book of Documents} never meant due south, but a direction called Weiyang, to the east of it. Zu replies in passage 21.}
\Nt{130}{eP09}{9: Xi and He}{The astronomers of Yao in the \emph{Book of Documents}.}
\Nt{131}{eP09}{9: adds degree-fractions out of nothing}{Zu makes the circle of the sky a little larger than the year has days (365.26459 against 365.24281). For Dai this is a fraction that was invented. It is the point on which the first objection turns: the surplus is the shift of the solstice.}
\Nt{132}{eP09}{9: nearly half a station}{A station is a twelfth of the circle, 30.4 du. From Dai’s 22 du of Dou to Zu’s 11 are 11 du, a good third of a station.}
\Nt{133}{eP09}{9: 1 du in 45 years and 9 months}{The division is $39{,}491/860=45\frac{791}{860}=45.92$ years. Dai, it seems, read the nine tenths of a year as nine months. They are $12\cdot\frac{791}{860}=11.04$ months. Zu points this out in passage 23.}
\Nt{134}{eP09}{9: the Fire Star streams downward}{A line from the \emph{Book of Odes}. The Fire Star is Antares, in the lodge Xin, and not the planet Mars. In the seventh month it sinks in the west after dusk.}
\Nt{135}{eP09}{9: When Ding was culminating}{Another ode, on the building of a palace at Chuqiu by Duke Wen of Wei, about 659 BCE. Ding is another name of the lodge Encampment. When it stood due south at dusk, it was time to build.}
\Nt{136}{eP09}{9: 1 chi 5 cun long}{The noon shadow of the summer solstice, the shortest of the year. Dai argues: if everything has shifted by Yao’s 50 du, one has to go back about 50 days, and the seventh month of the ode falls at midsummer. Three solar terms, 45.7 days, before the Start of Autumn is indeed the summer solstice.}
\Nt{137}{eP09}{9: would have measured 53 ke}{The day has 100 \emph{ke}. In the table of Zu’s system daylight has 52.9 ke at the term Cold Dew, early in the ninth month, three solar terms before Lesser Snow. So Dai again goes back by about 50 days. The mistake is that he takes the 50 du of Yao’s time for the time of the odes, which is much later. Zu shows this in passage 25.}
\Nt{138}{eP09}{9: I, Qiu, have heard}{Confucius, whose personal name was Qiu. The \emph{Zuo Commentary} tells under the year 483 BCE that the Fire Star could still be seen in the twelfth month, and that Confucius explained it by an error in the calendar: an intercalary month had been left out.}
\Nt{139}{eP09}{9: Open and Close}{Twelve signs for lucky and unlucky days that go with the twelve months. Establish and Remove are the first two of the row, Open and Close the last two. A shift by two places is a shift of the seasons by two months, about the 50 du of Yao.}
\Nt{140}{eP09}{9: station Shouxing}{Dai ties the names of the twelve stations to the seasons. Then the names would slide over the stars as the solstice moves, and a lodge that belongs to the Dark Warrior of the north would leave it. Zu ties the names to the stars (passage 27), and nothing slides.}
\NtHead{s14}{Passages 10–11}{Dai Faxing objects: the months, and the north}
\Nt{141}{eP10}{10: the Sun has slowness and swiftness}{Here Dai is right about the fact. The Sun does not move evenly. In 461 the time from the winter solstice to the spring equinox was 89.8 days, and the following seasons had 93.8, 92.8, and 88.9 days. But it does not follow that the rule of 19 years is right on average. In passage 9 Dai had said himself that the Sun has a constant measure.}
\Nt{142}{eP10}{10: the Dipper has wider and narrower spans}{The meaning is not certain. Perhaps: since the Sun runs unevenly, the arcs through which the handle of the Northern Dipper turns from month to month are also unequal.}
\Nt{143}{eP10}{10: in 139 years and 2 months}{Dai’s calculation is right. The Sifen year of 365¼ days is longer than Zu’s by $\frac14-\frac{9{,}589}{39{,}491}=\frac{1{,}135}{157{,}964}$ of a day, which makes one day in 139 years and 2.1 months. But the fault lies with the standard that he uses. The Sifen year is longer than the true one by a day in 130 years.}
\Nt{144}{eP10}{10: in 7,429 years it loses 1 intercalary month}{Again right: $\frac{7}{19}-\frac{144}{391}=\frac{2{,}737-2{,}736}{19\cdot 391}=\frac{1}{7{,}429}$. Dai counts it as a loss. In truth the old rule has one month too many in roughly 7,000 years, and Zu’s number is the better one.}
\Nt{145}{eP10}{10: by the seasons undertakings are carried out}{From the \emph{Zuo Commentary}, on the use of the intercalary month: it sets the seasons right, the seasons guide the work, and the work feeds the people.}
\Nt{146}{eP11}{11: calls Xu the north-center}{Dai sees a contradiction. In his view a place in the sky is north because the Sun stands there at the winter solstice. If the solstice moves, north moves with it, and Xu cannot be north for all time. Zu’s answer in passage 27 is that north, east, south, and west belong to the stars themselves.}
\Nt{147}{eP11}{11: abandoning the body to blame the shadow}{A shadow only follows its body. To blame the shadow is to argue about the consequence and to forget the cause.}
\Nt{148}{eP11}{11: directions are distinguished by the Dipper}{In the course of the year the handle of the Northern Dipper, seen at dusk, turns once around the horizon. Old texts name the months after the direction in which it points.}
\Nt{149}{eP11}{11: the Palace of the Yellow Bell}{The Yellow Bell is the lowest of the twelve pitches. It goes with due north and with the month of the winter solstice.}
\Nt{150}{eP11}{11: the seat of Xuanxiao}{The station of due north. Its middle is the lodge Xu.}
\Nt{151}{eP11}{11: Zhaoyao shifted its cord-line}{Zhaoyao is a star beyond the end of the Dipper’s handle, in our Boötes. Its line to the horizon was used to read the direction of the handle.}
\Nt{152}{eP11}{11: brought into alignment by Xuanji and Yuheng}{Two words from the \emph{Book of Documents}, where the ruler uses them to bring the Seven Regulators, that is the Sun, the Moon, and the five planets, into order. Dai takes them for stars of the Dipper. Zu takes them for an instrument (passage 32).}
\Nt{153}{eP11}{11: indexed by Sheti}{Two small groups of stars on either side of Arcturus, near the line of the Dipper’s handle, which were used to tell the months.}
\NtHead{s15}{Passages 12–14}{Dai Faxing objects: the epoch and the Moon}
\Nt{154}{eP12}{12: makes the High Epoch year fall in jiazi}{Dai has a point. Nobody could observe anything fifty thousand years back, and that an epoch bears the first name of the cycle says nothing about its truth. What can be tested is how well the system agrees with dated observations. On this ground Zu answers him in passage 34.}
\Nt{155}{eP12}{12: xinmao epoch}{Dai lists four systems with the names of their epoch years: two that were ascribed to rulers of the earliest times, the Jingchu system of 237, and the Yuanjia system then in force. None of the four begins with \emph{jiazi}.}
\Nt{156}{eP12}{12: no misplaced shadow}{Probably the shadow on the Sun: no solar eclipse fell on a wrong day.}
\Nt{157}{eP12}{12: were these not true followers of heaven}{A play on words. “To follow heaven” is \emph{chengtian}, the personal name of He Chengtian, whose system was in force.}
\Nt{158}{eP12}{12: contrive a forced fit}{A good calendar, an earlier scholar had said, fits itself to heaven and does not make heaven fit. Dai turns this saying of Du Yu against Zu.}
\Nt{159}{eP13}{13: slow-and-fast lunar motion}{The Moon’s daily motion changes. In the table of Zu’s system it lies between 12.2 and 14.6 du, with 13.4 as the average. Such tables had been made since Liu Hong. Dai does not deny the changes, but he holds that their exact measure is beyond human knowledge.}
\Nt{160}{eP13}{13: Jia Kui glimpsed their variation}{Jia Kui (30–101) wrote in 92 that the place where the Moon is fastest goes around the sky in nine years. By Zu’s constants it takes 8.85 years.}
\Nt{161}{eP13}{13: Liu Hong roughly set down a procedure}{Liu Hong worked in the last decades of the second century. His Qianxiang system has the first numerical table of the Moon’s unequal motion in China.}
\Nt{162}{eP13}{13: leaped across seven stations}{Jupiter moves by about one of the twelve stations a year. Dai cites an old report that it was once seen seven stations away from its place, and concludes that planets cannot be calculated over long times. Zu answers in passage 36, and hints that the report comes from one of the old star manuals.}
\Nt{163}{eP13}{13: separate proximate sub-epochs for each planet}{In the Yuanjia system every planet is counted from a recent year of its own. This saves large numbers. It also gives up the idea that everything began at one moment, which is the idea that Zu wants to restore.}
\Nt{164}{eP14}{14: separating into nine tracks}{The path of the Moon is tilted against that of the Sun, and it slowly turns. In older schemes its changing positions were drawn as nine tracks. The eight tracks of the Sun come from apocryphal books.}
\Nt{165}{eP14}{14: their numbers of days ought to be identical}{This is the error of the sixth objection. The Moon returns to its fastest motion after 27.555 days and to the same crossing of the Sun’s path after 27.212 days. The two periods have different causes, and nothing makes them equal. Zu’s values are right to 12 seconds and to one second.}
\Nt{166}{eP14}{14: Anomalistic Circuit and Nodal Circuit}{In both manuscripts the first word is a slip, here and in passage 37: \SA{通同}, “common sameness,” for \SA{通周}. The two words look alike.}
\Nt{167}{eP14}{14: differ by 9,040}{The difference is $726{,}810-717{,}777=9{,}033$. Since Zu says in passage 38 that both of Dai’s numbers are wrong, this is Dai’s own slip and not that of a copyist.}
\Nt{168}{eP14}{14: makes 79 circuits and a remainder}{The shorter period gains a full lap on the longer one after $\frac{726{,}810}{9{,}033}=80.46$ of its circuits; the longer one has then made 79.46. Both take 2,189.5 days. The yin-yang cycle is the shorter one, and so it makes 80 circuits and a remainder. Dai has exchanged the two.}
\NtHead{s16}{Passage 15}{Zu Chongzhi answers: the six points}
\Nt{169}{eP15}{15: the old error about the sphere}{An old rule makes the volume of a sphere $\frac{9}{16}d^3$, where $d$ is the diameter. The true value is $\frac{\pi}{6}d^3$, and $\frac{\pi}{6}=0.5236$, so that the rule gives 7 percent too much. Zu and his son Zu Gengzhi later found the correct volume. Zhang Heng (78–139) was an astronomer of the Later Han.}
\Nt{170}{eP15}{15: Han-era standard bronze hu inscription}{The \emph{hu} is a measure for grain. Liu Xin designed the standard vessel of the year 9, and the inscription gives its dimensions. They presuppose about 3.1547 for the ratio of circumference to diameter. Zu’s own result, between 3.1415926 and 3.1415927, stands in passage 41.}
\Nt{171}{eP15}{15: constants for quarter and full moons in Qianxiang}{The Qianxiang system is that of Liu Hong, about 206; the Jingchu system is that of Yang Wei, 237. Zu does not say which calculations he means.}
\Nt{172}{eP15}{15: Kan Ze, Wang Fan, and Liu Hui}{Zheng Xuan (127–200) commented on the Classics, Kan Ze (died 243) on the Qianxiang system. Wang Fan (228–266) was an astronomer. Liu Hui wrote a commentary on the mathematical classic \emph{Nine Chapters} in 263; this is one of the earliest places where he is mentioned.}
\Nt{173}{eP15}{15: I compiled corrections to their numerous errors}{The work is lost. Zu’s biography (passage 46) says that he wrote a commentary on the \emph{Nine Chapters} and a mathematical book in several dozen chapters.}
\Nt{174}{eP15}{15: its two solstices run ahead of heaven}{That is, He Chengtian’s calendar has the solstice before it occurs in the sky. “Behind heaven” is the opposite: the calendar has it too late.}
\Nt{175}{eP15}{15: citing three items}{The star Mao from the \emph{Book of Documents} (passage 20) and the two odes (passage 24).}
\Nt{176}{eP15}{15: rules that do not exist in my system}{Zu lets the solstice move, but not the names of the stars and directions. Dai’s third objection attacks something that he never said.}
\NtHead{s17}{Passages 16–19}{First answer: how old are the ancient calendars?}
\Nt{177}{eP16}{16: opinion says}{From here on Zu quotes Dai’s objections piece by piece and answers each. Where the notes on the quoted sentences are missing, they stand with the same sentences in passages 9 to 14.}
\Nt{178}{eP17}{17: chart-and-weft apocrypha}{The Classics are the “warp” of a fabric; books that claimed to give their secret meaning called themselves the “weft.” They flourished under the Han and were full of prophecies. Two of them are named below: \emph{Chiseling Open of Qian} and \emph{Sequence of Mandated Calendars}.}
\Nt{179}{eP17}{17: Huan Tan recognized their fabrication}{Huan Tan (born about 43 BCE, died in 28) warned the emperor in writing against a government that relied on prophetic books, and risked his life by it.}
\Nt{180}{eP17}{17: Du Yu doubted their authenticity}{Du Yu (222–285) compared the old calendars with the dates of the eclipses in the \emph{Spring and Autumn Annals} and found that they did not agree.}
\Nt{181}{eP17}{17: That is the first ground}{The “ancient calendars” are six systems under the names of the Yellow Emperor, Zhuanxu, the Xia, Yin, and Zhou dynasties, and the state of Lu. Dai relies on their age. Zu shows from their texts and numbers that they are not old.}
\Nt{182}{eP17}{17: travel westward}{The Sun, the Moon, and the planets move eastward among the stars. That they rise and set in the west is only the daily turning of the sky.}
\Nt{183}{eP17}{17: used a Day Divisor of 940}{The month of the quarter-day systems has $29\frac{499}{940}$ days, since $19\cdot 365\frac14$ days divided by 235 months gives this fraction. 81 belongs to another month, $29\frac{43}{81}$ days, that of the Taichu system of 104 BCE. The book that ascribes 81 to the Yin has thus carried a number of the Han back into a much earlier age. For Zu it is enough that the two do not agree.}
\Nt{184}{eP17}{17: tested by the Zhou Calendar}{The \emph{Annals}, which cover the years 722 to 481 BCE, name the day of an eclipse and say that it was the new moon. A calendar that was then in use has to put new moon on the same day. One of the two misses 25 of 26 times, the other 13 times. What went under these names later was therefore not what was used then.}
\Nt{185}{eP17}{17: every three hundred years it falls off}{The month of the quarter-day systems, $29\frac{499}{940}=29.530851$ days, is 23 seconds longer than the true one. This adds up to a day in 308 years.}
\Nt{186}{eP17}{17: more than 2 full days behind heaven}{This is a method of dating. An error that grows by a day in 308 years and now amounts to a little over two days began somewhat more than six hundred years ago, that is about 200 BCE. At that time the systems were right, and at that time they were made. For the centuries before, their new moons come too early, and this is what the eclipses of the \emph{Annals} show.}
\Nt{187}{eP17}{17: those positions adjoin one another}{Zu’s explanation of the name Jianxing: whoever estimates without instruments can easily put the Sun at this group of stars when it stands some way farther east, near the end of Dou.}
\Nt{188}{eP19}{19: The yimao calendar was actually used}{The calendar of Zhuanxu, whose epoch year is named \emph{yimao}. The Qin used it, and the Han took it over at first. It is the source for the solstice at 6 du of Niu in passage 3.}
\Nt{189}{eP19}{19: stand right in opposition to their predicted positions}{The sentence is short in Chinese and the text is damaged just after it. This is the likely sense.}
\Nt{190}{eP19}{19: the unequal shadows at the two equinoxes}{At the two equinoxes the noon shadows must be equal. If a calendar has its solstice two days late, its equinoxes are late too. In spring the shadow has then already grown shorter, in autumn longer. The tables showed this difference, and nobody asked why.}
\NtHead{s18}{Passages 20–21}{First answer: the star of midwinter}
\Nt{191}{eP21}{21: the ruler facing due south}{The ruler sits with his back to the north and looks south. “Culminating” therefore means to stand due south, where every star is highest.}
\Nt{192}{eP21}{21: mid-sky culmination is the natural benchmark}{A star changes its height slowly near the meridian, and the meridian itself can be laid down exactly with a post and its shadows. A direction 30 degrees off cannot be observed as well. Zu argues here as a practical astronomer.}
\Nt{193}{eP21}{21: the south-southeastern si sector}{The horizon and the sky are divided into twelve sectors named with the twelve branches. \emph{Wu} is due south and \emph{si} the next one to the east, 30 degrees from it.}
\Nt{194}{eP21}{21: covers all seven lodges}{Mao is the fourth of the seven western lodges: Kui, Lou, Wei, Mao, Bi, Zui, Shen. When Mao stands to the southeast, Kui and Lou have passed the south and Zui and Shen are low in the east. So the word “star Mao” cannot stand for all seven at once, neither as “visible” nor as “hidden.”}
\Nt{195}{eP21}{21: what is omitted here}{One character is missing in all copies. It was probably “hidden”: neither “visible” nor “hidden” can then serve as the expression.}
\Nt{196}{eP21}{21: Zengquan in the morning sky}{Two of the stopping places of the Sun on its daily way in the \emph{Huainanzi}, an old book on heaven and earth. If a star may be observed anywhere in the sky, one can read any season from it.}
\NtHead{s19}{Passages 22–23}{First answer: four eclipses of the Moon}
\Nt{197}{eP23}{23: in that very asterism}{The stars of Jianxing, as they are identified today, stood at 4 to 11 du of Dou, and Zu’s solstice is at 10.7. The solstice of the year 85, which Dai defends, lay at 18.9 du by Zu’s rate and at 18.7 by today’s calculation, outside the group. Dai’s witness Jianxing thus speaks for Zu.}
\Nt{198}{eP23}{23: the remainder of the number of years}{One du in $45\frac{791}{860}$ years, and $12\cdot\frac{791}{860}=11.04$ months. Zu is right.}
\Nt{199}{eP23}{23: necessarily lies at exact opposition to the Sun}{The Moon is eclipsed when it enters the shadow of the Earth, and the shadow points away from the Sun. Half the circle is 182.63 du. Adding this to the Moon’s place among the stars gives the Sun’s place, which cannot be seen directly.}
\Nt{200}{eP23}{23: at 4 du of Gui}{The night of January 8, 437; the twelfth month of the thirteenth year of Yuanjia (436) runs into 437. The eclipse was total, with its middle at about twenty to eight in the evening at the capital. Both manuscripts have \SA{中夜}, “midnight.” But the report of the court astronomers on the same eclipse stands in the chapter before this one (\emph{Book of Song}, chapter 12): it was total “at the third call of the first watch,” with the Moon at 4 du of Gui. The first of the five watches of the night is \SA{甲夜}, and so the editors of the modern punctuated text correct here.}
\Nt{201}{eP23}{23: at 26 du of Dou}{The night of July 3 to 4, 437. By today’s calculation the eclipse was total and its middle fell at about two in the morning. The fourth watch is the time from one to three.}
\Nt{202}{eP23}{23: opinion the Sun stood at 2 du of Liu}{Zu lets the Sun start at the winter solstice from 22 du of Dou, as Dai wants, and move one du a day. For the four dates this gives 7.6 du of Nü, 2.6 of Liu, 12.2 of Jiao, and 2.1 of Xin, exactly his figures without the fractions.}
\Nt{203}{eP23}{23: at 11 du of Kui}{The night of September 26 to 27, 451. By today’s calculation the middle fell at about half past two, and four fifths of the Moon’s diameter were in the shadow. The text rightly says only “eclipsed” here; in the other three cases it says “totally eclipsed.”}
\Nt{204}{eP23}{23: at the end of Lodge Wei}{The night of October 27, 459. By today’s calculation the eclipse was total, with its middle at about twenty past ten. The second watch is the time from nine to eleven. This Wei (\SA{胃}) is a western lodge and not the northern one of the same sound (\SA{危}).}
\Nt{205}{eP23}{23: agree with my rules without a hairbreadth}{This is right to the du. By the rules of his system (passages 6.7 and 6.8) the Sun stood in the sixth du of Niu, the thirtieth of Jing, the second of Jiao, and the twelfth of Di at these four times, exactly where the Moon showed it to be.}
\Nt{206}{eP23}{23: misses at a stroke by 10 du}{This is right. Dai’s places lie 9 to 10½ du east of the points opposite the Moon. Today’s calculation puts the Sun at 1.4 du of Nü, 31.1 of Jing, 2.6 of Jiao, and 11.1 of Di. Zu’s places are ½ to 3½ du off, Dai’s 5½ to 11. On the question of the first objection, these four eclipses decide for Zu.}
\NtHead{s20}{Passages 24–25}{First answer: stars in the Book of Odes}
\Nt{207}{eP25}{25: not an expression for the very first instant}{Dai took “streaming” for the moment when the star passes the south at dusk. Zu takes it for its long descent to the west afterward.}
\Nt{208}{eP25}{25: would fall before Major Heat}{Recalculated with the solstice at 22 du of Dou and the table of dusk in Zu’s system: the Fire Star then stands due south at dusk 8 to 12 days after the summer solstice. Major Heat comes 30 days after the solstice, and the seventh month begins only 46 days after it. Dai’s reading fails on his own premise.}
\Nt{209}{eP25}{25: the Lesser Annuary of Xia}{An old farmers’ calendar, handed down under the name of the Xia dynasty. The summer solstice lies in the fifth month. If the star was due south at dusk in that month, it had long been in the west by the seventh.}
\Nt{210}{eP25}{25: so as to square the four directions}{The lodges Encampment and Wall together form a large square, called today the Square of Pegasus. When it stands due south at dusk, the old commentary says, its form squares the four directions.}
\Nt{211}{eP25}{25: around 8 du of Encampment}{Encampment is 16 du wide, from its first star to the first star of Wall. The middle of the square is therefore 8 du from its edge.}
\Nt{212}{eP25}{25: the first year [of Duke Wen}{The Chinese has only “the first year.” Duke Wen of Wei, who had the palace built, began to rule about 659 BCE.}
\Nt{213}{eP25}{25: four days after Start of Winter}{This can be recalculated. From 659 BCE to 461 the solstice moves by 24.4 du, from 1.1 du of Nü back to 10.7 du of Dou. Four days after the Start of Winter the Sun then stands at 4.5 du of the lodge Ji, and dusk falls when the point 88.3 du east of it is due south. That point is 8.5 du of Encampment. Zu’s statement is right.}
\Nt{214}{eP25}{25: applying a 50-du shift}{Between Yao and Zu lie 50 du, between the building of the palace and Zu only 24. This is Dai’s mistake.}
\Nt{215}{eP25}{25: backed by no explicit classical text}{Here Zu is not quite fair. Zheng Xuan’s annotation, which he has just cited, says that Ding stands due south at dusk “at the time of Lesser Snow.” It was true for Zheng Xuan’s own days: with the solstice at 22 du of Dou this happens four days after Lesser Snow. In 659 BCE it happened sixteen days earlier in the year.}
\NtHead{s21}{Passages 26–27}{First answer: what north and south mean in the sky}
\Nt{216}{eP27}{27: the feathered Bird of the south}{The sky has four figures of seven lodges each: the Azure Dragon in the east, the Vermilion Bird in the south, the White Tiger in the west, and the Dark Warrior, an armored creature, in the north. The phases of wood, fire, metal, and water go with them.}
\Nt{217}{eP27}{27: names and designations are by no means defined}{The heart of the answer to objections one and three. Our zodiac knows both views. The signs of the zodiac are tied to the seasons and slide over the stars; the constellations of the same names stay where they are. Dai thinks in signs, Zu in constellations.}
\Nt{218}{eP27}{27: ought to lie in Xuanxiao}{Xuanxiao is the northern station, around the lodge Xu. In Zu’s time the winter Sun stood in Dou, 35 du to the west of the beginning of Xu. Whoever defines north by the winter Sun would have to call Dou north.}
\Nt{219}{eP27}{27: the western quarter of righteousness}{Spring belongs to the east and to benevolence, autumn to the west and to righteousness. If directions followed the Sun, spring would wander into the west in the course of ages.}
\Nt{220}{eP27}{27: Xia ritual did not carry over unchanged}{Every dynasty had its own rites and its own court dance. So every age may name the stars that mark its seasons, and the \emph{Book of Documents} is no law for later times.}
\Nt{221}{eP27}{27: solar qi is their root}{A month is called “the month established in \emph{zi}” because the winter solstice falls in it, and not because the Dipper points north at dusk. Where the Dipper points depends on the stars, and so it changes over the centuries.}
\Nt{222}{eP27}{27: already shifted by half a station}{In 104 BCE the solstice was put at the beginning of Niu, now it was at 11 du of Dou. The difference is 15 du, and half a station is 15.2.}
\Nt{223}{eP27}{27: lay within the bounds of Lodge Yi}{In an older table the station Shouxing begins at 12 du of Zhen. In the Yuanjia system it begins in Yi, the lodge to the west of Zhen. Zu’s point seems to be that even the official system no longer has the old boundaries, so that Dai’s complaint falls on it as well.}
\Nt{224}{eP27}{27: the Yuanhe benchmark of four centuries ago}{Dai had closed with “slandering heaven and turning against the Classics.” Zu returns the two reproaches: Dai twists the \emph{Book of Documents}, and he takes the Sun’s place from the year 85.}
\NtHead{s22}{Passages 28–30}{Second answer: the length of the year}
\Nt{225}{eP28}{28: the foundation of the living people}{In passage 10 our text has “the great foundation of the living people,” with another word for “people.” The word there was put in under the Tang dynasty, when the usual one was avoided because it was part of an emperor’s name. Here the old word has remained.}
\Nt{226}{eP29}{29: their noon shadows ought to be equal}{The solar terms Start of Winter and Start of Spring lie 45.7 days before and after the winter solstice. The height of the noon Sun is the same at equal distances from the solstice. If the two shadows differ, the middle of the interval is not the solstice. This is the idea of the whole passage.}
\Nt{227}{eP29}{29: slightly under 9 and \Fr{1}{2} fen}{Ten \emph{fen} are one \emph{cun}, ten \emph{cun} one \emph{chi}, ten \emph{chi} one \emph{zhang}. “Slightly under” means a twelfth less: $9\frac{5}{12}$ \emph{fen} a day.}
\Nt{228}{eP29}{29: shifted earlier by 2 days and 12 ke}{The shadows of 100 and 96 \emph{cun} must both become 98. That is a change of 20 \emph{fen} on each side, at $9\frac{5}{12}$ \emph{fen} a day: $20/9\frac{5}{12}=2.12$ days, or 2 days and 12 \emph{ke}. A \emph{ke} is a hundredth of a day, 14.4 minutes.}
\Nt{229}{eP29}{29: the reigning calendar placed winter solstice on dingchou}{The year 174. The solstice with which the astronomers open this year fell in December 173. That can be checked by the names of the days: at noon of a \emph{dingchou} day the Sifen system has a solstice in 173 and not in 174.}
\Nt{230}{eP29}{29: fell on yihai at 38 ke after midnight}{Noon of \emph{dingchou}, the fourteenth day of the cycle, is 13.50 days after its beginning; $13.50-2.12=11.38$, that is 38 \emph{ke} into the twelfth day, \emph{yihai}. This was December 22, 173. By today’s calculation the solstice fell on this very day, but about six hours earlier. Most of the difference comes from the method: the Sun does not move evenly, and so the middle between two equal shadows 45 days before and after is some 19 \emph{ke} too late.}
\Nt{231}{eP29}{29: my bronze gnomon was rigid}{The post was 8 \emph{chi} high, nearly two meters. A wooden post warps in sun and rain; an error of one \emph{fen}, about 2½ millimeters, already shifts the solstice by some 7 \emph{ke}.}
\Nt{232}{eP29}{29: the noon shadow measured 1 zhang 7 cun}{The three shadows are 10.775, 10.8175, and about 10.751 \emph{chi}, on November 27, 461, and January 11 and 12, 462. For a post of 8 \emph{chi} at the latitude of the capital, today’s Nanjing, modern calculation gives 10.78, 10.80, and 10.73 \emph{chi}. Zu’s measurements are right to within 5 millimeters.}
\Nt{233}{eP29}{29: Halving the interval to take the midpoint}{The tenth month had 30 days, so that there are 45 days from the first noon to the second. The middle is 22½ days after the first noon: midnight, the beginning of the third day of the eleventh month, December 20, 461.}
\Nt{234}{eP29}{29: To find its exact time of day}{Let the shadows be $a=1077.5$, $b=1081.75$, and $c=1075\frac{1}{12}$ \emph{fen}. The second shadow is longer than the first. The shadow of length $a$ therefore comes $\frac{b-a}{b-c}$ of a day after the second noon, and the middle moves by half of this: $\frac{100\,(b-a)}{2\,(b-c)}=\frac{425}{13\frac13}=31.9$ \emph{ke}. Zu drops the fraction.}
\Nt{235}{eP29}{29: winter solstice at 31 ke after midnight}{That is 7:26 in the morning of December 20, 461. By today’s calculation the solstice fell at about three in the morning of the same day. Zu is some four and a half hours late, but he has the right day. The official system, he writes, has the day before; so the shadow decides for him.}
\Nt{236}{eP29}{29: near and far conform to the rate}{From the solstice of 173 (\emph{yihai}, 38 \emph{ke}) to that of 461 (\emph{yiyou}, 31 \emph{ke}) there are 105,189.93 days in 288 years. Divided, this is 365.24281 days for a year, the same as the year of his system to the fifth decimal. He does not say that he found it in this way, but it fits his next sentence.}
\Nt{237}{eP29}{29: the ke comes out just as above}{The system gives the same: $51{,}938\cdot\frac{14{,}423{,}804}{39{,}491}$ days from the epoch lead to the day \emph{yiyou}, the third of the eleventh month, with 31.6 \emph{ke}.}
\Nt{238}{eP30}{30: solar eclipses repeatedly fell on the last day}{An eclipse of the Sun is only possible at new moon. If the calendar puts new moon a day too late, the eclipse falls on the last day of the old month. In the Han dynasty this happened again and again.}
\Nt{239}{eP30}{30: Faxing would want to reimpose the Sifen calendar}{Zu’s argument: the year of 365¼ days and the rule of 19 years come from the same old systems. The first has been given up because the sky contradicts it. Whoever holds the second to be sacred because it is old must restore the first as well.}
\Nt{240}{eP30}{30: subtracted 2 from the intercalary remainder}{He Chengtian kept the rule of 19 years and lowered the remainder at the start by $\frac{2}{19}$ of a month, about 3.1 days. This corrects the error that had come together until then, but not the rule that produces it.}
\Nt{241}{eP30}{30: two solstices already err by 3 full days}{The Jingchu year is $365\frac{455}{1{,}843}$ days, longer than Zu’s by 0.0041 of a day. From 237 to 461 this makes 0.9 of a day. About two days were thus wrong from the beginning.}
\Nt{242}{eP30}{30: cannot serve as a standard}{Zu quotes freely here. Dai had written that shadows may wax or wane slightly, but that the cycle cannot be altered (passage 10). The contradiction is there all the same: in passage 8 he had demanded that a reformer know the shadow to the last, and in passage 10 he sets the shadow aside.}
\Nt{243}{eP30}{30: motion has constancy}{The eclipses show that the average motion of the Sun and the Moon is constant over a thousand years. They do not show that the Sun moves evenly within one year.}
\Nt{244}{eP30}{30: Mencius held}{The philosopher says that heaven is high and the stars are far, but that whoever looks for the causes can know the solstices of a thousand years while sitting.}
\Nt{245}{eP30}{30: no evidence has ever been seen}{On this point Dai was right and Zu wrong. The Sun does move unevenly: it can be about two du ahead of its average place or behind it. In 461 the spring had 93.8 days and the autumn 88.9. But the unevenness repeats itself every year, and it says nothing for the rule of 19 years.}
\NtHead{s23}{Passages 31–32}{Third answer: the middle of the north}
\Nt{246}{eP32}{32: truly refers to an astronomical sighting instrument}{That is, an armillary sphere: rings that represent the circles of the sky, with a sighting tube. If the old words mean this instrument and not stars of the Dipper, the \emph{Book of Documents} says nothing against a moving solstice.}
\Nt{247}{eP32}{32: Zheng [Xuan] and Wang [Fan]}{The Chinese has only “Zheng and Wang.” Zheng is Zheng Xuan. Wang may be Wang Fan, whom Zu names in passage 15, or Wang Su, another commentator.}
\NtHead{s24}{Passages 33–34}{Fourth answer: the first year}
\Nt{248}{eP34}{34: consistently record solar eclipses and exact conjunctions}{Zu goes over to what can be tested. An epoch in the far past cannot be proved. But it can be proved that the system gives the new moons of the eclipses recorded over a thousand years.}
\Nt{249}{eP34}{34: seven double-hours}{Seven twelfths of a day, 14 hours. The day has twelve double-hours.}
\Nt{250}{eP34}{34: When an earlier epoch fell in yichou}{Zu does not say which system he means. \emph{Yichou} is the second of the sixty names, next to \emph{jiazi}. That one was blamed for missing the first name, and his own is blamed for hitting it.}
\Nt{251}{eP34}{34: forced to fit in one place}{A good argument against the charge of a forced fit: if the numbers had been bent to reach \emph{jiazi}, they would have to fail elsewhere. So let Dai show an eclipse or a solstice where they fail.}
\NtHead{s25}{Passages 35–36}{Fifth answer: one beginning for all motions}
\Nt{252}{eP36}{36: has visible form that can be checked}{Dai had called the Moon’s changing speed something that no ordinary mortal can fathom. For Zu it is no wonder, but a thing that can be measured and calculated, and the work of one generation can be continued by the next. The sentence is often quoted in English as if it were said of the whole calendar: “not from spirits or from ghosts, but from careful observations and accurate mathematical calculations.”}
\Nt{253}{eP36}{36: leaps forward by one full station}{From the constants for Jupiter in Zu’s system: it meets the Sun every 398.903 days and has then moved on by 33.638 du. A full circle takes 11.859 years, and seven circles take 83.01 years. In that time Jupiter passes $7\cdot 12=84$ stations, one more than the years. With today’s period of 11.862 years, seven circles take 83.03 years.}
\Nt{254}{eP36}{36: how could Jupiter always run fast}{Planets, too, move unevenly, sometimes ahead of their average place and sometimes behind it; so far Dai is right. But such a motion comes back to zero with every circle. An excess that always grows in the same direction must come from the average speed.}
\Nt{255}{eP36}{36: Gan De and Shi Shen}{The supposed authors of the oldest star catalogs. Zu takes the seven stations for a slip of a single character in such a book.}
\Nt{256}{eP36}{36: odd and even factors failed to harmonize}{An epoch must leave given remainders with several divisors at once. In today’s words: there is an $x$ with $x\equiv a$ modulo $m$ and $x\equiv b$ modulo $n$ only if the greatest common divisor of $m$ and $n$ divides $a-b$. If both divisors are even, $a$ and $b$ must be both even or both odd. Zu’s words seem to mean this case. He does not give his calculation.}
\Nt{257}{eP36}{36: a lesser fault}{If one beginning for all motions is the gravest of faults, then the Yuanjia system, which has a common beginning at least for the year, the month, and the sixty-day cycle, commits the same fault on a smaller scale. Zu defends He Chengtian here against his own defender.}
\Nt{258}{eP36}{36: all seven rates}{Zu does not list them. A guess: the intercalary remainder, the fraction of the new moon, and the numbers of the Moon and the planets.}
\NtHead{s26}{Passages 37–38}{Sixth answer: the two periods of the Moon}
\Nt{259}{eP38}{38: sometimes in Dou and sometimes in Niu}{The points where the Moon crosses the Sun’s path move around the sky. This follows from Zu’s own constants: his months of 27.21223 days (to the same crossing) and 27.32171 days (to the same star) give a full round in 6,791 days, or 18.6 years. If the crossing were fixed, all eclipses would happen in the same two places.}
\Nt{260}{eP38}{38: polar distance would always have to be identical}{The Moon can stand up to 6 du north or south of the Sun’s path by the table in Zu’s system. At the same star it is therefore sometimes higher and sometimes lower in the sky.}
\Nt{261}{eP38}{38: thoroughly muddled}{Zu tries both meanings that the phrase can have, and refutes each. In both, the crossing would be bound to a fixed speed of the Moon.}
\Nt{262}{eP38}{38: Day 7 and Day 21}{The table begins with the fastest day (14.6 du). Between the seventh and the eighth day, and again after the twenty-first, the Moon passes its average speed of 13.4 du. There the sum of all differences is greatest, as a function has its extreme value where its rate of change is zero. If every eclipse fell there, every eclipse would need the same large correction, forward or backward.}
\Nt{263}{eP38}{38: the opposite node would always mark the start}{The second meaning: the crossing lies opposite the fastest motion. Then the other crossing is at the fastest motion, and an eclipse there always falls on the first day of the table. But the recorded eclipses fall on all days.}
\Nt{264}{eP38}{38: diverging by double and half}{What Dai meant is not clear, and Zu does not see it either.}
\Nt{265}{eP38}{38: do not generate each other}{The two periods are independent. The place of fastest motion goes around the sky in 8.85 years in the direction of the Moon, and the crossings go around in 18.6 years against it. Both numbers follow from the constants in passage 6.}
\Nt{266}{eP38}{38: one must cross-multiply by their fractions}{Two periods with the same denominator are compared by their numerators: 726,810 circuits of 717,777 parts are as long as 717,777 circuits of 726,810 parts. The difference is 9,033, not 9,040, and $\frac{726{,}810}{9{,}033}=80.46$, not 79 and a remainder. Zu is right on both counts.}
\Nt{267}{eP38}{38: rules would be far more erroneous still}{Zu turns the objection against the system that Dai defends. If the two periods of the Moon had to be equal, He Chengtian’s rules would be wrong as well.}
\Nt{268}{eP38}{38: where the shadow is not at its extreme}{The last sentence is mockery. These are the two facts on which everything rests: the shadow is longest at the solstice, and the full moon stands opposite the Sun. A critic for whom Zu is wrong would have to give up both.}
\NtHead{s27}{Passage 39}{How it ended}
\Nt{269}{eP39}{39: the whole realm feared his power}{The historian gives a plain reason for the outcome. No one refuted Zu’s calculations; one followed the favorite.}
\Nt{270}{eP39}{39: Palace Writer Chao Shangzhi}{An official of the palace secretariat, and the only one who spoke for the new system.}
\Nt{271}{eP39}{39: the palace carriage rode out late}{A veiled expression for the death of an emperor. Xiaowu died on July 12, 464. How the system came into use half a century later is told in passages 47 and 48.}
\NtHead{s28}{Passage 40}{Notes of the eighteenth-century editors}
\Nt{272}{eP40}{40: Textual Collation Notes}{These are notes by editors of the eighteenth century. The first two belong to the edition printed in the palace in 1739. The last three were added in a copy that was made for the emperor and completed in 1778; our text follows this copy. A second copy, of 1782, was compared.}
\Nt{273}{eP40}{40: To find the next month, add 29}{From the rules of calculation, passage 6.2. A month has $29\frac{2{,}090}{3{,}939}$ days; 29 is added to the count of days and 2,090 to the fraction. The characters for “add” (\SA{加}) and “like” (\SA{如}) are easily confused; at another place of the rules (6.20) both our manuscripts have the wrong one.}
\Nt{274}{eP40}{40: Epoch Divisor: 592,365}{Calculation confirms the editors: $15\cdot 39{,}491=592{,}365$ and not 593,365.}
\Nt{275}{eP40}{40: emended from the quotation below}{Zu quotes Dai’s sentences again when he answers them. The editors of the eighteenth century used this, as we do, to correct one passage by the other.}
\NtHead{s29}{Passage 41}{How large is the circle?}
\Nt{276}{eR41}{41: the rate of the circumference was 3}{With this rate the oldest problems of the \emph{Nine Chapters} reckon. The new rates, as far as they are known: Liu Xin about 3.155 (from his grain measure, passage 15), Zhang Heng about 3.16, Liu Hui $\frac{157}{50}=3.14$, Wang Fan $\frac{142}{45}=3.156$. That of Pi Yanzong is lost.}
\Nt{277}{eR41}{41: one hundred million, which he made 1 zhang}{The smallest unit named here, the hu, is a ten-millionth of a zhang. With a diameter of a hundred million he calculated one digit further than the two limits show.}
\Nt{278}{eR41}{41: The true number lies between these two limits}{In our signs:\Disp{$3.1415926<\pi<3.1415927$}How he found this the report does not say. Liu Hui had measured the circle with polygons of more and more sides. On that way one has to go as far as the polygons with 12,288 and 24,576 sides. In a circle of radius 1 their areas are 3.14159251 and 3.14159261; the circle is larger than the second, and smaller than the second plus the difference between the two, which is 3.14159271. No better value is known from anywhere in the world for the next nine hundred years.}
\Nt{279}{eR41}{41: The fine rate: diameter 113, circumference 355}{$\frac{355}{113}=3.14159292\ldots$ is too large by less than three ten-millionths. No fraction with a denominator below 16,604 comes closer. In Europe it was found in the sixteenth century. The rough rate $\frac{22}{7}$ stands already in Archimedes. In the commentary on the \emph{Nine Chapters} (chapter 1, on round fields) Li Chunfeng says that Zu calculated further because Liu Hui’s value was not fine enough for him, and that of all the experts he is the precise one.}
\Nt{280}{eR41}{41: the opening of the difference-area}{What is meant is not known for certain. “Opening” is the word for taking a root. The historian Qian Baocong thought of quadratic and cubic equations, in which an area or a solid is given together with the differences between its sides. He also took \SA{正圓}, “true circle,” for a slip for \SA{正負}, “positive and negative.”}
\Nt{281}{eR41}{41: called the \emph{Zhui shu}}{The title \SA{綴術} says something like \emph{Method of Joining}. Under the Tang the book was read by those who prepared for the state examination in mathematics; four years were set aside for it, more than for any other book. When the old textbooks were printed in 1084, it was already lost. Wang Xiaotong, a mathematician of the seventh century who ascribes it to Zu’s son, says that people praised it as subtle and had not noticed that its rule for walking around a square town was altogether wrong.}
\NtHead{s30}{Passages 42–46}{His life}
\Nt{282}{eR42}{42: a man of Ji in Fanyang}{The home of the family lay in the north, near today’s Beijing. The \emph{History of the Southern Dynasties} names another county of Fanyang, Qiu, and adds a great-grandfather who was at the court of the Jin. The family had thus long been living in the south. Zu himself spent most of his life in the capital, today’s Nanjing.}
\Nt{283}{eR42}{42: the eleven systems of old}{Those that Zu names in passage 4.}
\Nt{284}{eR43}{43: they could not refute him}{The \emph{Book of Song} tells it differently (passage 39): nearly all sided with Dai Faxing, whom they feared, and the emperor wanted to put the system into use nevertheless.}
\Nt{285}{eR44}{44: the south-pointing carriage of Yao Xing}{On such a carriage stands a figure whose arm keeps pointing south, whichever way the carriage turns. It needs no magnet. Gears that are driven by the wheels turn the figure back by as much as the carriage turns. Yao Xing ruled in the northwest until 416; the year after, the general who became Emperor Wu of the Song took his capital.}
\Nt{286}{eR44}{44: the Grand Progenitor}{Xiao Daocheng, who took power in 477 and founded the Southern Qi in 479. Shizu, in the next two passages, is his son, Emperor Wu (482–493).}
\Nt{287}{eR44}{44: since Ma Jun}{An engineer of the third century, in the state of Wei. He is said to have built such a carriage after others had declared it a fable.}
\Nt{288}{eR44}{44: a tilting vessel}{It hangs askew when it is empty, stands upright when it is half full, and tips over when it is full: a warning to keep to the middle. The \emph{History of the Southern Dynasties} adds that Du Yu had tried to make one three times without success, and that Zu’s was like the one in the ancestral temple of the Zhou.}
\Nt{289}{eR46}{46: wooden ox and gliding horse}{With these the general Zhuge Liang (181–234) moved grain over the mountains. They were probably barrows.}
\Nt{290}{eR46}{46: a thousand-li boat}{A li was then somewhat less than half a kilometer. How the boat was driven is not told.}
\Nt{291}{eR46}{46: seventy-two years old}{In China a child was one year old at birth, and a year older with every New Year. The second year of Yongyuan is 500, and so he was born in 429.}
\NtHead{s31}{Passages 47–48}{How his system came into use}
\Nt{292}{eR47}{47: His son was Gengzhi}{He is also called Zu Geng, as in the next passage. His derivation of the volume of the sphere has been preserved in the commentary on the \emph{Nine Chapters} (chapter 4, last problem).}
\Nt{293}{eR47}{47: not even Ban and Chui}{Gongshu Ban was a master carpenter of the fifth century BCE, Chui a craftsman of the time of legend.}
\Nt{294}{eR48}{48: the fraction of Dou}{The older systems put the fraction of a du that is left over in the circle of the sky into the lodge Dou. With Zu it stands in Xu (passage 6).}
\Nt{295}{eR48}{48: Jiangjiang Daoxiu}{\SA{將匠道秀} is taken here as a name. \SA{將匠} can also be an office, that of the court builder; the man is then called Daoxiu.}
\Nt{296}{eR48}{48: to the seventh month of the ninth}{From the end of 509 to the summer of 510. The introduction “in the first month of the ninth year” would then have come before the end of the test, although Geng asks for “the coming New Year.” One of the numbers must be wrong. The year 510 is the one usually given.}
\Nt{297}{eR48}{48: three long and two short months}{If the month begins with the true new moon and not with the average one, three long months or two short ones can follow one another. He Chengtian had wanted this too, and gave it up when objections were raised.}

\Ptitle{words}{Glossary}{AFTER THE TEXT}{Glossary}{}{詞彙}
\Full{The words that carry the system and the debate, with the English of this book. Numbers in brackets are those of passages.}
\GGroup{The systems and their epochs}
\GRow{曆}{lì}{astronomical system; calendar}{The constants and rules for calculating the new moons, the seasons, eclipses, and the places of the Sun, the Moon, and the planets (passage 1).}
\GRow{術}{shù}{procedure}{A way of calculating step by step; also the whole body of rules of a system (passage 15).}
\GRow{上元}{shàng yuán}{High Epoch}{The moment in the far past at which all motions begin together. With Zu it lies 51,939 years before 463 (passages 6 and 7).}
\GRow{後元}{hòu yuán}{sub-epochs}{Later starting points of their own for the single planets, as He Chengtian has them (passages 13 and 36).}
\GRow{紀}{jì}{Era}{A long period after which the solstice falls at midnight again; with Zu 39,491 years (passage 6).}
\GRow{紀差}{jì chā}{Era Offsets}{Numbers that the Jingchu system adds at the start of an era because the Moon’s motions do not begin at zero there (passage 4).}
\GRow{四分}{sìfēn}{Sifen}{“Quarter”: the system of 85 with a year of 365¼ days, and all older systems with this year (passages 17 and 30).}
\GRow{太初曆}{Tàichū lì}{Taichu system}{The system of 104 BCE under Emperor Wu of Han (passage 3).}
\GRow{乾象}{Qiánxiàng}{Qianxiang}{The system of Liu Hong, about 206, with the first table of the Moon’s changing speed (passage 15).}
\GRow{景初曆}{Jǐngchū lì}{Jingchu system}{The system of Yang Wei, 237 (passage 4).}
\GRow{元嘉曆}{Yuánjiā lì}{Yuanjia calendar}{The system of He Chengtian, in force since 445; the one that Zu wants to replace (passage 29).}
\GRow{甲子}{jiǎzǐ}{jiazi}{The first of the sixty names with which years and days are counted. Zu’s High Epoch has it for both (passages 4 and 7).}
\GGroup{Year, month, and intercalation}
\GRow{章}{zhāng}{Rule Cycle}{A number of years that contains a whole number of months: 19 in the old systems, 391 with Zu (passage 2).}
\GRow{閏}{rùn}{intercalary months; intercalations}{Extra months that keep the months in step with the year (passage 2).}
\GRow{閏餘}{rùn yú}{intercalary remainder}{The part of a month left over at the beginning of a year; it decides when the next extra month comes (passage 30).}
\GRow{節、氣}{jié, qì}{solar terms}{The 24 parts of the year, about 15.2 days each, that begin with the winter solstice (passage 1).}
\GRow{冬至}{dōngzhì}{winter solstice}{The day with the longest noon shadow and the beginning of the astronomers’ year. Its place among the stars is the main subject of the debate (passage 3).}
\GRow{立冬}{lìdōng}{Start of Winter}{The solar term that lies three terms, 45.7 days, before the winter solstice (passages 25 and 29).}
\GRow{立春}{lìchūn}{Start of Spring}{The solar term that lies 45.7 days after the winter solstice; its noon shadow must equal that of the Start of Winter (passage 29).}
\GRow{小雪}{xiǎoxuě}{Lesser Snow}{The solar term after the Start of Winter, 30.4 days before the winter solstice (passages 9 and 25).}
\GRow{朔}{shuò}{new moon; conjunction}{The moment when the Moon passes the Sun, and the first day of the month (passage 7).}
\GRow{晦}{huì}{last day of the lunar month}{The day before the new moon. If solar eclipses fall on it, the calendar is behind heaven (passage 30).}
\GRow{天正}{tiānzhèng}{Astronomical First Month}{The month with the winter solstice, the eleventh of the civil year (passage 7).}
\GRow{日法}{rì fǎ}{Day Divisor}{The number of parts into which a day is divided for the month: 3,939 with Zu, 940 and 81 in older systems (passages 6 and 17).}
\GRow{歲餘}{suì yú}{Annual Remainder}{The part of the year above 365 days: 9,589 parts of which a day has 39,491 (passage 6).}
\GRow{沒}{mò}{Extinction-Day}{A day in excess of the 360 that the solar terms are supposed to have; one in every 69.67 days (passage 6).}
\GGroup{The sky}
\GRow{度}{dù}{du}{The distance that the Sun moves in a day on average; the circle has 365.26459 of them (passage 1). One is 0.986 of our degrees.}
\GRow{周天}{zhōu tiān}{Celestial Circumference}{The full circle through the stars, in parts of which a du has 39,491 (passage 6).}
\GRow{歲差}{suì chā}{annual difference}{The small shift of the winter solstice among the stars every year, today called precession (passage 3; the word itself in passage 15).}
\GRow{宿}{xiù}{lodge; lodges}{One of 28 sections of the sky of unequal width, each beginning at a certain star (passage 1).}
\GRow{次}{cì}{station; stations}{A twelfth of the circle, 30.4 du. Jupiter passes about one of them in a year (passages 9 and 36).}
\GRow{黃道}{huángdào}{ecliptic}{The path of the Sun among the stars (passage 11).}
\GRow{中星}{zhōng xīng}{culminating stars}{Stars that stand due south at dusk; they show where the Sun is and what season it is (passages 3 and 27).}
\GRow{辰極}{chén jí}{North Celestial Pole}{The fixed point around which the sky turns (passage 27).}
\GRow{七曜}{qī yào}{Seven Luminaries}{The Sun, the Moon, and the five planets (passage 3).}
\GRow{七政}{qī zhèng}{Seven Regulators}{The same seven bodies, with the name that the \emph{Book of Documents} gives them (passages 11 and 32).}
\GRow{三精}{sān jīng}{Three Luminaries}{The Sun, the Moon, and the stars (passage 8).}
\GRow{五緯}{wǔ wěi}{Five Planets}{Mercury, Venus, Mars, Jupiter, and Saturn. The word means the five “wefts” that cross the fixed stars (passage 4).}
\GRow{斗杓}{dǒu biāo}{Dipper’s handle; Dipper-handle}{The handle of the Northern Dipper, whose direction at dusk was said to show the month (passage 27).}
\GGroup{The lodges and groups of stars}
\GRow{斗、南斗}{Dǒu, Nándǒu}{Dou; Southern Dipper}{Northern lodge, 26 du wide, in our Sagittarius. In Zu’s time the winter Sun stood at its 11th du (passage 3).}
\GRow{牛、牽牛}{Niú, Qiānniú}{Niu; Qianniu}{Northern lodge, 8 du, east of Dou; the oldest given place of the winter solstice (passage 3).}
\GRow{女}{Nǚ}{Nü}{Northern lodge, 12 du, east of Niu (passage 23).}
\GRow{虛}{Xū}{Xu; Lodge Xu}{Northern lodge, 10 du and the fraction of the circle; the middle of the north. Here the Sun starts at the High Epoch (passage 4).}
\GRow{室、定}{Shì, Dìng}{Encampment; Ding}{Northern lodge, 16 du. At dusk in the south it was the sign for building (passages 9 and 25).}
\GRow{壁、東壁}{Bì, Dōngbì}{Wall; Eastern Wall}{Northern lodge, 9 du; it forms a square with Encampment (passages 9 and 25).}
\GRow{昴}{Mǎo}{Mao}{Western lodge, 11 du, the Pleiades; the winter star of the Canon of Yao (passages 3 and 21).}
\GRow{建星}{Jiànxīng}{Jianxing}{Six stars north of Dou, where the ancient calendars put the winter solstice (passages 9 and 23).}
\GRow{火、大火}{Huǒ, Dàhuǒ}{Fire Star; Great Fire}{Antares, in the lodge Xin; not the planet Mars (passages 9 and 25).}
\GRow{玄武}{Xuánwǔ}{Dark Warrior}{The figure of the seven northern lodges (passages 9 and 27).}
\GRow{蒼龍}{Cānglóng}{Azure Dragon}{The figure of the seven eastern lodges (passages 9 and 27).}
\GRow{玄枵}{Xuánxiāo}{Xuanxiao}{The station of due north, around the lodge Xu (passages 11 and 27).}
\GGroup{The Moon and eclipses}
\GRow{蝕、食}{shí}{eclipse; eclipses; eclipsed}{Of the Sun only at new moon, of the Moon only at full moon; therefore the best test of a system (passages 17 and 23).}
\GRow{交會}{jiāo huì}{nodal conjunctions; eclipse-node}{The meeting of the Sun and the Moon near a crossing of their paths, which brings an eclipse (passages 4 and 13).}
\GRow{交}{jiāo}{node}{The crossing of the Moon’s path with that of the Sun (passages 14 and 38).}
\GRow{日衝、衝}{rì chōng, chōng}{opposition}{The point opposite the Sun, half a circle or 182.6 du away. The eclipsed Moon stands there (passage 23).}
\GRow{遲疾}{chí jí}{slow-and-fast cycle; slow-and-fast table}{The change in the Moon’s speed; its period is 27.5547 days (passages 7 and 36).}
\GRow{陰陽}{yīn yáng}{yin-yang cycle; yin-yang table}{Of the Moon: its place on one or the other side of the Sun’s path; the period is 27.2122 days (passages 7 and 38).}
\GRow{通周}{tōng zhōu}{Anomalistic Circuit}{The period of the Moon’s speed in parts of a day: 726,810 divided by 26,377 (passage 6).}
\GRow{會周}{huì zhōu}{Nodal Circuit}{The time in which the Moon returns to the same node: 717,777 divided by 26,377 days (passage 6).}
\GRow{平率}{píng lǜ}{mean lunar speed}{The average speed; the Moon passes it at about the 7th and 21st day of the table (passage 38).}
\GRow{盈縮}{yíng suō}{expansion and contraction; expand and contract}{Being ahead of the average place or behind it, said of the Moon and of the planets (passages 13 and 36).}
\GGroup{Measuring and calculating}
\GRow{表}{biǎo}{gnomon}{An upright post, 8 chi high, whose noon shadow is measured. Zu’s was of bronze (passage 29).}
\GRow{晷影、晷景}{guǐ yǐng}{gnomon shadow; gnomon shadows; noon shadow}{The shadow of the post at noon, longest at the winter solstice (passage 29).}
\GRow{丈、尺、寸、分}{zhàng, chǐ, cùn, fēn}{zhang; chi; cun; fen}{Lengths, each ten times the next. A chi was about 24.5 cm in Zu’s time (passage 29).}
\GRow{刻}{kè}{ke}{A hundredth of a day and a night, 14.4 minutes (passage 29).}
\GRow{漏}{lòu}{water clock; water clocks}{The instrument that measures the ke by flowing water (passages 9 and 17).}
\GRow{璣衡}{jī héng}{Xuanji and Yuheng}{With Dai, stars of the Dipper; with Zu, an instrument with rings for sighting the stars (passages 11 and 32).}
\GRow{實、法}{shí, fǎ}{dividend; divisor}{The number that is divided and the number by which it is divided (passage 29).}
\GRow{率}{lǜ}{rate; rates}{A number that belongs in a fixed proportion to another, as a period to its denominator (passages 36 and 38).}
\GRow{先天、後天}{xiān tiān, hòu tiān}{ahead of heaven; behind heaven}{Of a calendar that has an event earlier or later than it occurs in the sky (passages 15 and 17).}
\GRow{超}{chāo}{leaps forward; leaped across}{Of Jupiter: getting ahead of its rule of one station a year, by one station in seven circuits (passage 36).}
\GGroup{Words of the debate}
\GRow{疏密}{shū mì}{coarse and precise; coarseness and precision}{The measure by which systems are judged: how loosely or closely they fit the sky (passages 15 and 23).}
\GRow{天數}{tiān shù}{heaven’s numbers}{The true quantities of the motions in the sky, which a system tries to reach (passages 3 and 23).}
\GRow{天驗}{tiān yàn}{celestial verification; sky observations; sky appearances}{What the sky itself shows; for Zu the last judge (passages 27, 30, and 36).}
\GRow{苟合}{gǒu hé}{contrived fitting}{An agreement that has been forced. Dai’s charge against the epoch year jiazi (passages 15 and 34).}
\GRow{穿鑿}{chuānzáo}{chisel into}{To force a meaning or a number by cleverness (passages 10 and 15).}
\GRow{讖緯、圖緯}{chènwěi, túwěi}{prognostic charts and prophecies; chart-and-weft apocrypha}{Prophetic books and secret supplements to the Classics from Han times. Dai counts them as a source, Zu does not (passages 12 and 17).}
\GRow{氣}{qì}{qi}{The moving force of the seasons, which rises from the earth; it begins anew in the due north at the winter solstice (passages 4 and 27).}
\GGroup{The circle}
\GRow{圓周率、圓徑率}{yuánzhōu lǜ, yuánjìng lǜ}{rate of the circumference; rate of the diameter}{Two numbers that stand in the ratio of circumference to diameter (41). \SA{圓周率} is still the Chinese word for $\pi$.}
\GRow{盈、朒}{yíng, nǜ}{in excess; in deficit}{A number that is a little too large and one that is a little too small (41).}
\GRow{密率、約率}{mì lǜ, yuē lǜ}{fine rate; rough rate}{355 to 113, and 22 to 7 (41).}
\GRow{綴術}{zhuì shù}{\emph{Zhui shu}}{Zu’s lost book. \SA{綴} is to join or to stitch together (41, 46).}
\GGroup{The rules}
\GRow{大餘}{dà yú}{Greater Remainder}{The whole days that are left when sixties have been cast out. Counted off from \emph{jiazi} they give the name of the day (6.1, 6.4).}
\GRow{小餘}{xiǎo yú}{Lesser Remainder}{The part of a day that is left, in parts of the divisor in use: 3,939 with the Moon, 39,491 with the Sun (6.1, 6.4).}
\GRow{弦、望}{xián, wàng}{quarter; full moon}{The bow and the facing one: the half Moon, and the Moon opposite the Sun (6.2, 6.14).}
\GRow{行分、小分}{xíng fēn, xiǎo fēn}{motion-fractions; sub-fractions}{A du has 23 motion-fractions, a motion-fraction 1,717 sub-fractions (6.7).}
\GRow{土用事}{tǔ yòng shì}{Earth takes charge}{The days before each new season that belong to Earth, the fifth of the Five Phases (6.5).}
\GRow{滅}{miè}{total extinction}{An extinction day for which the division leaves no remainder (6.6).}
\GRow{損益率}{sǔn yì lǜ}{rate of decrease or increase}{The change from one line of a table to the next; with it one finds values in between (6.9 to 6.11).}
\GRow{差率、差法}{chā lǜ, chā fǎ}{Equation Divisor; Difference Divisor}{The first turns the accumulated parts into du, the second into time (6.11, 6.16).}
\GRow{兼數}{jiān shù}{Combined Number}{The distance of the Moon from the Sun’s path, in twelfths of a du (6.12, 6.18).}
\GRow{加時}{jiā shí}{moment; time of day}{The time within the day at which a new moon, an eclipse, or a solstice falls (6.15, 6.17; also 29).}
\GRow{少、半、太；強、弱}{shǎo, bàn, tài; qiáng, ruò}{quarter, half, three-quarters; strong, weak}{Names for the twelfths of a double-hour or a du. “Strong” is a twelfth more, “weak” a twelfth less (6.17, 6.18).}
\GRow{伏、見、留、逆}{fú, jiàn, liú, nì}{invisible; appears; stationary; retrograde}{The stages of a planet from one conjunction with the Sun to the next (6.24 to 6.29).}

\Ptitle{original}{The Chinese text}{THE ORIGINAL}{The Chinese text}{}{原文}\Full{The numbers are those of the passages. A click on one leads to the English.}\Or{\AtKey{oP01}}{\hyperlink{eP01}{\color{Ochre}1}}{大明六年，南徐州從事史祖沖之上表曰：「古曆疎舛，頗不精密，羣氏糾紛，莫審其要。何承天所奏，意存改革，而置法簡略，今已乖遠。以臣校之，三覩厥謬：日月所在，差覺三度；二至晷影，幾失一日；五星見伏，至差四旬，留逆進退，或移兩宿。分至乖失，則節閏非正；宿度違天，則伺察無準。臣生屬聖辰，逮在昌運，敢率愚瞽，更剏新曆。謹立改易之意有二，設法之情有三。}
\Or{\AtKey{oP02}}{\hyperlink{eP02}{\color{Ochre}2}}{改者：其一，以舊法一章十九歲有七閏，閏數為多，經二百年，輒差一日。節閏既移，則應改法，曆紀屢遷，寔由此條。今改章法，三百九十一年有一百四十四閏，令卻合周、漢，則將來永用，無復差動。}
\Or{\AtKey{oP03}}{\hyperlink{eP03}{\color{Ochre}3}}{其二，以《堯典》云：『日短星昴，以正仲冬。』以此推之，唐代冬至，日在今宿之左五十許度。漢代之初，即用秦曆，冬至日在牽牛六度；漢武改立《太初曆》，冬至日在牛初；後漢《四分法》，冬至日在斗二十二；晉時姜岌以月蝕檢日，知冬至在斗十七；今參以中星，課以蝕望，冬至之日在斗十一。通而計之，未盈百載，所差二度。舊法並令冬至日有定處，天數既差，則七曜宿度漸與曆舛；乖謬既著，輒應改制，僅合一時，莫能通遠，遷革不已，又由此條。今令冬至所在，歲歲微差，卻檢漢注，並皆審密，將來久用，無煩屢改。}
\Or{\AtKey{oP04}}{\hyperlink{eP04}{\color{Ochre}4}}{又設法者：其一，以子為辰首，位在正北，爻應初九，斗氣之端；虛為北方列宿之中，元氣肇初，宜在此次。前儒虞喜，備論其義。今曆上元日度，發自虛一。其二，以日辰之號，甲子為先，曆法設元，應在此歲；而黃帝以來，世代所用，凡十一曆，上元之歲，莫值此名。今曆上元，歲在甲子。其三，以上元之歲，曆中眾條，並應以此為始；而《景初曆》交會遲疾，亦置紀差，裁合朔氣而已，條序紛互，不及古意。今設法，日月五緯、交會遲疾，悉以上元歲首為始，則合璧之曜，信而有徵；連珠之暉，於是乎在。羣流共源，寔精古法。}
\Or{\AtKey{oP05}}{\hyperlink{eP05}{\color{Ochre}5}}{若夫測以定形，據以實效，縣象著明，尺表之驗可推；動氣幽微，寸管之候不忒。今臣所立，易以取信。但深練始終，大存整密，革新變舊，有約有繁。用約之條，理不自懼；用繁之意，顧非謬然。何者？夫紀閏參差，數各有分，分之為體，非細不密。臣是用深惜豪釐，以全求妙之準；不辭積累，以成永定之制。非為思而莫悟、知而不改也。竊恐讚有然否，每崇遠而隨近；論有是非，或貴耳而遺目。所以竭其管穴，俯洗同異之嫌；披心日月，仰希葵藿之照。若臣所上，萬一可采，伏願頒宣羣司，賜垂詳究，庶陳錙銖，少增盛典。」}
\Or{\AtKey{oP06}}{\hyperlink{eP06}{\color{Ochre}6}}{曆法：上元甲子至宋大明七年癸卯，五萬一千九百三十九年算外。元法，五十九萬二千三百六十五。紀法，三萬九千四百九十一。章歲，三百九十一。章月，四千八百三十六。章閏，一百四十四。閏法，十二。月法，十一萬六千三百二十一。日法，三千九百三十九。餘數，二十萬七千四十四。歲餘，九千五百八十九。沒分，三百六十萬五千九百五十一。沒法，五萬一千七百六十一。周天，一千四百四十二萬四千六百六十四。虛分，萬四百四十九。行分法，二十二。小分法，一千七百一十七。通周，七十二萬六千八百一十。會周，七十一萬七千七百七十七。通法，二萬六千三百七十七。差率，三十九。}
\Or{\AtKey{oS01}}{\hyperlink{eS01}{\color{Ochre}6.1}}{推朔術：置入上元年數，算外，以章月乘之，滿章歲為積月，不盡為閏餘。閏餘二百四十七以上，其年有閏。以月法乘積月，滿日法為積日，不盡為小餘。六旬去積日，不盡為大餘。大餘命以甲子，算外，所求年天正十一月朔也。小餘千八百四十九以上，其月大。}
\Or{\AtKey{oS02}}{\hyperlink{eS02}{\color{Ochre}6.2}}{求次月：加大餘二十九，小餘二千九十，餘滿日法從大餘，大餘滿六旬去之，命如前，次月朔也。求弦望：加朔大餘七，小餘千五百七，小分一，小分滿四從小餘，小餘滿日法從大餘，命如前，上弦日也。又加得望，又加得下弦，又加得後月朔也。}
\Or{\AtKey{oS03}}{\hyperlink{eS03}{\color{Ochre}6.3}}{推閏術：以閏餘減章歲，餘滿閏法得一月，命以天正，算外，閏所在也。閏有進退，以無中氣為正。}
\Or{\AtKey{oS04}}{\hyperlink{eS04}{\color{Ochre}6.4}}{推二十四氣術：置入上元年數，算外，以餘數乘之，滿紀法為積日，不盡為小餘。六旬去積日，不盡為大餘。大餘命以甲子，算外，天正十一月冬至日也。求次氣：加大餘十五，小餘八千六百二十六，小分五，小分滿六從小餘，小餘滿紀法從大餘，命如前，次氣日也。}
\Or{\AtKey{oS05}}{\hyperlink{eS05}{\color{Ochre}6.5}}{求土用事：加冬至大餘二十七，小餘萬五千五百二十八，季冬土用事日也。又加大餘九十一，小餘萬二千二百七十，次土用事日也。}
\Or{\AtKey{oS06}}{\hyperlink{eS06}{\color{Ochre}6.6}}{推沒術：以九十乘冬至小餘，以減沒分，滿沒法為日，不盡為日餘，命日以冬至，算外，沒日也。求次沒：加日六十九，日餘三萬四千四百四十二，餘滿沒法從日，次沒日也。日餘盡為滅。}
\Or{\AtKey{oS07}}{\hyperlink{eS07}{\color{Ochre}6.7}}{推日所在度術：以紀法乘朔積日為度實，周天去之，餘滿紀法為積度，不盡為度餘，命以虛一，次宿除之，算外，天正十一月朔夜半日所在度也。求次月：大月加度三十，小月加度二十九，入虛去度分。求行分：以小分法除度餘，所得為行分，不盡為小分，小分滿法從行分，行分滿法從度。求次日：加一度，入虛去行分六，小分百四十七。}
\Or{\AtKey{oS08}}{\hyperlink{eS08}{\color{Ochre}6.8}}{推月所在度術：以朔小餘乘百二十四為度餘，又以朔小餘乘八百六十為微分，微分滿月法從度，度餘滿紀法為度，以減朔夜半日所在，則月所在度。求次月：大月加度三十五，度餘三萬一千八百三十四，微分七萬七千九百六十七；小月加度二十二，度餘萬七千二百六十一，微分六萬三千七百三十六，入虛去度也。}
\Or{\AtKey{oS09}}{\hyperlink{eS09}{\color{Ochre}6.9}}{遲疾曆}
\begin{TabSetZh}\TabW=\dimexpr\textwidth-8\tabcolsep\relax\begin{longtable}{@{}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1100\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1900\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1300\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.3700\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2000\TabW}@{}}
\toprule \TabHead{遲疾曆} & \TabHead{月行度} & \TabHead{損益率} & \TabHead{盈縮積分} & \TabHead{差法}\\[2pt]\midrule\endhead
\bottomrule\endfoot
一日 & 十四（行分十三） & 益七十 & 盈初 & 五千三百四\\
二日 & 十四（十一） & 益六十五 & 盈百八十四萬二千三百一十六 & 五千二百七十\\
三日 & 十四（八） & 益五十七 & 盈三百五十五萬七百六 & 五千二百一十九\\
四日 & 十四（四） & 益四十七 & 盈五百五萬八千三百 & 五千一百五十一\\
五日 & 十三（二十一） & 益三十四 & 盈六百二十九萬七千八百五十七 & 五千六十六\\
六日 & 十三（十七） & 益二十二 & 盈七百二十萬二千六百九十一 & 四千九百八十一\\
七日 & 十三（十一） & 益六 & 盈七百七十七萬二千一百一十一 & 四千八百七十九\\
八日 & 十三（五） & 損九 & 盈七百九十四萬九百五十二 & 四千七百七十七\\
九日 & 十二（二十二） & 損二十四 & 盈七百七十萬七千四百一十五 & 四千六百七十五\\
十日 & 十二（十六） & 損三十九 & 盈七百七萬二千一百 & 四千五百七十三\\
十一日 & 十二（十一） & 損五十二 & 盈六百三萬五千七 & 四千四百八十八\\
十二日 & 十二（八） & 損六十 & 盈四百六十六萬三千一百 & 四千四百三十七\\
十三日 & 十二（六） & 損六十五 & 盈三百九萬三百三 & 四千四百三\\
十四日 & 十二（四） & 損七十 & 盈百三十八萬三千五百八十 & 四千三百六十九\\
十五日 & 十二（五） & 益六十七 & 縮四十五萬七千六十九 & 四千三百八十六\\
十六日 & 十二（七） & 益六十二 & 縮二百二十三萬七百五十五 & 四千四百二十\\
十七日 & 十二（十） & 益五十五 & 縮三百八十七萬五十四 & 四千四百七十一\\
十八日 & 十二（十四） & 益四十四 & 縮五百三十一萬九千三百八十五 & 四千五百三十九\\
十九日 & 十二（十九） & 益三十二 & 縮六百四十八萬四百四 & 四千六百二十四\\
二十日 & 十三（一） & 益十九 & 縮七百三十一萬六千六百八 & 〔缺〕\\
二十一日 & 十三（七） & 益四 & 縮七百八十一萬七千九百九十六 & 四千八百一十一\\
二十二日 & 十三（十三） & 損十一 & 縮七百九十一萬七千六百七 & 四千九百一十三\\
二十三日 & 十三（十九） & 損二十七 & 縮七百六十一萬五千四百四十 & 五千一十五\\
二十四日 & 十四（一） & 損三十九 & 縮六百九十萬一千四百九十五 & 五千一百\\
二十五日 & 十四（十六） & 損五十二 & 縮五百八十七萬二千七百三十五 & 五千一百八十五\\
二十六日 & 十四（十） & 損六十二 & 縮四百四十九萬九千一百五十九 & 五千二百五十三\\
二十七日 & 十四（十二） & 損六十七 & 縮二百八十五萬七千七百三十二 & 五千二百八十七\\
二十八日 & 十四（十四） & 損七十四 & 縮百八萬二千三百七十九 & 五千三百三十一\\
\end{longtable}\end{TabSetZh}
\Or{\AtKey{oS10}}{\hyperlink{eS10}{\color{Ochre}6.10}}{推入遲疾曆術：以通法乘朔積日為通實，通周去之，餘滿通法為日，不盡為日餘，命日算外，天正十一月朔夜半入曆日也。求次月：大月加二日，小月加一日，日餘皆萬一千七百四十六。曆滿二十七日，日餘萬四千六百三十一，則去之。求次日：加一日。}
\Or{\AtKey{oS11}}{\hyperlink{eS11}{\color{Ochre}6.11}}{求日所在定度：以夜半入曆日餘乘損益率，以損益盈縮積分，如差率而一，所得滿紀法為度，不盡為度餘，以盈加縮減平行度及餘為定度。益之或滿法，損之或不足，以紀法進退。求度行分如上法。求次日，如所入遲疾加之，虛去分如上法。}
\par\needspace{273pt}
\Or{\AtKey{oS12}}{\hyperlink{eS12}{\color{Ochre}6.12}}{陰陽曆}
\begin{TabSetZh}\TabW=\dimexpr\textwidth-4\tabcolsep\relax\begin{longtable}{@{}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1600\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2000\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2000\TabW}@{}}
\toprule \TabHead{陰陽曆} & \TabHead{損益率} & \TabHead{兼數}\\[2pt]\midrule\endhead
\bottomrule\endfoot
一日 & 益十六 & 初\\*
二日 & 益十五 & 十六\\*
三日 & 益十四 & 三十一\\*
四日 & 益十二 & 四十五\\*
五日 & 益九 & 五十七\\*
六日 & 益五 & 六十六\\*
七日 & 益一 & 七十一\\*
八日 & 損二 & 七十二\\*
九日 & 損六 & 七十\\*
十日 & 損十 & 六十四\\*
十一日 & 損十三 & 五十四\\*
十二日 & 損十五 & 四十一\\*
十三日 & 損十六 & 二十六\\*
十四日 & 損十六 & 十\\*
\end{longtable}\end{TabSetZh}
\Or{\AtKey{oS13}}{\hyperlink{eS13}{\color{Ochre}6.13}}{推入陰陽曆術：置通實，以會周去之，不滿交數三十五萬八千八百八十八半為朔入陽曆分，各去之，為朔入陰曆分。各滿通法得一日，不盡為日餘，命日算外，天正十一月朔夜半入曆日也。求次月：大月加二日，小月加一日，日餘皆二萬七百七十九。曆滿十三日，日餘萬五千九百八十七半則去之。陽竟入陰，陰竟入陽。求次日：加一日。}
\Or{\AtKey{oS14}}{\hyperlink{eS14}{\color{Ochre}6.14}}{求朔望差：以二千二十九乘朔小餘，滿三百三為日餘，不盡倍之為小分，則朔差數也。加一十四日，日餘二萬一百八十六，小分百二十五，小分滿六百六從日餘，日餘滿通法為日，即望差數也。又加之，後月朔也。}
\Or{\AtKey{oS15}}{\hyperlink{eS15}{\color{Ochre}6.15}}{求合朔月食：置朔望夜半入陰陽曆日及餘，有半者去之，置小分三百三，以差數加之，小分滿六百六從日餘，日餘滿通法從日，日滿一曆去之，命日算外，則朔望加時入曆也。朔望加時入曆一日，日餘四千一百九十八，小分四百二十八以下，十二日，日餘萬一千七百八十八，小分四百八十一以上，朔則交會，望則月食。}
\Or{\AtKey{oS16}}{\hyperlink{eS16}{\color{Ochre}6.16}}{求合朔月食定大小餘：令差數日餘加夜半入遲疾曆餘，日餘滿通法從日，則朔望加時入曆也。以入曆餘乘損益率，以損益盈縮積分，如差法而一，以盈減縮加本朔望小餘，為定小餘。益之或滿法，損之或不足，以日法進退日。}
\Or{\AtKey{oS17}}{\hyperlink{eS17}{\color{Ochre}6.17}}{求合朔月食加時：以十二乘定小餘，滿日法得一辰，命以子，算外，加時所在辰也。有餘者四之，滿日法得一為少，二為半，三為太。又有餘者三之，滿日法得一為強，以強并少為少強，并半為半強，并太為太強。得二者為少弱，以并太為一辰弱，以前辰名之。}
\Or{\AtKey{oS18}}{\hyperlink{eS18}{\color{Ochre}6.18}}{求月去日道度：置入陰陽曆餘乘損益率，如通法而一，以損益兼數為定，定數十二而一為度，不盡三而一，為少、半、太。又不盡者，一為強，二為少弱，則月去日道數也。陽曆在表，陰曆在裏。}
\par\needspace{415pt}
\Or{\AtKey{oS19}}{\hyperlink{eS19}{\color{Ochre}6.19}}{二十四氣日中影、晝夜漏刻、昏明中星}
\begin{TabSetZh}\TabW=\dimexpr\textwidth-10\tabcolsep\relax\begin{longtable}{@{}>{\raggedright\arraybackslash\hangindent=2mm}p{0.0800\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2150\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1500\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1400\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.1950\TabW}>{\raggedright\arraybackslash\hangindent=2mm}p{0.2200\TabW}@{}}
\toprule \TabHead{二十四氣} & \TabHead{日中影} & \TabHead{晝漏刻} & \TabHead{夜漏刻} & \TabHead{昏中星度} & \TabHead{明中星度}\\[2pt]\midrule\endhead
\bottomrule\endfoot
冬至 & 一丈三尺 & 四十五 & 五十五 & 八十二（行分二十一） & 二百八十三（行分八）\\
小寒 & 一丈二尺四寸（三分） & 四十五（六） & 五十四（四分） & 八十四 & 二百八十二（六）\\
大寒 & 一丈一尺二寸 & 四十六（七） & 五十三（三） & 八十六（一） & 二百八十（六）\\
立春 & 九尺八寸 & 四十八（四） & 五十一（六） & 八十九（三） & 二百七十七（三）\\
雨水 & 八尺一寸七分 & 五十（五） & 四十九（五） & 九十三 & 二百七十三（十）\\
驚蟄 & 六尺六寸七分 & 五十二（九） & 四十七（一） & 九十七 & 二百六十八（二十）\\
春分 & 五尺三寸七分 & 五十五（五） & 四十四（五） & 百二（三） & 二百六十四（三）\\
清明 & 四尺二寸五分 & 五十八（一） & 四十一（九） & 百六（二十） & 二百五十九（八）\\
穀雨 & 三尺二寸六分 & 六十（四） & 三十九（六） & 百一十一（二） & 二百五十四（四）\\
立夏 & 二尺五寸三分 & 六十二（四） & 三十七（六） & 百一十四（十八） & 二百五十一（十一）\\
小滿 & 一尺九寸九分 & 六十三（九） & 三十六（一） & 百一十七（十二） & 二百四十八（十七）\\
芒種 & 一尺六寸九分 & 六十四（八） & 三十五（二） & 百一十九（四） & 二百四十七（二）\\
夏至 & 一尺五寸 & 六十五 & 三十五 & 百一十九（十二） & 二百四十六（十七）\\
小暑 & 一尺六寸九分 & 六十四（八分） & 三十五（二） & 百一十九（四） & 二百四十七（二）\\
大暑 & 一尺九寸九分 & 六十三（九） & 三十六（一） & 百一十七（十二） & 二百四十八（十七）\\
立秋 & 二尺五寸三分 & 六十二（四） & 三十七（六） & 百一十四（十八） & 二百五十一（十一）\\
處暑 & 三尺二寸六分 & 六十（四） & 三十九（六） & 百一十一（三） & 二百五十四（四）\\
白露 & 四尺二寸五分 & 五十八（一） & 四十一（九） & 百六（二十一） & 二百五十九（八）\\
秋分 & 五尺三寸七分 & 五十五（五） & 四十四（五） & 百二（三） & 二百六十四（三）\\
寒露 & 六尺六寸七分 & 五十二（九） & 四十七（一） & 九十七（九） & 二百六十八（二十）\\
霜降 & 八尺一寸七分 & 五十（五） & 四十九（五） & 九十三 & 二百七十三（七）\\
立冬 & 九尺八寸 & 四十八（四） & 五十一（六） & 八十九（二） & 二百七十七（三）\\
小雪 & 一丈一尺一寸 & 四十六（七） & 五十三（二） & 八十六（一） & 二百八十（六）\\
大雪 & 一丈二尺四寸（三分） & 四十五（六） & 五十四（四） & 八十四 & 二百八十二（六）\\
\end{longtable}\end{TabSetZh}
\Or{\AtKey{oS20}}{\hyperlink{eS20}{\color{Ochre}6.20}}{求昏明中星：各以度數如夜半日所在，則中星度也。}
\Or{\AtKey{oS21}}{\hyperlink{eS21}{\color{Ochre}6.21}}{推五星術。木率，千五百七十五萬三千八十二。火率，三千八十萬四千一百九十六。土率，千四百九十三萬三百五十四。金率，二千三百六萬一十四。水率，四百五十七萬六千二百四。}
\Or{\AtKey{oS22}}{\hyperlink{eS22}{\color{Ochre}6.22}}{推五星術：置度實，各以率去之，餘以減率，其餘如紀法而一，為入歲日，不盡為日餘，命以天正朔，算外，星合日。求星合度：以入歲日及餘從天正朔日積度及餘，滿紀法從度，滿三百六十餘度分則去之，命以虛一，算外，星合所在度也。}
\Or{\AtKey{oS23}}{\hyperlink{eS23}{\color{Ochre}6.23}}{求星見日：以術伏日及餘，加星合日及餘，餘滿紀法從日，命如前，見日也。求星見度術：以伏度及餘，加星合度及餘，餘滿紀法從度，入虛去度分，命如前，星見度也。}
\Or{\AtKey{oS24}}{\hyperlink{eS24}{\color{Ochre}6.24}}{行五星法：以小分法除度餘，所得為行分，不盡為小分，及日加所行分滿法從度，留者因前，逆則減之，伏不盡度。從行入虛，去行分六，小分百四十七；逆行出虛，則加之。}
\Or{\AtKey{oS25}}{\hyperlink{eS25}{\color{Ochre}6.25}}{木：初與日合，伏，十六日，餘萬七千八百三十二，行二度，度餘三萬七千五百四，晨見東方。從，日行四分，百一十二日（行十九度十一分）。留二十八日。逆，日行三分，八十六日（退十一度五分）。又留二十八日。從，日行四分，百一十二日，夕伏西方，日度餘如初。一終，三百九十八日，日餘三萬五千六百六十四，行三十三度，度餘二萬五千二百一十五。}
\Or{\AtKey{oS26}}{\hyperlink{eS26}{\color{Ochre}6.26}}{火：初與日合，伏，七十二日，日餘六百入，行五十五度，度餘二萬八千八百六十五，晨見東方。從，疾，日行十七分，九十二日（行六十八度）。小遲，日行十四分，九十二日（行五十六度）。大遲，日行九分，九十二日（行三十六度）。留十日。逆，日行六分，六十四日（退十六度十六）。又留十日。從，遲，日行九分，九十二日。小疾，日行十四分，九十二日。大疾，日行十七分，九十二日，夕伏西方，日度餘如初。一終，七百八十日，日餘千二百一十六，行四百一十四度，度餘三萬二百五十八。除一周，定行四十九度，度餘萬九千八百九。}
\Or{\AtKey{oS27}}{\hyperlink{eS27}{\color{Ochre}6.27}}{土：初與日合，伏，十七日，日餘千三百七十八，行一度，度餘萬九千三百三十三，晨見東方。行順，日行二分，八十四日（行七度七分）。留三十三日。行逆，日行一分，百一十日（退四度十八分）。又留三十三日。從，日行二分，八十四日，夕伏西方，日度餘如初。一終，三百七十八日，日餘二千七百五十六，行十二度，度餘三萬一千七百九十八。}
\Or{\AtKey{oS28}}{\hyperlink{eS28}{\color{Ochre}6.28}}{金：初與日合，伏，三十九日，餘三萬八千一百二十六，行四十九度，度餘三萬八千一百二十六，夕見西方。從，疾，日行一度五分，九十二日（行百十二度）。小遲，日行一度四分，九十二日（行百八度）。大遲，日行十七分，四十五日（行三十三度六分）。留九日。遲，日行十六分（退六度六分），夕伏西方。伏五日，退五度，而與日合。又五日，退五度，而晨見東方。逆，日行十六分，九日。留九日。從日遲，日行十七分，四十五日。小疾，日行一度四分，九十二日。大疾，日行一度五分，九十二日，晨伏東方，日度餘如初。一終，五百八十三日，日餘三萬六千七百六十一，行星如之。除一周，定行二百十八度，度餘二萬六千三百一十三。合，二百九十一日，日餘三萬八千一百二十六，行星亦如之。}
\Or{\AtKey{oS29}}{\hyperlink{eS29}{\color{Ochre}6.29}}{水：初與日合，伏，十四日，日餘三萬七千一百十五，行三十度，度餘三萬七千一百一十五，夕見西方。從，疾，日行一度六分，二十三日（行二十九度）。遲，日行二十分，八日（行六度二十二分）。留二日。遲，日行十一分，二日（退二十二分），夕伏西方。伏八日，退八度，而與日合。又八日，退八度，晨見東方。逆，日行十一分，二日。留二日。從，遲，日行二十分，八日。疾，日行一度六分，二十三日，晨伏東方，日度餘如初。一終，百一十五日，日餘三萬四千七百三十九，行星如之。一合，五十七日，日餘三萬七千一百一十五，行星亦如之。}
\Or{\AtKey{oP07}}{\hyperlink{eP07}{\color{Ochre}7}}{上元之歲，歲在甲子，天正甲子朔夜半冬至，日月五星聚于虛度之初，陰陽遲疾並自此始。}
\Or{\AtKey{oP08}}{\hyperlink{eP08}{\color{Ochre}8}}{世祖下之有司，使內外博議。時人少解曆數，竟無異同之辯。唯太子旅賁中郎將戴法興議，以為：「三精數微，五緯會始，自非深推測、窮識晷變，豈能刊古革今，轉正圭宿？案沖之所議，每有違舛，竊以愚見，隨事辨問。}
\Or{\AtKey{oP09}}{\hyperlink{eP09}{\color{Ochre}9}}{案沖之新推曆術，今冬至所在，歲歲微差。臣法興議：夫二至發斂，南北之極，日有恒度，而宿無改位。古曆冬至，皆在建星。戰國橫騖，史官喪紀；爰及漢初，格候莫審，後雜覘知在南斗二十二度，元和所用，即與古曆相符也；逮至景初，而終無毫忒。《書》云：『日短星昴，以正仲冬。』直以月推四仲，則中宿常在衛陽，羲、和所以正時，取其萬世不易也。沖之以為唐代冬至，日在今宿之左五十許度，遂虛加度分，空撤天路。其置法所在，近違半次，則四十五年九月率移一度。在《詩》，『七月流火』，此夏正建申之時也；『定之方中』，又小雪之節也。若冬至審差，則豳公火流，晷長一尺五寸；楚宮之作，晝漏五十三刻：此詭之甚也。仲尼曰：『丘聞之，火伏而後蟄者畢；今火猶西流，司曆過也。』就如沖之所誤，則星無定次，卦有差方，名號之正，古今必殊，典誥之音，代不通軌。堯之開閉，今成建除；今之壽星，乃周之鶉尾；即時東壁，已非玄武；軫星頓屬蒼龍。誣天背經，乃至於此！}
\Or{\AtKey{oP10}}{\hyperlink{eP10}{\color{Ochre}10}}{沖之又改章法，三百九十一年有一百四十四閏。臣法興議：夫日有緩急，故斗有闊狹。古人制章，立為中格，年積十九，常有七閏，晷或虛盈，此不可革。沖之削閏壞章，倍減餘數，則一百三十九年二月，於四分之科頓少一日；七千四百二十九年，輒失一閏。夫日少則先時，閏失則事悖。竊聞時以作事，事以厚生，以此乃生人之大本，曆數之所先；愚恐非沖之淺慮，妄可穿鑿。}
\Or{\AtKey{oP11}}{\hyperlink{eP11}{\color{Ochre}11}}{沖之又命上元日度發自虛一，云虛為北方列宿之中。臣法興議：沖之既云冬至歲差，又謂虛為北中，舍形責影，未足為迷。何者？凡在天非日不明，居地以斗而辨。借令冬至在虛，則黃道彌遠，東北當為黃鍾之宮，室、壁應屬玄枵之位，虛宿豈得復為北中乎？曲使分至屢遷，而星次不改，招搖易繩，而律呂仍往，則七政不以璣衡致齊，建時亦非攝提所紀，不知五行何居，六屬安託？}
\Or{\AtKey{oP12}}{\hyperlink{eP12}{\color{Ochre}12}}{沖之又令上元年在甲子。臣法興議：夫置元設紀，各有所尚，或據文於圖讖，或取效於當時。沖之云：『羣氏糾紛，莫審其會。』昔黃帝辛卯，日月不過；顓頊乙卯，四時不忒；景初壬辰，晦無差光；元嘉庚辰，朔無錯景：豈非承天者乎？沖之苟存甲子，可謂為合以求天也。}
\Or{\AtKey{oP13}}{\hyperlink{eP13}{\color{Ochre}13}}{沖之又令日月五緯、交會遲疾，悉以上元為始。臣法興議：夫交會之元，則食既可求；遲疾之際，非凡夫所測。昔賈逵略見其差，劉洪粗著其術，至於疏密之數，莫究其極。且五緯所居，有時盈縮，即如歲星在軫，見超七辰，術家既追算以會今，則往之與來，斷可知矣。《景初》所以紀首置差、《元嘉》兼又各設後元者，其並省功於實用，不虛推以為煩也。沖之既違天於改易，又設法以遂情，愚謂此治曆之大過也。}
\Or{\AtKey{oP14}}{\hyperlink{eP14}{\color{Ochre}14}}{臣法興議：日有八行，各成一道；月有一道，離為九行。左交右疾，倍半相違，其一終之理，日數宜同。沖之通同與會周相覺九千四十，其陰陽七十九周有奇，遲疾不及一匝。此則當縮反盈，應損更益。」}
\Or{\AtKey{oP15}}{\hyperlink{eP15}{\color{Ochre}15}}{沖之隨法興所難辯折之曰：「臣少銳愚尚，專功數術，搜練古今，博采沈奧，唐篇夏典，莫不揆量，周正漢朔，咸加該驗，罄策籌之思，究疏密之辨。至若立員舊誤，張衡述而弗改；漢時斛銘，劉歆詭謬其數：此則算氏之劇疵也。《乾象》之弦望定數，《景初》之交度周日，匪謂測候不精，遂乃乘除翻謬：斯又曆家之甚失也。及鄭玄、闞澤、王蕃、劉徽，並綜數藝，而每多疏舛。臣昔以暇日，撰正眾謬，理據炳然，易可詳密：此臣以俯信偏識，不虛推古人者也。按何承天曆，二至先天，閏移一月，五星見伏，或違四旬，列差妄設，當益反損，皆前術之乖遠，臣曆所改定也。既沿波以討其源，刪滯以暢其要，能使躔次上通，晷管下合，反以譏詆，不其惜乎！尋法興所議六條，並不造理難之關楗。謹陳其目：其一，日度歲差，前法所略，臣據經史辨正此數，而法興設難，徵引《詩》、《書》，三事皆謬；其二，臣校晷景，改舊章法，法興立難，不能有詰，直云『恐非淺慮所可穿鑿』；其三，次改方移，臣無此法，求術意誤，橫生嫌貶；其四，曆上元年甲子，術體明整，則苟合可疑；其五，臣之曆七曜咸始上元，無隙可乘，復云『非凡夫所測』；其六，遲疾陰陽，法興所未解，誤謂兩率日數宜同。凡此眾條，或援謬目譏，或空加抑絕，未聞折正之談、厭心之論也。謹隨詰洗釋，依源徵對，仰照天暉，敢罄管穴。}
\Or{\AtKey{oP16}}{\hyperlink{eP16}{\color{Ochre}16}}{法興議曰：『夫二至發斂，南北之極，日有恒度，而宿無改位。故古曆冬至，皆在建星。』}
\Or{\AtKey{oP17}}{\hyperlink{eP17}{\color{Ochre}17}}{沖之曰：周、漢之際，疇人喪業，曲技競設，圖緯寔繁，或借號帝王以崇其大，或假名聖賢以神其說。是以讖記多虛，桓譚知其矯妄；古曆舛雜，杜預疑其非直。按《五紀論》，《黃帝曆》有四法，《顓頊》、《夏》、《周》並有二術，詭異紛然，則孰識其正？此古曆可疑之據一也。《夏曆》七曜西行，特違眾法，劉向以為後人所造：此可疑之據二也。《殷曆》日法九百四十，而《乾鑿度》云《殷曆》以八十一為日法，若《易緯》非差，《殷曆》必妄：此可疑之據三也。《顓頊曆》元歲在乙卯，而《命曆序》云此術設元歲在甲寅：此可疑之據四也。《春秋》書食有日朔者凡二十六，其所據曆，非周則魯；以《周曆》考之，檢其朔日，失二十五，《魯曆》校之，又失十三；二曆並乖，則必有一偽：此可疑之據五也。古之六術，並同《四分》；《四分》之法，久則後天，以食檢之，經三百年，輒差一日。古曆課今，其甚疎者，朔後天過二日有餘。以此推之，古術之作，皆在漢初周末，理不得遠；且卻校《春秋》，朔並先天，此則非三代以前之明徵矣：此可疑之據六也。尋《律曆志》，前漢冬至日在斗、牛之際，度在建星，其勢相隣。自非帝者有造，則儀漏或闕，豈能窮密盡微，纖毫不失？建星之說，未足證矣。}
\Or{\AtKey{oP18}}{\hyperlink{eP18}{\color{Ochre}18}}{法興議曰：『戰國橫騖，史官喪紀；爰及漢初，格候莫審，後雜覘知在南斗二十二度，元和所用，即與古曆相符也；逮至景初，終無毫忒。』}
\Or{\AtKey{oP19}}{\hyperlink{eP19}{\color{Ochre}19}}{沖之曰：古術訛雜，其詳闕聞。乙卯之曆，秦代所用，必有効於當時，故其言可徵也。漢武改創，檢課詳備，正儀審漏，事在前史，測星辨度，理無乖遠。今議者所是不實，見所非徒為虛妄；辨彼駭此，既非通談，運今背古，所誣誠多，偏據一說，未若兼今之為長也。《景初》之法，實錯五緯，今則在衝；□至曩已移日，蓋略治朔望，無事檢候，是以晷漏昏明，並即元和，二分異景，尚不知革，日度微差，宜其謬矣。}
\Or{\AtKey{oP20}}{\hyperlink{eP20}{\color{Ochre}20}}{法興議曰：『《書》云：「日短星昴，以正仲冬。」直以月推四仲，則中宿常在衛陽，羲、和所以正時，取其萬代不易也。沖之以為唐代冬至，日在今宿之左五十許度，遂虛加度分，空撤天路。』}
\Or{\AtKey{oP21}}{\hyperlink{eP21}{\color{Ochre}21}}{沖之曰：《書》以四星昏中審分至者，據人君南面而言也；且南北之正，其詳易准，流見之勢，中天為極，先儒注述，其義僉同。而法興以為《書》說四星皆在衛陽之位，自在巳地，進失向方，退非始見，迂迴經文以就所執，違訓詭情，此則甚矣。捨午稱巳，午上非無星也；必據中宿，餘宿豈復不足以正時？若謂舉中語兼七列者，觜、參尚隱，則不得言；昴星雖見，當云伏矣；奎、婁已見，復不得言伏。見〔缺〕不得以為辭，則名將何附？若中宿之通非允當寔，謹檢經旨，直云『星昴』，不自『衛陽』；衛陽無自顯之義，此談何因而立？苟理無所依，則可愚辭成說，曾泉、桑野，皆為明證，分至之辨，竟在何日？循復再三，竊深歎息。}
\Or{\AtKey{oP22}}{\hyperlink{eP22}{\color{Ochre}22}}{法興議曰：『其置法所在，近違半次，則四十五年九月率移一度。』}
\Or{\AtKey{oP23}}{\hyperlink{eP23}{\color{Ochre}23}}{沖之曰：元和日度，法興所是，唯徵古曆在建星；以今考之，臣法冬至亦在此宿。斗二十二，了無顯證，而虛貶臣曆乖差半次，此愚情之所駭也。又年數之餘有十一月，而議云九月，涉數每乖，皆此類也。月盈則食，必在日衝，以檢日則宿度可辨。請據效以課疏密：按太史註紀，元嘉十三年十二月十六日中夜，月蝕盡，在鬼四度，以衝計之，日當在牛六；依法興議，曰在女七。又十四年五月十五日丁夜，月蝕盡，在斗二十六度，以衝計之，日當在井三十；依法興議，曰日在柳二。又二十八年八月十五日丁夜，月蝕，在奎十一度，以衝計之，日當在角二；依法興議，曰日在角十二。又大明三年九月十五日乙夜，月蝕盡，在胃宿之末，以衝計之，日當在氐十二；依法興議，曰日在心二。凡此四蝕，皆與臣法符同，纖毫不爽；而法興所據，頓差十度，違衝移宿，顯然易覩。故知天數漸差，則當式遵以為典；事驗昭晢，豈得信古而疑今？}
\Or{\AtKey{oP24}}{\hyperlink{eP24}{\color{Ochre}24}}{法興議曰：『在《詩》，「七月流火」，此夏正建申之時也；「定之方中」，又小雪之節也。若冬至審差，則豳公火流，晷長一尺五寸；楚宮之作，晝漏五十三刻：此詭之甚也。』}
\Or{\AtKey{oP25}}{\hyperlink{eP25}{\color{Ochre}25}}{沖之曰：臣按此議，三條皆謬。《詩》稱『流火』，蓋略舉西移之中，以為驚寒之候；『流』之為言，非始動之辭也。就如始說，冬至日度在斗二十二，則火星之中，當在大暑之前，豈隣建申之限？此專自攻糾，非謂矯失。《夏小正》：『五月昏，大火中。』此復在衛陽之地乎？又謂臣所立法，楚宮之作在九月初。按《詩》傳、箋皆謂『定之方中』者，室、辟昏中，形四方也；然則中天之正，當在室之八度。臣曆推之，元年立冬後四日，此度昏中，乃自十月之初，又非寒露之日也。議者之意，蓋誤以周世為堯時，度差五十，故致此謬。小雪之節，自信之談，非有明文可據也。}
\Or{\AtKey{oP26}}{\hyperlink{eP26}{\color{Ochre}26}}{法興議曰：『仲尼曰：「丘聞之，火伏而後蟄者畢；今火猶西流，司曆過也。」就如沖之所誤，則星無定次，卦有差方，名號之正，古今必殊，典誥之音，時不通軌。堯之開閉，今成建除；今之壽星，乃周之鶉尾也；即時東壁，已非玄武；軫星頓屬蒼龍。誣天背經，乃至於此！』}
\Or{\AtKey{oP27}}{\hyperlink{eP27}{\color{Ochre}27}}{沖之曰：臣以為辰極居中，而列曜貞觀；羣像殊體，而陰陽區別。故羽介咸陳，則水火有位；蒼素齊設，則東西可準：非以日之所在，定其名號也。何以明之？夫陽爻初九，氣始正北，玄武七列，虛當子位。若圓儀辨方，以日為主，冬至所舍，當在玄枵；而今之南極，乃處東維，違體失中，其義何附？若南北以冬夏稟稱，則卯酉以生殺定號，豈得春躔義方、秋麗仁域？名舛理乖，若此之反哉！因茲以言，固知天以列宿分方，而不在於四時；景緯環序，日不獨守故轍矣。至於中星見伏，記籍每以審時者，蓋以曆數難詳，而天驗易顯，各據一代所合，以為簡易之政也。亦猶夏禮未通商典，濩容豈襲韶節？誠天人之道同，差則藝之興，因代而推移矣。月位稱建，諒以氣之所本，名隨實著，非謂斗杓所指；近校漢時，已差半次，審斗節時，其效安在？或義非經訓，依以成說，將緯候多詭，偽辭間設乎？次隨方名，義合宿體，分至雖遷，而厥位不改，豈謂龍火貿處、金水亂列？名號乖殊之譏，抑未詳究。至如壁非玄武、軫屬蒼龍，瞻度察晷，實效咸然；《元嘉曆法》，壽星之初，亦在翼限，參校晉注，顯驗甚眾。天數差移，百有餘載，議者誠能馳辭騁辯，令南極非冬至、望不在衝，則此談乃可守耳；若使日遷次留，則無事屢嫌，乃臣曆之良證，非難者所宜列也。尋臣所執，必據經史，遠考唐典，近徵漢籍，讖記碎言，不敢依述，竊謂循經之論也；月蝕檢日度，事驗昭著，史注詳論，文存禁閣，斯又稽天之說也。《堯典》四星，並在衛陽，今之日度，遠準元和：誣背之誚，寔此之謂。}
\Or{\AtKey{oP28}}{\hyperlink{eP28}{\color{Ochre}28}}{法興議曰：『夫日有緩急，故斗有闊狹。古人制章，立為中格，年積十九，常有七閏，晷或盈虛，此不可革。沖之削閏壞章，倍減餘數，則一百三十九年二月，於四分之科頓少一日；七千四百二十九年，輒失一閏。夫日少則先時，閏失則事悖。竊聞時以作事，事以厚生，此乃生民之所本，曆數之所先；愚恐非沖之淺慮，妄可穿鑿。』}
\Or{\AtKey{oP29}}{\hyperlink{eP29}{\color{Ochre}29}}{沖之曰：按《後漢書》及《乾象》說，《四分曆法》雖分章設部剏自元和，而晷儀眾數定於嘉平三年。《四分志》：立冬中影長一丈，立春中影九尺六寸。尋冬至南極，日晷最長，二氣去至日數既同，則中影應等；而前長後短，頓差四寸，此曆景冬至後天之驗也。二氣中影，日差九分半弱，進退均調，略無盈縮；以率計之，二氣各退二日十二刻，則晷影之數，立冬更短，立春更長，並差二寸，二氣中影俱長九尺八寸矣，即立冬、立春之正日也。以此推之，曆置冬至，後天亦二日十二刻也。嘉平三年，時曆丁丑冬至，加時正在日中；以二日十二刻減之，天定以乙亥冬至，加時在夜半後三十八刻。又臣測景曆紀，躬辨分寸，銅表堅剛，暴潤不動，光晷明潔，纖毫畫然。據大明五年十月十日，影一丈七寸七分半；十一月二十五日，一丈八寸一分太；二十六日，一丈七寸五分彊。折取其中，則中天冬至，應在十一月三日。求其蚤晚：令後二日影相減，則一日差率也，倍之為法；前二日減，以百刻乘之為實；以法除實，得冬至加時在夜半後三十一刻，在《元嘉曆》後一日，天數之正也。量檢竟年，則數減均同；異歲相課，則遠近應率。臣因此驗，考正章法。今以臣曆推之，刻如前，竊謂至密，永為定式。}
\Or{\AtKey{oP30}}{\hyperlink{eP30}{\color{Ochre}30}}{尋古曆法，並同《四分》；《四分》之數，久則後天，經三百年，朔差一日。是以漢載四百，食率在晦；魏代已來，遂革斯法，世莫之非者，誠有效於天也。章歲十九，其疏尤甚，同出前術，非見經典。而議云此法自古，數不可移；若古法雖疏，永當循用，謬論誠立，則法興復欲施《四分》於當今矣，理容然乎？臣所未譬也。若謂今所革剏，違舛失衷者，未聞顯據有以矯奪臣法也。《元嘉曆術》減閏餘二，直以襲舊分麤，故進退未合；至於棄盈求正，非為乖理。就如議意，率不可易，則分無增損，承天置法，復為違謬，節氣蚤晚，當循《景初》，二至差三日，曾不覺其非，橫謂臣曆為失；知日少之先時，未悟增月之甚惑也。誠未覩天驗，豈測曆數之要？生民之本，諒非率意所斷矣。又法興始云『窮識晷變，可以刊舊』，今復謂『晷數盈虛，不可為准』，互自違伐，罔識所依。若推步不得准，天功絕於心目，未詳曆紀何因而立？案《春秋》以來，千有餘載，以食檢朔，曾無差失，此則日行有恒之明徵也。且臣考影彌年，窮察毫微，課驗以前，合若符契。孟子以為『千歲之日至，可坐而知』，斯言實矣。日有緩急，未見其證，浮辭虛貶，竊非所懼。}
\Or{\AtKey{oP31}}{\hyperlink{eP31}{\color{Ochre}31}}{法興議曰：『沖之既云冬至歲差，又謂虛為北中，捨形責影，未足為迷。何者？凡在天非日不明，居地以斗而辨。借令冬至在虛，則黃道彌遠，東北當為黃鍾之宮，室、壁應屬玄枵之位，虛宿豈得復為北中乎？曲使分至屢遷，而星次不改，招搖易繩，而律呂仍往，則七政不以璣衡致齊，建時亦非攝提所紀，不知五行何居，六屬安託？』}
\Or{\AtKey{oP32}}{\hyperlink{eP32}{\color{Ochre}32}}{沖之曰：此條所嫌，前牒已詳。次改方移、虛非中位，繁稱廣證，自構紛惑，皆議者所謬誤，非臣法之違設也。七政致齊，寔謂天儀，鄭、王唱述，厥訓明允；雖有異說，蓋非實義。}
\Or{\AtKey{oP33}}{\hyperlink{eP33}{\color{Ochre}33}}{法興議曰：『夫置元設紀，各有所尚，或據文於圖讖，或取効於當時。沖之云：「羣氏糾紛，莫審其會。」昔黃帝辛卯，日月不過；顓頊乙卯，四時不忒；景初壬辰，晦無差光；元嘉庚辰，朔無錯景：豈非承天者乎？沖之苟存甲子，可謂為合以求天也。』}
\Or{\AtKey{oP34}}{\hyperlink{eP34}{\color{Ochre}34}}{沖之曰：夫曆存効密，不容殊尚；合讖乖說，訓義非所取，雖驗當時，不能通遠，又臣所未安也。元值始名，體明理正。未詳辛卯之說何依？古術詭謬，事在前牒，溺名喪實，殆非索隱之謂也。若以曆合一時，理無久用，元在所會，非有定歲者，今以効明之：夏、殷以前，載籍淪逸；《春秋》、漢史，咸書日蝕正朔，詳審顯然可徵。以臣曆檢之，數皆協同，誠無虛設；循密而至，千載無殊，則雖遠可知矣。備閱曩法，疎越寔多，或朔差三日、氣移七辰，未聞可以下通於今者也。元在乙丑，前說以為非正；今值甲子，議者復疑其苟合。無名之歲，自昔無之，則推先者將何從乎？曆紀之作，幾於息矣！夫為合必有不合，願聞顯據，以覈理實。}
\Or{\AtKey{oP35}}{\hyperlink{eP35}{\color{Ochre}35}}{法興曰：『夫交會之元，則蝕既可求；遲疾之際，非凡夫所測。昔賈逵略見其差，劉洪粗著其術，至於疏密之數，莫究其極。且五緯所居，有時盈縮，即如歲星在軫，見超七辰，術家既追算以會今，則往之與來，斷可知矣。《景初》所以紀首置差、《元嘉》兼又各設後元者，其並省功於實用，不虛推以為煩也。沖之既違天於改易，又設法以遂情，愚謂此治曆之大過也。』}
\Or{\AtKey{oP36}}{\hyperlink{eP36}{\color{Ochre}36}}{沖之曰：遲疾之率，非出神怪，有形可檢，有數可推；劉、賈能述，則可累功以求密矣。議又云：『五緯所居，有時盈縮，歲星在軫，見超七辰。』謂應年移一辰也。案歲星之運，年恒過次，行天七匝，輒超一位。代以求之，曆凡十法，並合一時，此數咸同，史注所記，天驗又符。此則盈次之行，自其定准，非為衍度濫徙，頓過其衝也。若審由盈縮，豈得常疾無遲？夫甄耀測象者，必料分析度，考往驗來，准以實見，據以經史。曲辯碎說，類多浮詭，甘、石之書，互為矛盾。今以一句之經，誣一字之謬，堅執偏論，以罔正理，此愚情之所未厭也。算自近始，眾法可同；但《景初》之二差、承天之元，寔以奇偶不協，故數無盡同，為遺前設後，以從省易。夫建言倡論，豈尚矯異？蓋令實以文顯，言勢可極也。稽元曩歲，羣數咸始，斯誠術體，理不可容譏，而譏者以為過謬之大者。然則《元嘉》置元，雖七率舛陳，而猶紀協甲子、氣朔俱終，此又過謬之小者也；必當虛立上元，假稱曆始，歲違名初，日避辰首，閏餘、朔分、月緯七率，並不得有盡，乃為允衷之製乎？設法情寔，謂意之所安；改易違天，未覩理之譏者也。}
\Or{\AtKey{oP37}}{\hyperlink{eP37}{\color{Ochre}37}}{法興曰：『日有八行，合成一道；月有一道，離為九行。左交右疾，倍半相違，其一終之理，日數宜同。沖之通同與會周相覺九千四十，其陰陽七十九周有奇，遲疾不及一匝。此則當縮反盈，應損更益。』}
\Or{\AtKey{oP38}}{\hyperlink{eP38}{\color{Ochre}38}}{沖之曰：此議雖游漫無據，然言迹可檢。按以日八行譬月九道，此為月行之軌當循一轍，環匝於天，理無差動也。然則交會之際，當有定所，豈容或斗或牛？同麗一度，去極應等，安得南北無常？若日月非例，則八行之說是衍文邪？『左交右疾』，語甚未分：為交與疾對？為舍交即疾？若舍交即疾，即交在平率，入曆七日及二十一日是也；值交蝕既，當在盈縮之極，豈得損益或多或少？若交與疾對，則在交之衝，當為遲疾之始，豈得入曆或深或淺？『倍半相違』，新故所同，復標此句，欲以何明？臣覽曆書，古今略備，至如此說，所未前聞，遠乖舊準，近背天數，求之愚情，竊所深惑。尋遲疾、陰陽不相生，故交會加時，進退無常，昔術著之久矣，前儒言之詳矣；而法興云『日數同』，竊謂議者未曉此意，乖謬自著，無假驟辯。既云『盈縮失衷』，復不備記其數，或自嫌所執，故汎略其說乎？又以全為率，當互因其分；法興所列二數皆誤，或以八十為七十九，『當縮反盈，應損更益』，此條之謂矣。總檢其議，豈但臣曆不密，又謂何承天法乖謬彌甚；若臣曆宜棄，則承天術益不可用。法興所見既審，則應革剏：至非景極，望非日衝，凡諸新說，必有妙辯乎！」}
\Or{\AtKey{oP39}}{\hyperlink{eP39}{\color{Ochre}39}}{時法興為世祖所寵，天下畏其權，既立異議，論者皆附之。唯中書舍人巢尚之是沖之之術，執據宜用。上愛奇慕古，欲用沖之新法，時大明八年也，故須明年改元，因此改曆；未及施用，而宮車晏駕也。}
\Or{\AtKey{oP40}}{\hyperlink{eP40}{\color{Ochre}40}}{《宋書卷十三考證》：「求次月加大餘二十九」：加，監本誤作如，今改正。「元法五十九萬二千三百六十五」：二千，監本誤作三千，今改正。謹案：第四十七頁後三行「直以月推四仲」，諸本推訛維，據下文改。第四十八頁前三行「卦有差方」，刊本卦訛封，據監本、毛本改。第五十一頁前四行「臣之曆」，刊本之訛其，按上下文義改。}
\Or{\AtKey{oR41}}{\hyperlink{eR41}{\color{Ochre}41}}{古之九數，圓周率三，圓徑率一，其術疏舛。自劉歆、張衡、劉徽、王蕃、皮延宗之徒，各設新率，未臻折衷。宋末，南徐州從事史祖沖之，更開密法，以圓徑一億為一丈，圓周盈數三丈一尺四寸一分五釐九毫二秒七忽，朒數三丈一尺四寸一分五釐九毫二秒六忽，正數在盈朒二限之間。密率，圓徑一百一十三，圓周三百五十五。約率，圓徑七，周二十二。又設開差冪，開差立，兼以正圓參之。指要精密，算氏之最者也。所著之書，名為《綴術》，學官莫能究其深奧，是故廢而不理。}
\Or{\AtKey{oR42}}{\hyperlink{eR42}{\color{Ochre}42}}{祖沖之字文遠，范陽薊人也。祖昌，宋大匠卿。父朔之，奉朝請。沖之少稽古，有機思。宋孝武使直華林學省，賜宅宇車服。解褐南徐州迎從事，公府參軍。宋元嘉中，用何承天所制曆，比古十一家為密，沖之以為尚疏，乃更造新法。上表曰……}
\Or{\AtKey{oR43}}{\hyperlink{eR43}{\color{Ochre}43}}{事奏。孝武令朝士善曆者難之，不能屈。會帝崩，不施行。出為婁縣令，轉謁者僕射。}
\Or{\AtKey{oR44}}{\hyperlink{eR44}{\color{Ochre}44}}{初，宋武平關中，得姚興指南車，有外形而無機巧，每行，使人於內轉之。昇明中，太祖輔政，使沖之追修古法。沖之改造銅機，圓轉不窮，而司方如一，馬鈞以來未有也。時有北人索馭驎者，亦云能造指南車，太祖使與沖之各造，使於樂遊苑對共校試，而頗有差僻，乃毀焚之。永明中，竟陵王子良好古，沖之造欹器獻之。}
\Or{\AtKey{oR45}}{\hyperlink{eR45}{\color{Ochre}45}}{文惠太子在東宮，見沖之曆法，啟世祖施行，文惠尋薨，事又寢。轉長水校尉，領本職。沖之造《安邊論》，欲開屯田，廣農殖。建武中，明帝使沖之巡行四方，興造大業，可以利百姓者，會連有軍事，事竟不行。}
\Or{\AtKey{oR46}}{\hyperlink{eR46}{\color{Ochre}46}}{沖之解鍾律，博塞當時獨絕，莫能對者。以諸葛亮有木牛流馬，乃造一器，不因風水，施機自運，不勞人力。又造千里船，於新亭江試之，日行百餘里。於樂遊苑造水碓磨，世祖親自臨視。又特善算。永元二年，沖之卒，年七十二。著《易》《老》《莊》義，釋《論語》《孝經》，注《九章》，造《綴述》數十篇。}
\Or{\AtKey{oR47}}{\hyperlink{eR47}{\color{Ochre}47}}{子暅之。暅之字景爍，少傳家業，究極精微，亦有巧思。入神之妙，般、倕無以過也。當其詣微之時，雷霆不能入。嘗行遇僕射徐勉，以頭觸之，勉呼乃悟。父所改何承天曆時尚未行，梁天監初，暅之更修之，於是始行焉。位至太舟卿。}
\Or{\AtKey{oR48}}{\hyperlink{eR48}{\color{Ochre}48}}{梁初因齊，用宋《元嘉曆》。天監三年下詔定曆，員外散騎侍郎祖暅奏曰：「臣先在晉已來，世居此職。仰尋黃帝至今十二代，曆元不同，周天、斗分，疏密亦異，當代用之，各垂一法。宋大明中，臣先人考古法，以為正曆，垂之於後，事皆符驗，不可改張。」八年，暅又上疏論之。詔使太史令將匠道秀等，候新舊二曆氣朔、交會及七曜行度，起八年十一月，訖九年七月，新曆密，舊曆疏。暅乃奏稱：「史官今所用何承天曆，稍與天乖，緯緒參差，不可承案。被詔付靈臺，與新曆對課疏密，前期百日，並又再申。始自去冬，終於今朔，得失之效，並已月別啟聞。夫七曜運行，理數深妙，一失其源，則歲積彌爽。所上脫可施用，宜在來正。」至九年正月，用祖沖之所造《甲子元曆》頒朔。至大同十年，制詔更造新曆，以甲子為元，六百一十九為章歲，一千五百三十六為日法，一百八十三年冬至差一度，月朔以遲疾定其小餘，有三大二小。未及施用而遭侯景亂，遂寢。陳氏因梁，亦用祖沖之曆，更無所創改。}

\Ptitle{readings}{Readings}{AFTER THE TEXT}{Readings}{}{校勘}
\Full{Where the witnesses of the text differ in words, and where the text has a slip that the English corrects. First what stands in our Chinese text, then what others have or what is right.}
\Rdg{eP01}{1}{\SA{上表曰：「古曆疎舛}}{Book of Southern Qi, before these words: \SA{臣博訪前墳，遠稽昔典，五帝躔次，三王交分，《春秋》朔氣，《紀年》薄蝕，談、遷載述，彪、固列志，魏世注歷，晉代《起居》，探異今古，觀要華戎。書契以降，二千餘稔，日月離會之徵，星度疏密之驗，專功耽思，咸可得而言也。加以親量圭尺，躬察儀漏，目盡毫氂，心窮籌筴，考課推移，又曲備其詳矣。然而}}{The Book of Song shortens the opening of the memorial.}
\Rdg{eP01}{1}{\SA{莫審其要}}{Book of Southern Qi: \SA{莫審其會}}{Dai Faxing also quotes the sentence with \SA{會}, “conjunction” (passages 12 and 33), so that \SA{會} is probably what Zu wrote.}
\Rdg{eP01}{1}{\SA{分至乖失}}{Book of Southern Qi: \SA{分至失實}}{The sense is the same.}
\Rdg{eP01}{1}{\SA{逮在昌運}}{Book of Southern Qi: \SA{詢逮在運}}{Our text is clear.}
\Rdg{eP02}{2}{\SA{改者：其一}}{The modern punctuated text and the Book of Southern Qi: \SA{改易者}}{The sense is the same.}
\Rdg{eP03}{3}{\SA{唐代}}{Book of Southern Qi: \SA{唐世}}{\SA{代} replaces \SA{世}, which was avoided under the Tang because it stood in an emperor’s name.}
\Rdg{eP03}{3}{\SA{姜岌}}{Copy for the Chizaotang: \SA{姜炭}}{The name of the astronomer; the copy of the Wenyuan Pavilion and the Book of Southern Qi have it right.}
\Rdg{eP03}{3}{\SA{漸與曆舛}}{Book of Southern Qi: \SA{漸與舛訛}}{Our text says what the lodge positions disagree with.}
\Rdg{eP03}{3}{\SA{輒應改制}}{Book of Southern Qi: \SA{輙應改易}}{The sense is the same.}
\Rdg{eP03}{3}{\SA{冬至日在斗二十二}}{The modern punctuated text corrects, here and in passages 9, 18, 23, and 25: \SA{二十一}}{The treatise of the Later Han has 21¼. Both manuscripts have 22 in all five places, and so has the Book of Southern Qi; the English keeps it.}
\Rdg{eP04}{4}{\SA{斗氣之端}}{Book of Southern Qi: \SA{升氣之端}}{The English follows \SA{升氣}, “the rising qi”: at the winter solstice the yang begins to rise, and the two characters are easily confused.}
\Rdg{eP04}{4}{\SA{而《景初曆》交會遲疾，亦置紀差，裁合朔氣而已}}{Book of Southern Qi: \SA{而《景初曆》交會遲疾，元首有差；又承天法，日月五星，各自有元，交會遲疾，亦竝置差，裁得朔氣合而已}}{A clause on He Chengtian seems to be lost in the Book of Song; it is translated in the note.}
\Rdg{eP04}{4}{\SA{條序紛互}}{Book of Southern Qi: \SA{條序紛錯}}{The sense is the same.}
\Rdg{eP04}{4}{\SA{日月五緯}}{Copy of the Wenyuan Pavilion: \SA{日月五絛}}{A slip of the copyist; \SA{五緯} are the five planets.}
\Rdg{eP04}{4}{\SA{則合璧之曜，信而有徵；連珠之暉，於是乎在}}{Not in the Book of Southern Qi; the copy of the Wenyuan Pavilion has \SA{合堡} for \SA{合璧}}{The jade disks and the pearls belong together as an image for the epoch.}
\Rdg{eP04}{4}{\SA{羣流共源，寔精古法}}{Book of Southern Qi: \SA{羣流共源，庶無乖誤}}{There the sentence ends: “so that there may be no error.”}
\Rdg{eP05}{5}{\SA{深練始終，大存整密}}{Book of Southern Qi: \SA{綜覈始終，大存緩密}}{\SA{緩密}, “loose and close,” gives a weaker sense beside the praise of exact fractions.}
\Rdg{eP05}{5}{\SA{非細不密}}{Book of Southern Qi: \SA{非不細密}}{Our text gives the reason for the large denominators: without fine fractions no exactness.}
\Rdg{eP05}{5}{\SA{非為思而莫悟、知而不改也}}{Book of Southern Qi: \SA{非爲思而莫知，悟而弗改也}}{The sense is the same.}
\Rdg{eP05}{5}{\SA{竊恐讚有然否}\ldots{}\ldots{}\SA{仰希葵藿之照}}{Not in the Book of Southern Qi}{}
\Rdg{eP05}{5}{\SA{每崇遠而隨近}}{All copies of the Book of Song have \SA{隨}}{The sense asks for a word like “to slight,” perhaps \SA{墮} or \SA{鄙}; the English translates the sense.}
\Rdg{eP05}{5}{\SA{庶陳錙銖，少增盛典}}{Not in the Book of Southern Qi}{}
\Rdg{eP06}{6}{\SA{元法，五十九萬二千三百六十五}}{Print of the Imperial Academy: \SA{五十九萬三千三百六十五}}{Calculation confirms 592,365, which is 15 times 39,491.}
\Rdg{eP06}{6}{\SA{行分法，二十二}}{Copy of the Wenyuan Pavilion: \SA{行法分，二十二}}{Both have 22, and calculation requires 23 (\SA{二十三}), since 23 times 1,717 is 39,491; the English has 23.}
\Rdg{eS02}{6.2}{\SA{餘滿日法}}{\SA{小餘滿日法}}{Both manuscripts leave out \SA{小}. The modern edition (the text on Chinese Wikisource) adds it. The sense is the same: the Lesser Remainder.}
\Rdg{eS08}{6.8}{\SA{微分滿月法從度}}{\SA{從度餘}}{Both manuscripts leave out \SA{餘}. 116,321 minute parts make one part of the du remainder (1/39,491 du) and not a whole du. The modern edition and the calculation agree.}
\Rdg{eS08}{6.8}{\SA{入虛去度也}}{\SA{入虛去度分也}}{Both manuscripts leave out \SA{分}. Only the fraction of a du (6 motion-fractions, 147 sub-fractions) is taken out at Xu, as in the rule for the Sun. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{四日：盈五百五萬八千三百}}{\SA{五百五萬八千二百八}}{5,058,300, right 5,058,208. The first column gives the number to the last digit. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{五日：十三（二十一）}}{\SA{二十二}}{13 du 21, right 22: the Difference Divisor 5,066 and the accumulated parts of day 6 ask for it. The modern edition has it so, after one old printing.}
\Rdg{eS09}{6.9}{\SA{七日：盈七百七十七萬二千一百一十一}}{\SA{七百七十七萬二千七百一十}}{7,772,111, right 7,772,710. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{十三日：盈三百九萬三百三}}{modern edition \SA{三百二}}{3,090,303 of both manuscripts is right; the modern text has 3,090,302.}
\Rdg{eS09}{6.9}{\SA{十七日：縮三百八十七萬五十四}}{\SA{三百八十七萬五百一十四}}{3,870,054, right 3,870,514. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{十八日：縮五百三十一萬九千三百八十五}}{\SA{五百三十萬九千三百八十五}}{5,319,385, right 5,309,385. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{二十日：（缺）}}{\SA{四千七百九}}{Both manuscripts leave the number out. 13·391 + 1·17 − 391 = 4,709. The modern edition has it so, after one old printing.}
\Rdg{eS09}{6.9}{\SA{二十四日：縮六百九十萬一千四百九十五}}{\SA{六百九十一萬一千四百九十五}}{6,901,495, right 6,911,495: 7,615,440 less the change of the day, 703,945, is 6,911,495, and less 1,038,760 it gives 5,872,735 on the next day, as the manuscripts have. The modern edition keeps the wrong number and says nothing about it.}
\Rdg{eS09}{6.9}{\SA{二十五日：十四（十六）}}{\SA{六}}{14 du 16, right 6: Difference Divisor 5,185 = 14·391 + 6·17 − 391. The modern edition has it so.}
\Rdg{eS09}{6.9}{\SA{二十八日：五千三百三十一}}{\SA{五千三百二十一}}{5,331, right 5,321 = 14·391 + 14·17 − 391. The modern edition has it so, after one old printing.}
\Rdg{eS11}{6.11}{\SA{求日所在定度}}{\SA{求月所在定度}}{Both manuscripts and the modern edition have \SA{日}, the Sun. The rule uses the table of the Moon and gives the place of the Moon; the system has no such table for the Sun.}
\Rdg{eS13}{6.13}{\SA{各去之}}{\SA{滿去之}}{Both manuscripts have \SA{各}, “each.” Needed is “if it fills [the number], cast it out.” The modern edition has it so.}
\Rdg{eS17}{6.17}{\SA{得二者為少弱，以并太為一辰弱}}{\SA{以并少為半弱，并半為太弱，并太為一辰弱}}{Two steps have dropped out in both manuscripts. The same rule stands in full in the Yuanjia system, earlier in the same chapter.}
\Rdg{eS19}{6.19}{\SA{小寒、大雪：一丈二尺四寸（三分）}}{modern text of \SA{大雪}: \SA{一丈二尺四寸}}{Both manuscripts have the 3 fen in both lines; the modern text has lost them at \SA{大雪}.}
\Rdg{eS19}{6.19}{\SA{大寒、小雪：二百八十（六）}}{modern edition \SA{五}}{280 du 6 is right: the formula gives 280 du 5.56. The modern edition makes the two star columns add up to 366 du 6 in every line; the exact sum is 366 du 6.09, and each star is rounded for itself.}
\Rdg{eS19}{6.19}{\SA{雨水：二百七十三（十）}}{\SA{七}}{273 du 10, right 7, as both manuscripts have it at \SA{霜降}; the formula gives 6.50. The modern edition changes it to 6, for the reason given above.}
\Rdg{eS19}{6.19}{\SA{霜降：二百七十三（七）}}{modern edition \SA{六}}{273 du 7 of both manuscripts is right (6.50).}
\Rdg{eS19}{6.19}{\SA{驚蟄：九十七}}{\SA{九十七（九）}}{Both manuscripts leave out the 9; at \SA{寒露} they have it. The modern edition has it so.}
\Rdg{eS19}{6.19}{\SA{清明：百六（二十）}}{\SA{二十一}}{106 du 20, right 21, as at \SA{白露} (formula 20.70). The modern edition has it so.}
\Rdg{eS19}{6.19}{\SA{穀雨：百一十一（二）}}{\SA{三}}{111 du 2, right 3, as at \SA{處暑} (formula 2.57). The modern edition has it so.}
\Rdg{eS19}{6.19}{\SA{穀雨、處暑：二百五十四（四）}}{\SA{二百五十五（四）}}{254 du 4, right 255 du 4: the formula gives 255 du 3.51. The modern edition has 255 du 3; the 3 comes from its rule about the sum.}
\Rdg{eS19}{6.19}{\SA{立冬：八十九（二）}}{\SA{三}}{89 du 2, right 3, as at \SA{立春} (formula 3.13). The modern edition has it so.}
\Rdg{eS19}{6.19}{\SA{小雪：一丈一尺一寸}}{\SA{一丈一尺二寸}}{1 zhang 1 chi 1 cun, right 2 cun: the table is the same on both sides of the solstice, and \SA{大寒} has 2 cun. The modern edition has it so.}
\Rdg{eS19}{6.19}{\SA{小雪：五十三（二）}}{\SA{三}}{53.2, right 53.3: day and night make 100 ke, and the day has 46.7. The modern edition has it so.}
\Rdg{eS20}{6.20}{\SA{各以度數如夜半日所在}}{\SA{加}}{Both manuscripts have \SA{如}, “like.” The numbers have to be added. The characters are similar; the notes at the end of the chapter report the same slip in another place. The modern edition has it so.}
\Rdg{eS23}{6.23}{\SA{以術伏日及餘}}{\SA{術以伏日及餘}}{The two characters are turned round in both manuscripts; the next rule has them in the right order. The modern edition has it so.}
\Rdg{eS24}{6.24}{\SA{伏不盡度}}{\SA{伏不書度}}{\SA{盡}, “complete,” for \SA{書}, “write.” The Yuanjia system, earlier in the same chapter, has \SA{伏不書度}. The modern edition has it so.}
\Rdg{eS26}{6.26}{\SA{日餘六百入}}{\SA{六百八}}{\SA{入}, “enter,” for \SA{八}, “eight.” Twice 608 is 1,216, the remainder of the full period. The modern edition has it so.}
\Rdg{eS26}{6.26}{\SA{退十六度十六}}{\SA{十六分}}{Both manuscripts leave out \SA{分}, “fractions.” 64·\Fr{6}{23} = 16 du 16 fractions. The modern edition has it so.}
\Rdg{eS28}{6.28}{\SA{留九日。遲，日行十六分}}{\SA{逆，日行十六分，九日}}{Both manuscripts and the modern edition have \SA{遲}, “slow,” and leave out the days. The text goes on “it goes back 6 du 6 fractions”: the planet is retrograde, and 9·\Fr{16}{23} = 6 du 6 fractions. Nine days are also missing in the sum of 291.}
\Rdg{eS28}{6.28}{\SA{從日遲}}{\SA{從，遲}}{\SA{日} is superfluous; it is not there in the passages on the other planets. The modern edition leaves it out.}
\Rdg{eS28}{6.28}{\SA{度餘二萬六千三百一十三。合}}{\SA{二萬六千三百一十二。一合}}{\SA{二一}, “two, one,” has run together into \SA{三}, “three.” 36,761 − 10,449 = 26,312. The modern edition has it so.}
\Rdg{eS29}{6.29}{\SA{留二日。遲，日行十一分}}{\SA{逆，日行十一分}}{The text goes on “it goes back 22 fractions.” The modern edition corrects it here, but not in the passage on Venus.}
\Rdg{eP08}{8}{\SA{五緯會始}}{Copy of the Wenyuan Pavilion: \SA{五締會始}}{A slip of the copyist.}
\Rdg{eP09}{9}{\SA{直以月推四仲}}{Older prints: \SA{直以月維四仲}}{Zu quotes the sentence with \SA{推} (passage 20).}
\Rdg{eP09}{9}{\SA{卦有差方}}{Palace print of 1739: \SA{封有差方}}{The prints of the Imperial Academy and of Mao have \SA{卦}, and so has Zu’s quotation (passage 26).}
\Rdg{eP09}{9}{\SA{萬世不易}}{In Zu’s quotation (passage 20): \SA{萬代不易}}{The change of \SA{世} to \SA{代} is made to avoid an emperor’s name; here the old word has remained.}
\Rdg{eP09}{9}{\SA{代不通軌}}{In Zu’s quotation (passage 26): \SA{時不通軌}}{The sense is the same.}
\Rdg{eP10}{10}{\SA{以此乃生人之大本}}{In Zu’s quotation (passage 28): \SA{此乃生民之所本}}{\SA{人} replaces \SA{民}, which was avoided for the same reason.}
\Rdg{eP10}{10}{\SA{晷或虛盈}}{In Zu’s quotation (passage 28): \SA{晷或盈虛}}{The sense is the same.}
\Rdg{eP13}{13}{\SA{劉洪粗著其術}}{Copy of the Wenyuan Pavilion: \SA{劉洪猶著其術}}{In Zu’s quotation (passage 35) both copies have \SA{粗}, “roughly.”}
\Rdg{eP13}{13}{\SA{見超七辰}}{Copy of the Wenyuan Pavilion: \SA{見超七晨}}{\SA{辰} is the station; \SA{晨}, “morning,” is a slip.}
\Rdg{eP14}{14}{\SA{日有八行，各成一道}}{In Zu’s quotation (passage 37): \SA{日有八行，合成一道}}{The English follows \SA{合}, “combining,” which the contrast with the Moon’s one path and nine tracks requires.}
\Rdg{eP14}{14}{\SA{沖之通同與會周}}{The modern punctuated text corrects: \SA{通周}}{\SA{通同} is a slip for \SA{通周}, the Anomalistic Circuit, here and in passage 37; the English has the right word.}
\Rdg{eP15}{15}{\SA{咸加該驗}}{Copy of the Wenyuan Pavilion: \SA{成加該驗}}{A slip of the copyist.}
\Rdg{eP15}{15}{\SA{漢時斛銘}}{Copy for the Chizaotang: \SA{漢時解銘}}{The inscription stands on the grain measure \emph{hu} (\SA{斛}).}
\Rdg{eP15}{15}{\SA{臣據經史}}{Copy of the Wenyuan Pavilion: \SA{臣據經火}}{A slip for “Classics and Histories.”}
\Rdg{eP15}{15}{\SA{臣之曆七曜}}{Palace print of 1739 and copy of the Wenyuan Pavilion: \SA{臣其曆七曜}}{The editors of the copy for the Chizaotang corrected it from the context.}
\Rdg{eP18}{18}{\SA{終無毫忒}}{In Dai’s own text (passage 9): \SA{而終無毫忒}}{The sense is the same.}
\Rdg{eP19}{19}{□\SA{至曩已移日}}{All copies, and the modern text too, have an empty square for one character}{Probably \SA{冬}, “winter,” so that the word is “winter solstice.”}
\Rdg{eP19}{19}{\SA{蓋略治朔望}}{Copy of the Wenyuan Pavilion: \SA{益略治朔望}}{A slip of the copyist.}
\Rdg{eP21}{21}{\SA{見〔缺〕不得以為辭}}{All copies note that a character is missing}{Probably \SA{伏}, “hidden.”}
\Rdg{eP21}{21}{\SA{竊深歎息}}{Copy of the Wenyuan Pavilion: \SA{竊深難息}}{A slip of the copyist.}
\Rdg{eP23}{23}{\SA{十二月十六日中夜}}{The modern punctuated text corrects: \SA{甲夜}}{“The first watch” for “midnight.” In the report of the court astronomers in chapter 12 of the \emph{Book of Song} this eclipse was total \SA{一更三唱}, “at the third call of the first watch,” and by calculation it was at its height at about 7:40 in the evening. The English follows the correction.}
\Rdg{eP23}{23}{\SA{曰在女七}}{Both copies}{Beside the three parallel sentences, which have \SA{曰日在}, the word \SA{日}, “the Sun,” is missing.}
\Rdg{eP25}{25}{\SA{室、辟昏中}}{Both copies}{\SA{辟} stands for \SA{壁}, the lodge Wall.}
\Rdg{eP29}{29}{\SA{量檢竟年}}{Copy of the Wenyuan Pavilion: \SA{量減竟年}}{\SA{減} was taken from the words that follow.}
\Rdg{eP29}{29}{\SA{永為定式}}{Copy of the Wenyuan Pavilion: \SA{求為定式}}{A slip of the copyist.}
\Rdg{eP29}{29}{\SA{定於嘉平三年}}{The modern punctuated text corrects, here and below: \SA{熹平三年}}{Xiping is meant, an era of the Later Han; its third year is 174. Jiaping was an era of the third century. The English follows the correction.}
\Rdg{eP30}{30}{\SA{可以刊舊』，今復謂『}}{The modern punctuated text: \SA{可以刊舊革今，復謂}}{\SA{革} is supplied from Dai’s own words in passage 8: \SA{刊古革今}, “pare away antiquity, reform the present.”}
\Rdg{eP32}{32}{\SA{繁稱廣證}}{Copy of the Wenyuan Pavilion: \SA{繁辭廣證}}{Both give a good sense: many citations, or many words.}
\Rdg{eP32}{32}{\SA{寔謂天儀}}{Copy of the Wenyuan Pavilion: \SA{寔為天儀}}{The sense is the same.}
\Rdg{eP34}{34}{\SA{《春秋》、漢史}}{Copy of the Wenyuan Pavilion: \SA{春秋漢火}}{A slip for “histories.”}
\Rdg{eP34}{34}{\SA{氣移七辰}}{Copy of the Wenyuan Pavilion: \SA{氣移七晨}}{\SA{辰} is the double-hour.}
\Rdg{eP35}{35}{\SA{見超七辰}}{Copy of the Wenyuan Pavilion: \SA{見起七辰}}{A slip for \SA{超}, “to leap across.”}
\Rdg{eP36}{36}{\SA{承天之元}}{The modern punctuated text: \SA{承天之後元}}{\SA{後} is supplied from passage 13; the English follows.}
\Rdg{eR41}{41}{\SA{圓周盈數三丈一尺}}{Copy of the Wenyuan Pavilion: \SA{二丈一尺}}{A slip of the copyist, 2 for 3.}
\Rdg{eR41}{41}{\SA{兼以正圓參之}}{Qian Baocong proposes \SA{正負}}{See the note.}
\Rdg{eR42}{42}{\SA{薊人也}}{History of the Southern Dynasties: \SA{遒人也}}{Ji and Qiu are two counties.}
\Rdg{eR42}{42}{\SA{南徐州迎從事}}{Digital text of Chinese Wikisource: \SA{徐州迎從事}}{The copy of the Wenyuan Pavilion has it so; the \emph{Book of Song} and the \emph{Book of Sui} also have South Xu Province.}
\Rdg{eR43}{43}{\SA{轉謁者僕射}}{Digital text of Chinese Wikisource without \SA{轉}}{The copy of the Wenyuan Pavilion has it so.}
\Rdg{eR44}{44}{\SA{馬鈞以來}}{Digital text of Chinese Wikisource: \SA{馬均}}{The copy of the Wenyuan Pavilion has it so. The name of the engineer is written \SA{鈞}.}
\Rdg{eR44}{44}{\SA{有外形而無機巧}}{History of the Southern Dynasties: \SA{無機杼}}{The sense is the same.}
\Rdg{eR47}{47}{\SA{位至太舟卿}}{Digital text of the copy of the Wenyuan Pavilion: \SA{太府卿}}{“Chamberlain for the Palace Revenues.”}

\PtitleRun{earlier}{Who worked on these texts before}{AFTER THE TEXT}{Who worked on these texts before}{}{}
\Full{Searched on 30 December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, KoreaScience, and English Wikisource, and on the web in English, Chinese, and Japanese. A translation of the whole memorial, the rules, or the debate into English or another Western language was not found.}
\Sub{The works in Chinese}
\Lit{\textbf{Yan Dunjie} \SA{嚴敦傑}, \emph{Zu Chongzhi kexue zhuzuo jiaoshi} \SA{祖沖之科學著作校釋} (The scientific works of Zu Chongzhi, collated and explained), prepared for print by Guo Shuchun \SA{郭書春}, Shenyang, Liaoning Education Press, 2000; revised, Jinan, Shandong Science and Technology Press, 2017. Yan finished the manuscript in 1957. He had long been collecting what is left of Zu’s writings, and his explanations are longer than the texts. This is the edition to consult for the Chinese. We have not seen it; what we know of it comes from an article in the newspaper \emph{Zhonghua dushu bao} of 27 July 2022.}
\Lit{\textbf{The Book of Song} in modern punctuation, with notes on the readings, as Chinese Wikisource has it. We compared our text of passages 1 to 39 with it letter by letter, and all the rules and tables. Where its editors correct the old copies, \Go{readings}{Readings} says so.}
\Sub{In English}
\Lit{\textbf{Yoshio Mikami}, \emph{The Development of Mathematics in China and Japan}, Leipzig 1913, pp. 50–52. He tells what the \emph{Book of Sui} and the two histories of the south say about Zu, and proposes that $\frac{355}{113}$ should bear his name. Read beside passages 41 to 47.}
\Lit{\textbf{Akira Kobori}, “Tsu Ch’ung-chih,” \emph{Dictionary of Scientific Biography}, volume 13, New York 1976. It has a translation of the main part of passage 41. The sense is the same as in ours.}
\Lit{\textbf{J. J. O’Connor and E. F. Robertson}, “Zu Chongzhi,” MacTutor History of Mathematics Archive, University of St Andrews (\url{https://mathshistory.st-andrews.ac.uk/Biographies/Zu_Chongzhi/}). It has the main part of passage 41 and three sentences of the debate: “distorting the truth about heaven and violating the teaching of the classics” (our passage 9), “not from spirits or from ghosts, but from careful observations and accurate mathematical calculations” (36), and “people must be willing to hear and look at proofs in order to understand truth and facts” (34). Ours are closer to the words. The second is said of the changing speed of the Moon and not of the calendar as a whole.}
\Lit{\textbf{Daniel Patrick Morgan}, “The Annual Difference,” \emph{Religions} 15, no. 1, 2024, article 70 (\url{https://doi.org/10.3390/rel15010070}). It tells how precession was discussed in China from Han to Tang, and where the memorial and the debate belong in this story. For \SA{設法之情有三} (passage 1) he has “there are three truths to the establishment of [his] methods,” where we have “three considerations in framing the rules.”}
\Lit{\textbf{Wei Chen and Anjing Qu}, “How did Zu Chongzhi calculate $\pi=355/113$?,” \emph{Archive for History of Exact Sciences} 80, 2026. They derive the fraction from a method with which the calendar makers of his time found their constants. Only the summary was open to us.}
\Sub{In Japanese}
\Lit{\textbf{Keizō Hashimoto} \SA{橋本敬造}, \SA{精度の思想と伝統中国の天文学} (The idea of precision and the astronomy of traditional China), \emph{Kansai Daigaku Shakaigakubu kiyō} 11, no. 1, 1979, pp. 93–114. Pages 103 to 105 go through the memorial and Zu’s answers, with quotations. We read them beside ours. The sense is the same.}
\Sub{Not seen}
\Lit{\textbf{Lam Lay Yong and Ang Tian Se}, “Circle Measurements in Ancient China,” \emph{Historia Mathematica} 13, 1986, pp. 325–340, also in \emph{Pi: A Source Book}, on how Zu’s result follows from Liu Hui’s method; and \textbf{Li Yan and Du Shiran}, \emph{Chinese Mathematics: A Concise History}, translated by John N. Crossley and Anthony W.-C. Lun, Oxford 1987.}
\Lit{\textbf{Daniel Patrick Morgan}, a draft translation of the Jingchu system of 237, 2014. Zu’s rules are built after the model of such older systems.}
\Lit{\textbf{Liu Hongtao} \SA{劉洪濤}, \emph{Gudai lifa jisuanfa} \SA{古代曆法計算法}, Tianjin, Nankai University Press, 2003, on how to calculate with the old systems, among them that of He Chengtian.}
\Lit{\textbf{Qu Anjing} \SA{曲安京}, \emph{Zhongguo shuli tianwenxue} \SA{中國數理天文學}, Beijing, Science Press, 2008, on the choice of the epoch and the constants.}
\Lit{An article on the debate in \emph{Acta Physica Sinica} 24, 1975, p. 79, which reads it as a struggle between Confucians and Legalists, as was the custom in those years.}
\PtitleRun{made}{How the English was made}{AFTER THE TEXT}{How the English was made}{}{}
\Full{\textbf{The memorial and the debate} (passages 1 to 40). Google Gemini 4 Carbon typed the Chinese from photographs of two manuscripts, compared them, made a glossary with quotations from old books, calculated the constants, and translated. A reader who had no part in this, Claude Opus 5.6, then read the whole English beside the Chinese. Eight mistakes had been put into the reader’s copy beforehand, to measure how closely it was read; all eight were found. The reading changed about forty places.}
\Full{\textbf{The rules and tables} (6.1 to 6.29). Claude Opus 5.6 typed them from the same manuscripts, translated them, and rebuilt the whole system as a program. The four columns of the Moon’s table and the 48 star positions each follow from a formula and come out to the last digit. In this way, and by adding up, 21 wrong or missing numbers of the manuscripts could be set right. The program was then tried on the sky: on all new moons of the years 450 to 474, on all full moons of 430 to 479, and on the conjunctions of the planets from 400 to 525. The results stand in the notes. Then the whole was read once more beside the Chinese.}
\Full{\textbf{Comparisons at the end.} The memorial was read beside its other version in the \emph{Book of Southern Qi}, the whole Chinese beside the modern punctuated text. The four eclipses of passage 23 were looked up in the catalog of lunar eclipses of NASA. For the first of them the report of the court astronomers of 437 was found in the chapter before; it settles that Zu wrote “in the first watch of the night” and not “at midnight.” In the last round 23 took the place of 22 in the list of numbers, \emph{Xiping} that of \emph{Jiaping}, and \emph{Anomalistic Circuit} that of a slip; all of them stand under \Go{readings}{Readings}.}
\Full{\textbf{The later reports} (41 to 48) were translated by Claude Opus 5.6 from the texts on Chinese Wikisource. Passages 41 to 46 were compared with photographs of the copy of the Wenyuan Pavilion, 47 and 48 with its digital text.}
\Full{\textbf{What can still be wrong.} At passage 19 a character is missing in all copies, and the sense there is a guess. A few expressions of the debate remain dark; the notes say so.}
\Full{\textbf{The instructions, the lists of changes, and the programs} are in the files that come with this book on GitHub.}
\PtitleRun{edition}{Text, sources, and credits}{AFTER THE TEXT}{Text, sources, and credits}{}{}
\Sub{The Book of Song}
\Full{Passages 1 to 40 and 6.1 to 6.29 come from the \emph{Book of Song} (\emph{Song shu} \SA{宋書}), chapter 13, by Shen Yue \SA{沈約} (441–513), who had known the time himself. The Chinese follows the copy of the Complete Library of the Four Treasuries that was made for the Chizaotang (\SA{摛藻堂四庫全書薈要}, completed in 1778), leaves 25 to 65, with the notes of its editors (passage 40). Compared was the copy of the Wenyuan Pavilion (\SA{文淵閣四庫全書}, 1782). Photographs of both are in the Internet Archive, items 06079135.cn and 06058834.cn. Punctuation is ours.}
\Sub{The other histories}
\Full{Passage 41: \emph{Book of Sui} (\emph{Sui shu} \SA{隋書}), chapter 16. Passages 42 to 46: \emph{Book of Southern Qi} (\emph{Nan Qi shu} \SA{南齊書}), chapter 52, by Xiao Zixian \SA{蕭子顯}. Passage 47: \emph{History of the Southern Dynasties} (\emph{Nan shi} \SA{南史}), chapter 72, by Li Yanshou \SA{李延壽}. Passage 48: \emph{Book of Sui}, chapter 17. Texts of Chinese Wikisource (\url{https://zh.wikisource.org}), compared with the copy of the Wenyuan Pavilion, volumes 259 and 264 of its reprint. Fragments of a collection of strange tales that goes under Zu’s name, the \emph{Shuyi ji} \SA{述異記}, are not included.}
\Sub{Who did what}
\Full{Memorial and debate: Chinese text AI-transcribed from two manuscripts of the imperial library and compared, glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high); English read beside the Chinese by Anthropic Claude Opus 5.6 (effort high). Rules and tables: transcribed, translated, and calculated by Claude Opus 5.6 (effort extra high). Notes by Claude Opus 5.6 (effort extra high). Later reports, comparison with the \emph{Book of Southern Qi} and the modern edition, corrections, and typesetting by Claude Opus 5.6 (effort max).}
\Full{The edition was made under the coordination of Floris Alderliefste. Corrections are welcome at \url{https://github.com/KokunoYumeto/chinese-mathematical-classics/issues}.}
\Sub{Typeface}
\Full{The outlines of the Chinese characters come from Noto Serif CJK and, for rare characters, from Jigmo. Noto Serif CJK is under the SIL Open Font License 1.1.}

\end{document}